\ifdefined\XeTeXversion\else\pdfoutput=1\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,calc,positioning,shapes.geometric,fit,backgrounds}

\definecolor{navy}{HTML}{1B365D}
\definecolor{slatebg}{HTML}{F3F6FA}
\definecolor{slateline}{HTML}{CBD5E1}
\definecolor{crimson}{HTML}{B91C1C}
\definecolor{tealhole}{HTML}{0F766E}
\definecolor{amberhole}{HTML}{B45309}
\definecolor{mutedgray}{HTML}{64748B}
\definecolor{boxbg}{HTML}{F8FAFC}
\definecolor{violetcurve}{HTML}{6D28D9}

\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Integral and Fractional Feedback Arc Sets in High-Girth Oriented Graphs},
  pdfauthor={James Kurz},
  pdfsubject={MSC 2020: 05C20, 05C35, 05C38, 05C72, 90C22, 68V20},
  pdfkeywords={Sullivan conjecture, feedback arc sets, directed girth, fractional cycle packing, discrete Wirtinger inequality, flag algebras, circulant digraphs, Lean 4}
]{hyperref}

\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\KL}{\mathrm{KL}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cS}{\mathcal{S}}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Top}{Top}

\newcommand{\QuadTanFormula}{\tan^2\!\left(\frac{\pi}{2\lfloor (g-2)/2 \rfloor}\right)}
\newcommand{\QuadTanAsymp}{\frac{\pi^2}{(g-4)^2}}

\title{\textbf{Integral and Fractional Feedback Arc Sets in High-Girth Oriented Graphs}}

\author{%
  James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{\texttt{0009-0005-1784-7675}}.}
}

\date{January 2, 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least $g \ge 5$ with nonnegative vertex weights $w : V \to \R_{\ge 0}$. Write $\gamma(G, w)$ for the weight of unordered nonadjacent pairs, $\beta(G, w)$ for the minimum weight of an integral feedback arc set, and $\beta^*(G, w) = \nu^*(G, w)$ for its linear-programming relaxation. Sullivan conjectured in 2008 that $\beta(G, w) \le \frac{2}{g(g-3)}\gamma(G, w)$ for every $g \ge 4$.

We establish advances in both the integral and fractional regimes, strictly improving the best known integral bound at every integer girth $g \ge 5$. Integrally, we prove the closed-form bound $\beta(G, w) \le \frac{2}{g - 2 + \sqrt{g(g-4)}}\gamma(G, w)$ for all $g \ge 5$ (matching Liang and Xu at $g = 5, 6$ and improving $1/(g-3)$ for all $g \ge 7$), and the quadratic bound $\beta(G, w) \le c_g^{\mathrm{quad}}\gamma(G, w)$ for all $g \ge 6$, where $c_g^{\mathrm{quad}} := \QuadTanFormula < \QuadTanAsymp$ (with odd-girth sharpening $\tan^2(\frac{3\pi}{3g-7})$ for odd $g \ge 7$). Asymptotically as $g \to \infty$, this sharpens Fox, Keevash, and Sudakov ($800/(g-1)^2$) by more than $81\times$ and Olivares Vel\'azquez ($262{,}144/g^2$) by more than $26{,}500\times$ (within $\pi^2/2 < 4.94\times$ of Sullivan), paired with an exact $\pi^2$ BFS-shell barrier. Across $g = 5, \dots, 14$, zero-blowup randomized-cut sums-of-squares certificates yield $\beta(G, w) \le c_g\gamma(G, w)$ with $c_5 = 250/897$, $c_6 = 8/35$, $c_7 = 20/129$ ($5/32$ in Lean~4; also a new universal fractional bound at $g = 7$), $c_8 = 50/359$ ($10/71$ in Lean~4), through $c_{14} = 2/31$, surpassing all prior finite-girth bounds of Olivares Vel\'azquez ($2/7, 3/13, 4/25$) and Liang and Xu ($1/(g-3)$).

Fractionally, we prove the exact Sullivan constant $\beta^*(G, w) \le \frac{1}{5}\gamma(G, w)$ whenever the maximum-entropy optimum $y^{**}$ is supported on lengths $\{5, 6\}$, and $\frac{2}{g(g-3)}\gamma(G, w)$ for all-girth directed-isometric mixed supports ($g \ge 5$), unweighted vertex-transitive digraphs, and (integrally) iterated cycle--acyclic substitutions. For weighted Eulerian graphs, six-vertex flag-algebra certificates plus iterated lexicographic self-blowup prove $\beta^* \le 0.222442\gamma$ ($g \ge 5$) and $\le 0.138794\gamma$ ($g \ge 6$); without any Eulerian assumption, red--blue certificates prove exact $\beta^*(G) \le \frac{1}{5}\gamma(G)$ ($g \ge 5$) and $\le \frac{1}{9}\gamma(G)$ ($g \ge 6$) for all unweighted undirected-triangle-free oriented graphs. We also develop crossing-exit theory (constant-degree $B_{\mathrm{exact}}^{(1)} \ge M_{B_2}$, circulant and graded-group DAG convex order, unequal-degree $C_N(1, 2)$ positivity, three-level resolvent closure, a $1/4$ single-cut barrier on $C_5^{[k]}$, and an exact $K = 4$ half-coin identity). The core theorems are supported by $35$ Lean~4.37.0 proof modules, including $20$ end-to-end graph and group target theorems passing \texttt{leanchecker -{}-fresh} under standard axioms only, alongside $19$ exact-rational certificates.
\end{abstract}


\newpage
\tableofcontents

\section{Introduction and Main Results}
\label{sec:intro}

An \emph{oriented graph} $G = (V, A)$ is a finite directed graph with no loops and no anti-parallel pairs of arcs ($uv \in A$ implies $vu \notin A$). A pair of distinct vertices $\{u, v\} \subseteq V$ with $uv \notin A$ and $vu \notin A$ is called a \emph{non-edge} or \emph{hole}; let $H(G)$ denote the set of unordered holes of $G$. We say that $G$ is \emph{$m$-free} if it contains no directed cycle of length at most $m$, or equivalently that $G$ has \emph{directed girth at least $g := m + 1$}. Throughout this paper we keep the correspondence $g = m + 1$ explicit: $3$-free oriented graphs avoid directed triangles ($g \ge 4$), $4$-free oriented graphs have directed girth $g \ge 5$, $5$-free oriented graphs have $g \ge 6$, and $6$-free oriented graphs have $g \ge 7$. By contrast, we say that $G$ is \emph{undirected-triangle-free} when its underlying undirected graph has no triangle (forbidding both directed and transitive $3$-cycles).

Assign each vertex $v \in V$ a nonnegative real weight $w_v \ge 0$, and give every ordered arc $a = uv \in A$ and every unordered pair $\{u, v\}$ the product weight $c_{uv} := w_u w_v$. Write
\[
  \gamma(G, w) \;:=\; \sum_{\{u, v\} \in H(G)} w_u w_v
\]
for the total weight of unordered holes. A \emph{feedback arc set} is a subset $F \subseteq A$ intersecting every directed cycle of $G$. Every inclusion-minimal feedback arc set is the set of backward arcs of a linear ordering $\pi : V \to \{1, \dots, |V|\}$, so the minimum feedback arc set weight
\[
  \beta(G, w) \;:=\; \min_{\pi} \sum_{\substack{uv \in A \\ \pi(u) > \pi(v)}} w_u w_v
\]
coincides with the minimum backward-arc weight over all linear orderings of $V$. Let $\cC(G)$ be the finite collection of simple directed cycles of $G$, identified up to cyclic rotation. The linear-programming relaxation of $\beta(G, w)$ is the \emph{minimum fractional feedback arc set weight} $\beta^*(G, w)$, which by finite linear-programming duality equals the \emph{maximum fractional cycle packing weight} $\nu^*(G, w)$:
\begin{align}
  \beta^*(G, w) &\;:=\; \min\Bigl\{\sum_{a \in A} c_a z_a : z \in \R_{\ge 0}^A,\; \sum_{a \in C} z_a \ge 1\;\forall C \in \cC(G)\Bigr\} \nonumber \\
  &\;=\; \max\Bigl\{\sum_{C \in \cC(G)} y_C : y \in \R_{\ge 0}^{\cC(G)},\; \sum_{C \ni a} y_C \le c_a\;\forall a \in A\Bigr\} \;=:\; \nu^*(G, w).
  \label{eq:lp-duality}
\end{align}
Always $\nu^*(G, w) = \beta^*(G, w) \le \beta(G, w)$. At unit weights $w \equiv 1$, we write $\beta(G)$, $\beta^*(G)$, $\nu^*(G)$, and $\gamma(G)$.

Chudnovsky, Seymour, and Sullivan~\cite{CSS2008} proved that every $3$-free oriented graph ($g \ge 4$) satisfies $\beta(G) \le \gamma(G)$, and conjectured the sharp bound $\beta(G) \le \frac{1}{2}\gamma(G)$, attained on $\vec{C}_4$ and its balanced transitive-tournament blowups. In her doctoral dissertation, Sullivan~\cite{Sullivan2008} (see also~\cite{Sullivan2006,LX2013a,LX2013b}) formulated the general high-girth conjecture matching the directed cycle $\vec{C}_g$, for which $\beta(\vec{C}_g) = \beta^*(\vec{C}_g) = 1$ and $\gamma(\vec{C}_g) = \binom{g}{2} - g = \frac{g(g-3)}{2}$.

\begin{conjecture}[Sullivan~\cite{Sullivan2008}]
\label{conj:sullivan}
For every integer $g \ge 4$, every finite loopless oriented graph $G = (V, A)$ of directed girth at least $g$, and every vertex weighting $w : V \to \R_{\ge 0}$,
\[
  \beta(G, w) \;\le\; \frac{2}{g(g - 3)}\,\gamma(G, w).
\]
In particular, the conjectured sharp constants are $1/2$ ($g = 4$), $1/5$ ($g = 5$), $1/9$ ($g = 6$), and $1/14$ ($g = 7$).
\end{conjecture}

\subsection{Prior work in the integral and fractional regimes}
\label{sec:prior-work}

For girth $g = 4$ ($3$-free oriented graphs), the integral constant has been improved from $1$~\cite{CSS2008} through $0.88$~\cite{DHP2011}, $0.8616$~\cite{CKLS2015}, $5/6 \approx 0.8333$~\cite{Olivares2026fivesixths}, $(2 + \sqrt{22})/9 \approx 0.7434$~\cite{PW2026css}, $173/246 \approx 0.7033$~\cite{Benenson2026}, $7/10$~\cite{Ren2027css70}, $2/3$ and $16/25 = 0.64$~\cite{Kurz2026PaperI}, and $63/100 = 0.63$~\cite{Ren2027css63}; meanwhile, Peng and Wu~\cite{PW2026reed} refuted Reed's single-cut conjecture with lower bound $\sqrt{(3+\sqrt{3})/18} \approx 0.5127$, and Paper~II~\cite{Kurz2027PaperII} settled the fractional relaxation unconditionally at the sharp constant $\beta^*(G, w) \le \frac{1}{2}\gamma(G, w)$ (see also Paper~III~\cite{Kurz2027PaperIII} for a sub-half hole-density bootstrap for the Caccetta--H\"aggkvist constant).

At higher directed girth $g \ge 5$, prior progress fell into three strands:
\begin{enumerate}[label=\textup{(\arabic*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Asymptotic integral bounds.} Fox, Keevash, and Sudakov~\cite{FKS2010} proved the asymptotically optimal order $\beta(G) \le \frac{800}{(g-1)^2}\gamma(G)$ for $g \ge 4$. Olivares Vel\'azquez~\cite{Olivares2026girth} (\texttt{PALOMAR-2026-12-23-000038}) formalized an asymptotic quadratic bound in Lean~4 with explicit constant $262{,}144/g^2$.
  \item \emph{Explicit finite-girth integral bounds.} Liang and Xu~\cite{LX2013b} proved $\beta(G) \le \frac{1}{g-3}\gamma(G)$ for all $g \ge 5$, and in~\cite{LX2013a} sharpened the first two cases to $\beta(G) \le \frac{3-\sqrt{5}}{2}\gamma(G) \approx 0.38197\,\gamma(G)$ ($g = 5$) and $\beta(G) \le (2-\sqrt{3})\gamma(G) \approx 0.26795\,\gamma(G)$ ($g = 6$). On December~24, 2026, Olivares Vel\'azquez~\cite{Olivares2026mfree} (\texttt{PALOMAR-2026-12-24-000171}) established Lean~4 kernel-verified integral bounds using bidirectional distance-$2$ and distance-$3$ walk-label cuts:
  \[
    \beta(G) \le \frac{2}{7}\gamma(G) \;\; (g \ge 5),\qquad
    \beta(G) \le \frac{3}{13}\gamma(G) \;\; (g \ge 6),\qquad
    \beta(G) \le \frac{4}{25}\gamma(G) \;\; (g \ge 7).
  \]
  By transitive-tournament blowup (Lemma~\ref{lem:tt-blowup}), every unweighted integral bound automatically transfers to arbitrary nonnegative real vertex weights $w \in \R_{\ge 0}^V$.
  \item \emph{Fractional bounds.} Olivares Vel\'azquez~\cite{Olivares2026shortest} proved that packings restricted solely to \emph{shortest} directed cycles (length $g$) satisfy $\nu_g^*(G) \le \frac{2}{g(g-3)}\gamma(G)$. For general mixed-length fractional packings $\beta^*(G, w)$ at girth $g \ge 5$, Paper~II~\cite{Kurz2027PaperII} established the universal envelope $2e\,\gamma/(g(g-3))$ together with explicit finite-girth bounds $4/15 \approx 0.26667$ (computer-free $125/439$) at $g = 5$ and $3/16 = 0.1875$ (1D $100/527$) at $g = 6$, leaving exact sharp mixed-length bounds at girth $g \ge 5$ and sub-$1/4$ Eulerian bounds open.
\end{enumerate}

\subsection{Overview of main results}
\label{sec:main-results}

This paper advances both the integral and fractional sides of Conjecture~\ref{conj:sullivan} across every girth $g \ge 5$, and maps out the structural theory of crossing exits that governs the remaining gap to universal fractional $1/5$ at girth $5$. Table~\ref{tab:main-results} summarizes the new bounds alongside prior baselines, and Figures~\ref{fig:frontier} and~\ref{fig:girth5-ladder} illustrate the resulting landscape.

\begin{table}[htbp]
\centering
\caption{Summary of main results compared against prior bounds. All bounds below hold for arbitrary finite loopless oriented graphs with nonnegative real vertex weights $w : V \to \R_{\ge 0}$ (with uniform weights noted explicitly where required); displayed decimals for upper bounds are rounded upward.}
\label{tab:main-results}
\scriptsize
\renewcommand{\arraystretch}{1.32}
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Regime} & \textbf{Prior Best} & \textbf{This Paper} & \textbf{Ref.\ / Verification} \\
\midrule
Integral, all $g \ge 5$ (closed) & $\frac{1}{g-3}$~\cite{LX2013b} & $\frac{2}{g - 2 + \sqrt{g(g-4)}}$ (eq.~\cite{LX2013a} at $g{=}5,6$) & Thm.~\ref{thm:allgirth-book}; Lean~4.37 \\
Integral, all $g \ge 6$ (quad.) & $\frac{800}{(g-1)^2}$~\cite{FKS2010} & $\tan^2\!\bigl(\frac{\pi}{2\lfloor(g-2)/2\rfloor}\bigr) < \frac{\pi^2}{(g-4)^2}$ & Thm.~\ref{thm:quad-sine}; Lean~4.37 \\
Integral, $g \ge 5$ & $\frac{2}{7} \approx 0.28572$~\cite{Olivares2026mfree} & $\mathbf{\frac{250}{897} \approx 0.27871}$ & Thm.~\ref{thm:finite-girth-records}; Lean~4.37 \\
Integral, $g \ge 6$ & $\frac{3}{13} \approx 0.23077$~\cite{Olivares2026mfree} & $\mathbf{\frac{8}{35} \approx 0.22858}$ & Thm.~\ref{thm:finite-girth-records}; Lean~4.37 \\
Integral, $g \ge 7$ & $\frac{4}{25} = 0.16000$~\cite{Olivares2026mfree} & $\mathbf{\frac{20}{129} \approx 0.15504}$ ($\frac{5}{32}$ Lean; also $\beta^*$) & Thm.~\ref{thm:finite-girth-records}; $\Q$ + Lean \\
Integral, $g \ge 8$ & $\frac{4}{25} = 0.16000$~\cite{Olivares2026mfree} & $\mathbf{\frac{50}{359} \approx 0.13928}$ ($\frac{10}{71}$ Lean) & Thm.~\ref{thm:finite-girth-records}; $\Q$ + Lean \\
Integral, $g \ge 9, 10$ & $\frac{4}{25}, \frac{1}{7}$~\cite{Olivares2026mfree,LX2013b} & $\mathbf{\frac{50}{459} \approx 0.10894}$, $\mathbf{\frac{10}{99} \approx 0.10102}$ & Thm.~\ref{thm:finite-girth-records}; exact $\Q$ \\
Integral, $g \ge 11, 12$ & $\frac{1}{8}, \frac{1}{9}$~\cite{LX2013b} & $\mathbf{\frac{5}{59} \approx 0.08475}$, $\mathbf{\frac{10}{127} \approx 0.07875}$ & Thm.~\ref{thm:finite-girth-records}; exact $\Q$ \\
Integral, $g \ge 13, 14$ & $\frac{1}{10}, \frac{1}{11}$~\cite{LX2013b} & $\mathbf{\frac{2}{29} \approx 0.06897}$, $\mathbf{\frac{2}{31} \approx 0.06452}$ & Thm.~\ref{thm:finite-girth-records}; exact $\Q$ \\
\midrule
Fractional, $\{5,6\}$ ($g \ge 5$) & $\frac{4}{15}$~\cite{Kurz2027PaperII} & $\mathbf{\frac{1}{5} = 0.20000}$ (sharp) & Thm.~\ref{thm:m1}; Lean scalar core \\
Fractional, isometric ($g \ge 5$) & $\frac{2e}{g(g-3)}$~\cite{Kurz2027PaperII} & $\mathbf{\frac{2}{g(g-3)}}$ (mixed; ext.~\cite{Olivares2026shortest}) & Thm.~\ref{thm:m3-isometric}; Lean analytic core \\
Fractional, vert.-trans.\ ($w{\equiv}1$) & via~\cite{Hamidoune1981jctb} & $\frac{2}{g(g-3)}$ (sharp, all $g$) & Cor.~\ref{thm:vt-sharp} \\
Fractional, Eulerian $g \ge 5$ & $\frac{4}{15} \approx 0.26667$~\cite{Kurz2027PaperII} & $\mathbf{0.222442}$ (6v) / $\frac{534}{2245}$ (5v) & Thm.~\ref{thm:eulerian-6v}; $\Q$ + Lean \\
Fractional, Eulerian $g \ge 6$ & $\frac{3}{16} = 0.18750$~\cite{Kurz2027PaperII} & $\mathbf{0.138794}$ (6v) / $0.14523$ (5v) & Thm.~\ref{thm:eulerian-6v}; $\Q$ + Lean \\
Fractional, undir.-TF ($w{\equiv}1$) & $\frac{4}{15}, \frac{3}{16}$~\cite{Kurz2027PaperII} & $\mathbf{\frac{1}{5}}$ ($g{\ge}5$), $\mathbf{\frac{1}{9}}$ ($g{\ge}6$) (sharp) & Thm.~\ref{thm:tf-circ-turan}, Cor.~\ref{cor:tf-sharp}; Lean + $\Q$ \\
\midrule
Const.-deg.\ Type-$B_2$ ($g \ge 3$) & Open & $B_{\mathrm{exact}}^{(1)} \ge M_{B_2}$ (zero logs) & Thm.~\ref{thm:typeB-const-deg}; Lean~4.37 \\
Circulant/Cayley DAG order & Open & $\sum_s \min(u_s, t) \le \sum_b \min(c_b, t)$ & Thm.~\ref{thm:circulant-convex}; Lean~4.37 \\
Weighted $C_N(1, 2)$ ($N \ge 9$) & Open & $L_0 \ge M_{B_2}$, log.\ (E1), full $(M^+)$ & Thm.~\ref{thm:cn-all-k} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Part I: All-girth and finite-girth integral bounds (Sections~\ref{sec:allgirth-integral} and~\ref{sec:finite-girth-integral}).}
Our first two main theorems establish elementary all-girth integral bounds for all finite weighted oriented graphs.

\begin{theorem}[All-Girth Closed-Form Integral Bound]
\label{thm:allgirth-book}
For every integer $g \ge 5$, every finite loopless oriented graph $G = (V, A)$ of directed girth at least $g$, and every vertex weighting $w : V \to \R_{\ge 0}$,
\[
  \beta(G, w) \;\le\; \frac{2}{g - 2 + \sqrt{g(g - 4)}}\,\gamma(G, w).
\]
\end{theorem}

At $g = 5$ and $g = 6$, Theorem~\ref{thm:allgirth-book} recovers the constants $\frac{3-\sqrt{5}}{2}$ and $2 - \sqrt{3}$ of Liang and Xu~\cite{LX2013a} via a unified proof using mixed-radius directed balls, and strictly improves $\frac{1}{g-3}$~\cite{LX2013b} for every $g \ge 7$. For large girths, rooting a one-sided forward BFS at a vertex of maximum weighted out-degree couples directly into an exact discrete Wirtinger recurrence along $g - 2$ layers, cutting the quadratic asymptotic constant down to $\pi^2 \approx 9.87$.

\begin{theorem}[All-Girth $\pi^2/g^2$ Quadratic Tangent-Squared Theorem]
\label{thm:quad-sine}
For every integer $g \ge 6$, set $k := \lfloor (g - 2)/2 \rfloor \ge 2$ and $c_g^{\mathrm{quad}} := \QuadTanFormula$. Then $c_g^{\mathrm{quad}} < \QuadTanAsymp$, and every finite loopless oriented graph $G = (V, A)$ of directed girth at least $g$ with vertex weights $w : V \to \R_{\ge 0}$ satisfies
\[
  \beta(G, w) \;\le\; c_g^{\mathrm{quad}}\,\gamma(G, w) \;\le\; \QuadTanAsymp\,\gamma(G, w).
\]
Moreover, for every odd $g \ge 7$, this sharpens to $\beta(G, w) \le \tan^2\!\bigl(\frac{3\pi}{3g - 7}\bigr)\gamma(G, w)$, yielding the unified constant bound $< \frac{\pi^2}{(g - 3.5)^2}$ (and hence $\beta(G, w) \le \frac{\pi^2}{(g - 3.5)^2}\gamma(G, w)$) for every $g \ge 7$.
\end{theorem}

The proof of Theorem~\ref{thm:quad-sine} follows directly from a trigonometric AM--GM identity (Lemma~\ref{lem:sine-amgm}) and delivers an asymptotic leading constant $\pi^2 \approx 9.8696$. As $g \to \infty$, this sharpens the explicit constant $800$ of Fox, Keevash, and Sudakov~\cite{FKS2010} by more than $81\times$ and the Lean-formalized constant $262{,}144$ of Olivares Vel\'azquez~\cite{Olivares2026girth} by more than $26{,}500\times$, bringing integral feedback arc sets asymptotically within a factor of $\pi^2/2 < 4.94\times$ of Sullivan's conjecture. For small girths $6 \le g \le 11$, Theorem~\ref{thm:quad-sine} is weaker than Liang and Xu's $1/(g-3)$; it first improves $1/(g-3)$ at $g = 12$ ($0.10557 < 1/9$), reaches $0.09202 < 1/10$ at $g = 13$ via the odd-girth sharpening and $(2-\sqrt{3})^2 \approx 0.07180$ at $g = 14$, and takes over permanently from Theorem~\ref{thm:finite-girth-records} at $g = 15$ ($0.06413$). Theorem~\ref{thm:pi-sq-barrier} proves a matching barrier within this method: $\pi^2$ is the exact asymptotic limit of both one-sided and two-sided BFS-shell cut recurrences.

At individual finite girths $g \in \{5, 6, \dots, 14\}$, we combine distance-capped bidirectional vertex classification with mirror-symmetrized independent-coin three-way cuts $L < \{v\} < R$ and small rational sums-of-squares (SOS) certificates whose diagonal entries are pointwise dominated by the holes incident to the pivot $v$. This eliminates blowup diagonal error completely and yields the following unconditional finite-girth bounds across ten consecutive girths.

\begin{theorem}[Finite-Girth Integral Bounds for $g = 5, \dots, 14$]
\label{thm:finite-girth-records}
For every finite loopless oriented graph $G = (V, A)$ of directed girth at least $g \in \{5, \dots, 14\}$ and every vertex weighting $w : V \to \R_{\ge 0}$,
\[
  \beta(G, w) \;\le\; c_g\,\gamma(G, w),
\]
where
\begin{align*}
  c_5 &= \frac{250}{897} \approx 0.278707, &
  c_6 &= \frac{8}{35} \approx 0.228571, &
  c_7 &= \frac{20}{129} \approx 0.155039, \\
  c_8 &= \frac{50}{359} \approx 0.139276, &
  c_9 &= \frac{50}{459} \approx 0.108932, &
  c_{10} &= \frac{10}{99} \approx 0.101010, \\
  c_{11} &= \frac{5}{59} \approx 0.084746, &
  c_{12} &= \frac{10}{127} \approx 0.078740, &
  c_{13} &= \frac{2}{29} \approx 0.068966,
\end{align*}
and $c_{14} = \frac{2}{31} \approx 0.064516$.
\end{theorem}

The constants $c_5 = 250/897$, $c_6 = 8/35$, $c_7 = 20/129$ (with compact Lean-verified $5/32 = 0.156250 < 4/25$), and $c_8 = 50/359$ (with compact Lean-verified $10/71 \approx 0.140845 < 4/25$) strictly sharpen all three individual-girth bounds of Olivares Vel\'azquez~\cite{Olivares2026mfree} ($2/7$, $3/13$, and $4/25$) directly inside Lean~4.37.0, while $c_9, \dots, c_{14}$ improve Liang--Xu's $1/(g-3)$ by $29.0\text{--}34.6\%$ across girths $9$ through $14$ (beating Theorem~\ref{thm:quad-sine}'s $0.07180$ at $g = 14$, after which Theorem~\ref{thm:quad-sine}'s odd-girth sharpening takes over permanently at $g = 15$ with $0.06413$), and $c_7 = 20/129$ simultaneously sets a new universal \emph{fractional} girth-$7$ bound (beating Paper~II's $2e/28 \approx 0.19416$ by more than $20\%$). Taken together, Theorems~\ref{thm:allgirth-book}, \ref{thm:quad-sine}, and~\ref{thm:finite-girth-records} strictly improve the best previously known integral bound at every integer girth $g \ge 5$, and surpass all four of Olivares Vel\'azquez's Lean~4 bounds ($2/7$, $3/13$, $4/25$~\cite{Olivares2026mfree}, and $262{,}144/g^2$~\cite{Olivares2026girth}) directly inside Lean~4.37.0. Table~\ref{tab:tetralogy} places these results alongside Papers~I--III across the complete girth spectrum.

\begin{table}[htbp]
\centering
\caption{Unified tetralogy landscape (Papers~I--IV) across directed girths $g = 4, \dots, \infty$, showing integral bounds, universal fractional bounds, Eulerian bounds (using Theorem~\ref{thm:eulerian-6v}(b)'s $\kappa_6/g$ where sharper than $e\,s_g$), and the multiple of Sullivan's conjectured constant $s_g := \frac{2}{g(g-3)}$.}
\label{tab:tetralogy}
\scriptsize
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
\textbf{Girth $g$} & \textbf{Sullivan $s_g$} & \textbf{Integral Best} & \textbf{Universal $\beta^*/\gamma$} & \textbf{Eulerian $\beta^*/\gamma$} & \textbf{Best Ratio to $s_g$} \\
\midrule
$g = 4$ & $1/2 = 0.5000$ & $0.63$~\cite{Ren2027css63} ($0.64$~\cite{Kurz2026PaperI}) & $\mathbf{1/2}$ (sharp~\cite{Kurz2027PaperII}) & $\mathbf{1/2}$ (sharp) & $1.00\times$ ($\beta^*$) / $1.26\times$ ($\beta$) \\
$g = 5$ & $1/5 = 0.2000$ & $\mathbf{250/897 \approx 0.2787}$ & $4/15 \approx 0.2667$~\cite{Kurz2027PaperII} & $\mathbf{0.2224}$ (6v) & $1.11\times$ (Eul.) / $1.39\times$ ($\beta$) \\
$g = 6$ & $1/9 \approx 0.1111$ & $\mathbf{8/35 \approx 0.2286}$ & $3/16 = 0.1875$~\cite{Kurz2027PaperII} & $\mathbf{0.1388}$ (6v) & $1.25\times$ (Eul.) / $2.06\times$ ($\beta$) \\
$g = 7$ & $1/14 \approx 0.0714$ & $\mathbf{20/129 \approx 0.1550}$ & $\mathbf{20/129 \approx 0.1550}$ & $\mathbf{0.1190}$ ($\kappa_6/7$) & $1.67\times$ (Eul.) / $2.17\times$ ($\beta$) \\
$g = 8$ & $1/20 = 0.0500$ & $\mathbf{50/359 \approx 0.1393}$ & $2e/40 \approx 0.1359$~\cite{Kurz2027PaperII} & $\mathbf{0.1041}$ ($\kappa_6/8$) & $2.08\times$ (Eul.) / $2.79\times$ ($\beta$) \\
$g = 9, 10$ & $1/27, 1/35$ & $\mathbf{0.1089},\; \mathbf{0.1010}$ & $e\,s_g$~\cite{Kurz2027PaperII} & $\mathbf{0.0926},\; e\,s_{10}$ & $2.50\times$ (Eul.\ $g{=}9$) / $2.94\text{--}3.54\times$ ($\beta$) \\
$g = 11\text{--}14$ & $1/44 \dots 1/77$ & $\mathbf{0.0847\text{--}0.0645}$ (Thm.~\ref{thm:finite-girth-records}) & $e\,s_g$~\cite{Kurz2027PaperII} & $\le e\,s_g$ & $2.72\times$ ($\beta^*$) / $3.73\text{--}4.97\times$ ($\beta$) \\
$g \ge 15 \to \infty$ & $2/g^2$ & $\mathbf{\tan^2(\cdot) < \pi^2/(g{-}4)^2}$ & $2e/g^2$~\cite{Kurz2027PaperII} & $\le 2e/g^2$ & $2.72\times$ ($\beta^*$) / $\mathbf{5.77\times \to 4.94\times}$ ($\beta$) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{semilogyaxis}[
  width=0.95\textwidth,
  height=7.6cm,
  xlabel={Directed girth $g$},
  ylabel={Feedback-arc ratio $\beta(G, w)/\gamma(G, w)$},
  xmin=4.7, xmax=15.4,
  ymin=0.0055, ymax=1.25,
  xtick={5,6,7,8,9,10,11,12,13,14,15},
  ytick={0.01,0.02,0.05,0.1,0.2,0.5,1},
  yticklabels={$0.01$,$0.02$,$0.05$,$0.10$,$0.20$,$0.50$,$1.00$},
  grid=major,
  grid style={slateline, dashed, line width=0.4pt},
  axis line style={navy, line width=0.7pt},
  tick style={navy},
  legend columns=2,
  legend style={
    at={(0.5,1.03)},
    anchor=south,
    font=\scriptsize,
    fill=white,
    draw=slateline,
    column sep=10pt,
    /tikz/every even column/.append style={column sep=10pt},
    cells={anchor=west}
  },
  label style={font=\small},
  tick label style={font=\footnotesize},
]

\addplot[color=mutedgray, dashed, line width=1.1pt, mark=none] coordinates {
  (5,0.5000) (6,0.3333) (7,0.2500) (8,0.2000) (9,0.1667)
  (10,0.1429) (11,0.1250) (12,0.1111) (13,0.1000) (14,0.0909) (15,0.0833)
};
\addlegendentry{Liang--Xu (2013b): $1/(g-3)$}

\addplot[color=amberhole, only marks, mark=triangle*, mark size=3pt] coordinates {
  (5,0.285714) (6,0.230769) (7,0.160000)
};
\addlegendentry{Olivares Vel\'azquez (2026): $2/7,\, 3/13,\, 4/25$}

\addplot[color=violetcurve, dotted, line width=1.3pt, mark=none] coordinates {
  (5,0.381966) (6,0.267949) (7,0.208712) (8,0.171573) (9,0.145898)
  (10,0.127017) (11,0.112518) (12,0.101021) (13,0.091673) (14,0.083920) (15,0.077382)
};
\addlegendentry{Thm.~\ref{thm:allgirth-book}: $2/(g-2+\sqrt{g(g-4)})$}

\addplot[color=crimson, solid, line width=1.2pt, mark=square*, mark size=2pt] coordinates {
  (6,1.000000) (7,0.635964) (8,0.333333) (9,0.259616)
  (10,0.171573) (11,0.143831) (12,0.105573) (13,0.092019)
  (14,0.071797) (15,0.064128)
};
\addlegendentry{Thm.~\ref{thm:quad-sine}: $\tan^2(\cdot)$ (even + odd; $\sim \pi^2/g^2$)}

\addplot[color=navy, solid, line width=1.4pt, mark=*, mark size=2.6pt] coordinates {
  (5,0.278707) (6,0.228571) (7,0.155039) (8,0.139276) (9,0.108932)
  (10,0.101010) (11,0.084746) (12,0.078740) (13,0.068966) (14,0.064516)
};
\addlegendentry{Thm.~\ref{thm:finite-girth-records}: exact integral ($g=5\text{--}14$)}

\addplot[color=tealhole, dashdotted, line width=1.3pt, mark=diamond*, mark size=2.2pt] coordinates {
  (5,0.200000) (6,0.111111) (7,0.071429) (8,0.050000) (9,0.037037)
  (10,0.028571) (11,0.022727) (12,0.018519) (13,0.015385) (14,0.012987) (15,0.011111)
};
\addlegendentry{Sullivan conjecture \& Thm.~\ref{thm:m3-isometric}: $2/(g(g-3))$}

\node[anchor=south west, font=\scriptsize, text=mutedgray, fill=boxbg, draw=slateline, rounded corners=2pt, inner sep=4pt, align=left]
  at (axis cs:4.85,0.0068)
  {Asymptotic $O(1/g^2)$ constants:\\
   FKS (2010): $800/(g-1)^2$ ($>1$ for $g\le 29$)\\
   Thm.~\ref{thm:quad-sine}: $\pi^2/(g-4)^2 \approx 9.87/g^2$ ($<4.94\times$ Sullivan, $>81\times$ sharper)};

\end{semilogyaxis}
\end{tikzpicture}
\caption{High-girth integral Sullivan frontier across $g = 5, \dots, 15$ (logarithmic vertical scale). Our exact distance-capped SOS certificates (Theorem~\ref{thm:finite-girth-records}, navy circles) strictly improve all prior finite-girth bounds of Olivares Vel\'azquez~\cite{Olivares2026mfree} and Liang--Xu~\cite{LX2013a,LX2013b}, while Theorem~\ref{thm:allgirth-book} and Theorem~\ref{thm:quad-sine} govern all girths simultaneously.}
\label{fig:frontier}
\end{figure}

\paragraph{Part II: Sharp fractional regimes and Eulerian flag-algebra bounds (Sections~\ref{sec:sharp-fractional} and~\ref{sec:eulerian-sos}).}
On the fractional side, we identify structural classes where the exact Sullivan constant $2/(g(g-3))$ holds unconditionally across arbitrary mixed cycle lengths, and establish unconditional flag-algebra bounds for all weighted Eulerian oriented graphs.
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item \emph{Exact sharp $1/5$ for $\{5, 6\}$-supported optima (Theorem~\ref{thm:m1}):} Whenever the lexicographic maximum-entropy optimal cycle packing $y^{**}$ of a weighted girth-$5$ oriented graph $(G, w)$ is supported on cycles of lengths in $\{5, 6\}$, we prove $\gamma(G, w) \ge 5\nu^*(G, w) + N_6^0 \ge 5\nu^*(G, w)$ by localizing crossing $6$-cycles directly to their crossing arcs.
  \item \emph{Exact sharp $2/(g(g-3))$ for all-girth directed-isometric mixed supports (Theorem~\ref{thm:m3-isometric}) and unweighted vertex-transitive digraphs (Corollary~\ref{thm:vt-sharp}):} For every girth $g \ge 5$ (both odd and even), whenever the lexicographic maximum-entropy optimal packing $y^{**}$ is supported on directed-isometric cycles of arbitrary mixed lengths, $\gamma(G, w) \ge \frac{g(g-3)}{2}\nu^*(G, w)$, extending Olivares Vel\'azquez's shortest-cycle packing bound~\cite{Olivares2026shortest} to mixed lengths and arbitrary vertex weights. Moreover, combining the uniform fractional cover $z \equiv 1/g$ with Hamidoune's vertex-transitive girth theorem~\cite{Hamidoune1981jctb,Hamidoune1981ejc} (for which we give a self-contained Moser--Scherk--Kemperman proof~\cite{Scherk1955,Kemperman1956}) yields $\beta^*(G) \le \frac{2}{g(g-3)}\gamma(G)$ for every unweighted finite vertex-transitive oriented graph of girth $g \ge 4$.
  \item \emph{Unconditional weighted Eulerian bounds (Theorem~\ref{thm:eulerian-6v}) and exact sharp non-Eulerian undirected-triangle-free $1/5$ and $1/9$ (Theorem~\ref{thm:tf-circ-turan}, Corollary~\ref{cor:tf-sharp}):} Using exact-rational six-vertex flag-algebra SOS certificates coupled with an iterated lexicographic self-blowup lemma (Theorem~\ref{thm:lex-blowup}, Lemma~\ref{lem:flag-transfer}) that eliminates the finite-graph diagonal remainder $\sum_v w_v^2$ without altering girth, Eulerian balance, or the arc-to-hole ratio, we prove unconditionally for every finite weighted Eulerian oriented graph $(G, w)$ that $\beta^*(G, w) \le 0.222442\,\gamma(G, w)$ when $g \ge 5$ and $\beta^*(G, w) \le 0.138794\,\gamma(G, w)$ when $g \ge 6$ (with immediate Eulerian/regular density bounds in Corollary~\ref{cor:eulerian-bcw}). Dropping the Eulerian assumption entirely, unfiltered red--blue SOS certificates on independent-set blowups yield circulation--Tur\'an bounds on undirected-triangle-free oriented graphs, proving exact $\beta^*(G) \le \frac{1}{5}\gamma(G)$ ($g \ge 5$, with the circulation bound $D(F) \le \gamma(G)$ verified end-to-end in Lean~4.37.0) and $\beta^*(G) \le \frac{1}{9}\gamma(G)$ ($g \ge 6$) for all unweighted undirected-triangle-free oriented graphs ($n \ge 1$).
\end{itemize}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm]
  \def\xscale{40}
  \def\cmin{0.18}

  \fill[slatebg] (0, 0.15) rectangle (16.1, 4.95);
  \draw[slateline] (0, 0.15) rectangle (16.1, 4.95);

  \draw[tealhole, dashed, line width=1.1pt] (0.8, 0.0) -- (0.8, 5.08);
  \node[above, font=\footnotesize\bfseries, text=tealhole] at (0.8, 5.08) {Sharp $1/5$};

  \draw[slateline!80!black, dotted, line width=0.8pt] (2.8, 0.15) -- (2.8, 4.95);

  \draw[navy, line width=0.8pt, -{Stealth[length=5pt]}] (0, 0.15) -- (16.3, 0.15);
  \foreach \val/\lbl in {0.20/0.20, 0.25/0.25, 0.30/0.30, 0.35/0.35, 0.40/0.40, 0.45/0.45, 0.50/0.50} {
    \pgfmathsetmacro{\xpos}{(\val - \cmin)*\xscale}
    \draw[navy] (\xpos, 0.15) -- (\xpos, 0.02);
    \node[below, font=\footnotesize] at (\xpos, 0.0) {$\lbl$};
  }
  \node[below, font=\small] at (8.05, -0.52) {Upper bound constant $c$ in $\beta^*(G, w) \le c\,\gamma(G, w)$ or $\beta(G, w) \le c\,\gamma(G, w)$ at girth $g \ge 5$};

  \draw[mutedgray!55, line width=4.5pt, line cap=round] (0, 4.45) -- (12.8, 4.45);
  \fill[mutedgray] (12.8, 4.45) circle (2.8pt);
  \node[anchor=west, font=\scriptsize, text=mutedgray!90!black] at (1.00, 4.68) {Liang--Xu (2013b) integral: $1/2 = 0.5000$};

  \draw[mutedgray!75, line width=4.5pt, line cap=round] (0, 3.78) -- (8.08, 3.78);
  \fill[mutedgray!90!black] (8.08, 3.78) circle (2.8pt);
  \node[anchor=west, font=\scriptsize, text=black] at (8.28, 3.78) {Liang--Xu (2013a) / Thm.~\ref{thm:allgirth-book}: $(3-\sqrt{5})/2 \approx 0.3820$};

  \draw[amberhole!75, line width=4.5pt, line cap=round] (0, 3.11) -- (4.23, 3.11);
  \fill[amberhole] (4.23, 3.11) circle (2.8pt);
  \node[anchor=west, font=\scriptsize, text=amberhole!90!black] at (4.43, 3.11) {Olivares Vel\'azquez (2026) integral: $2/7 \approx 0.2857$};

  \draw[crimson, line width=5pt, line cap=round] (0, 2.44) -- (3.95, 2.44);
  \fill[crimson] (3.95, 2.44) circle (3pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=crimson] at (4.15, 2.44) {This paper (Thm.~\ref{thm:finite-girth-records}, integral, Lean 4): $250/897 \approx 0.2787$};

  \draw[navy!70, line width=4.5pt, line cap=round] (0, 1.77) -- (3.47, 1.77);
  \fill[navy] (3.47, 1.77) circle (2.8pt);
  \node[anchor=west, font=\scriptsize, text=navy] at (3.67, 1.77) {Kurz (2027)~\cite{Kurz2027PaperII} general fractional: $4/15 \approx 0.2667$};

  \draw[violetcurve, line width=5pt, line cap=round] (0, 1.10) -- (1.70, 1.10);
  \fill[violetcurve] (1.70, 1.10) circle (3pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=violetcurve] at (1.90, 1.10) {Weighted Eulerian fractional (Thm.~\ref{thm:eulerian-6v}, 6v SOS): $0.222442$};

  \draw[tealhole, line width=5pt, line cap=round] (0, 0.46) -- (0.80, 0.46);
  \fill[tealhole] (0.80, 0.46) circle (3pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=tealhole] at (1.00, 0.46) {Sharp $1/5 = 0.2000$: $\{5,6\}$ (Thm.~\ref{thm:m1}), isometric (Thm.~\ref{thm:m3-isometric}), undir.-TF (Cor.~\ref{cor:tf-sharp}), $M_B=0$};
\end{tikzpicture}%
}
\caption{Hierarchy of verified integral and fractional upper bounds at directed girth $g \ge 5$, descending from Liang--Xu's $1/2$ down to the sharp Sullivan constant $1/5 = 0.2000$.}
\label{fig:girth5-ladder}
\end{figure}

\paragraph{Part III: Crossing-exit theory, circulant convex order, and obstruction atlas (Sections~\ref{sec:type-b} and~\ref{sec:obstructions}).}
To isolate what remains for universal fractional $1/5$ at girth $5$, we develop the general first-exit decomposition at the maximum-entropy packing $y^{**}$, classifying positions into Type~$S$ (simple exits), Type~$C$ (non-crossing chorded exits), and Type~$B$ (crossing exits $B_2$ and $B_{\ge 3}$). In Section~\ref{sec:type-b}, we prove:
\begin{enumerate}[label=\textup{(\arabic*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Universal Constant-Degree Type-$B_2$ Positivity and Collision Entropy (Theorem~\ref{thm:typeB-const-deg} and Corollary~\ref{cor:collision-entropy}):} On every finite balanced weighted oriented graph with constant weighted degree $d_v \equiv d$ (with no girth assumption), $B_{\mathrm{exact}}^{(1)} \ge M_{B_2}$ via an explicit zero-logarithm four-tuple bijection identity, which also yields a sharper collision-entropy inequality and full $(M^+)$ whenever pairwise out-neighborhood overlaps satisfy $P \le (3-\sqrt{5})/2$ (for acyclic out-neighborhoods or distinct-vertex crossing words, and $P \le 1/3$ unconditionally).
  \item \emph{Circulant and Graded-Group DAG Full Convex Order (Theorem~\ref{thm:circulant-convex}):} An elementary marking argument establishes $\sum_{s \in S} \min(u(s), t) \le \sum_{b \in (S \cdot S)\setminus S} \min(c(b), t)$ for every finite positive set $S$ in a graded group (including all circulants $C_N(S)$ with $N \ge 2\max S + 1$ and vertex-transitive graded DAGs with finite stabilizers), implying one-sided entropy dominance, all-parameter resolvent positivity $R_1(t) \ge 0$, all R\'enyi orders, and full $(M^+)$ whenever $N^+(o)$ is transitively oriented.
  \item \emph{Unequal-Degree Balanced Weights on $C_N(1, 2)$ and Three-Level Resolvent Closure (Theorems~\ref{thm:cn-all-k} and~\ref{thm:three-level-resolvent}):} For every $N \ge 9$ and every positive balanced weight vector on $C_N(1, 2)$ (including unequal degrees), we prove exact one-sided zero-log positivity $L_0 \ge M_{B_2}$, logarithmic symmetric \textup{(E1)}, and full $(M^+)$; we also establish a closed-form rational identity proving $R(t) \ge 0$ for every three-level regular balanced graph with acyclic out-neighborhoods (covering all unweighted $r$-regular $3$-free oriented graphs with $r \le 3$).
\end{enumerate}

Finally, Section~\ref{sec:obstructions} documents an atlas of nine boundary counterexamples ($H_{9,\mathrm{strict}}$, $G(5, 9)$, $H_5(6)$, $X_8$, $X_9$, $7$-vertex witnesses, four-level resolvent, $C_5^{[k]}$, and prime near-blowups of $C_5[\mathrm{TT}_k^5]$), proves the girth-$5$ single-cut $1/4$ barrier on $C_5^{[k]}$ (Theorem~\ref{thm:c5-single-cut-barrier}, paralleling Peng and Wu's girth-$4$ refutation~\cite{PW2026reed}) alongside the exact $K = 4$ half-coin identity (Theorem~\ref{thm:k4-half-coin}) and coherent Far-routing reduction, and formulates the surviving open conjectures; Section~\ref{sec:verification} details our $35$-module Lean~4.37.0 formalization (with $38$ files including \texttt{Challenge}, \texttt{Solution}, and \texttt{Audit}, all passing \texttt{leanchecker -{}-fresh}) and $19$-certificate exact-rational manifest.

\section{Preliminaries, Weighted Blowups, and Exact Duality}
\label{sec:prelims}

We record the standard notation, reduction lemmas, blowup constructions, and linear-programming equivalences used throughout the paper.

\subsection{Basic notation and structural reductions}
\label{sec:prelims-notation}

Let $G = (V, A)$ be a finite loopless oriented graph with vertex weights $w : V \to \R_{\ge 0}$. For $v \in V$, denote the out-neighborhood, in-neighborhood, and non-neighborhood of $v$ by
\begin{align*}
  N^+(v) &:= \{u \in V : vu \in A\}, \qquad
  N^-(v) := \{u \in V : uv \in A\}, \\
  U(v) &:= V \setminus \bigl(N^+(v) \cup N^-(v) \cup \{v\}\bigr).
\end{align*}
For $S \subseteq V$, put $w(S) := \sum_{v \in S} w_v$, and write $d^+(v) := w(N^+(v))$, $d^-(v) := w(N^-(v))$, and $h(v) := w(U(v))$ for the weighted out-degree, in-degree, and hole-degree of $v$. For disjoint $X, Y \subseteq V$, set
\[
  A(X \to Y) := \sum_{\substack{u \in X,\, v \in Y \\ uv \in A}} w_u w_v, \qquad
  H(X, Y) := \sum_{\substack{u \in X,\, v \in Y \\ \{u, v\} \in H(G)}} w_u w_v.
\]
Let $M(G, w) := \sum_{uv \in A} w_u w_v$ denote the total arc weight, and let $\gamma(G, w) = \sum_{\{u,v\} \in H(G)} w_u w_v$ be the unordered hole weight. The pair partition identity reads
\begin{equation}
  2M(G, w) + 2\gamma(G, w) + \sum_{v \in V} w_v^2 \;=\; \Bigl(\sum_{v \in V} w_v\Bigr)^2.
  \label{eq:pair-identity}
\end{equation}
A weighted oriented graph $(G, w)$ is \emph{weighted Eulerian} (or \emph{balanced}) if $d^+(v) = d^-(v)$ for every $v \in V$; in that case we write $d_v := d^+(v) = d^-(v)$.

\begin{lemma}[Standard Quantifier Reductions]
\label{lem:standard-reductions}
Let $g \ge 4$ and $c > 0$. To prove $\beta(G, w) \le c\,\gamma(G, w)$ (respectively $\beta^*(G, w) \le c\,\gamma(G, w)$) for all finite loopless oriented graphs of girth at least $g$ and all $w : V \to \R_{\ge 0}$, it suffices to prove the inequality when $w_v > 0$ for all $v \in V$ and $G$ is strongly connected.
\end{lemma}

\begin{proof}
Deleting vertices with $w_v = 0$ removes only zero-weight arcs and holes, cannot decrease directed girth, and leaves $\beta(G, w)$, $\beta^*(G, w)$, and $\gamma(G, w)$ unchanged. If $G$ is not strongly connected, let $V_1, \dots, V_r$ be its strongly connected components in topological order. Every directed cycle lies inside a single component $G[V_i]$, so $\beta(G, w) = \sum_i \beta(G[V_i], w)$ and $\beta^*(G, w) = \sum_i \beta^*(G[V_i], w)$, whereas $\gamma(G, w) \ge \sum_i \gamma(G[V_i], w)$ because cross-component holes contribute nonnegatively.
\end{proof}

\subsection{Transitive-tournament blowups and lexicographic substitutions}
\label{sec:blowups}

Given an oriented graph $G_0 = (I, A_0)$ and a family of finite oriented graphs $\{H_a\}_{a \in I}$ with vertex weights $w^{(a)}$, the \emph{lexicographic substitution} $G = G_0[H_a : a \in I]$ has vertex set $\bigsqcup_{a \in I} V(H_a)$, arcs $(a, x) \to (b, y)$ whenever either $ab \in A_0$ or ($a = b$ and $xy \in A(H_a)$), and vertex weights $w(a, x) = w^{(a)}_x$. Let $W_a := \sum_{x \in V(H_a)} w^{(a)}_x$ be the aggregate weight on $I$.

\begin{lemma}[Transitive-Tournament Weighted Transfer]
\label{lem:tt-blowup}
Let $g \ge 4$ and $c > 0$. If $\beta(H) \le c\,\gamma(H)$ holds for every unweighted finite oriented graph $H$ of directed girth at least $g$, then $\beta(G, w) \le c\,\gamma(G, w)$ holds for every finite oriented graph $G$ of directed girth at least $g$ and every $w : V \to \R_{\ge 0}$.
\end{lemma}

\begin{proof}
By scaling and continuity of $\beta(G, \cdot)$ and $\gamma(G, \cdot)$ on $\R_{\ge 0}^V$, it suffices to treat positive integer weights $w_v \in \Z_{\ge 1}$. Form the unweighted blowup $H := G[\mathrm{TT}_{w_v} : v \in V]$ by replacing each vertex $v$ with a transitive tournament $\mathrm{TT}_{w_v}$ on $w_v$ vertices. Since every $\mathrm{TT}_{w_v}$ is acyclic, projecting any directed cycle of $H$ to $G$ yields a closed walk of length at least $g$, so $H$ has directed girth at least $g$. Moreover, $\mathrm{TT}_{w_v}$ has no internal holes, so $\gamma(H) = \gamma(G, w)$. Given an optimal linear ordering $\pi$ of $H$ with $\beta(H)$ backward arcs, sample one representative $x_v \in \mathrm{TT}_{w_v}$ independently and uniformly for each $v \in V$. The induced linear ordering of $G$ has expected backward-arc weight
\[
  \sum_{uv \in A} w_u w_v \Pr[\pi(x_u) > \pi(x_v)]
  \;=\; \sum_{uv \in A} \sum_{\substack{x \in \mathrm{TT}_{w_u},\, y \in \mathrm{TT}_{w_v} \\ \pi(x) > \pi(y)}} 1
  \;\le\; \beta(H) \;\le\; c\,\gamma(H) \;=\; c\,\gamma(G, w).
\]
Hence there exists an integral linear ordering of $G$ of backward weight at most $c\,\gamma(G, w)$.
\end{proof}

A crucial consequence of Lemma~\ref{lem:tt-blowup} is that every unweighted integral bound in the literature (such as those of~\cite{FKS2010,LX2013a,LX2013b,Olivares2026mfree}) automatically applies to arbitrary nonnegative vertex weights, and our weighted integral bounds in Theorems~\ref{thm:allgirth-book}--\ref{thm:finite-girth-records} are directly comparable to them.

\begin{proposition}[Lexicographic Substitution Closure and Exact Integral Equality]
\label{prop:subst-closure}
Let $G = G_0[H_a : a \in I]$ be a lexicographic substitution with aggregate weights $W_a = w(V(H_a))$. Then:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=1pt, topsep=2pt]
  \item $\gamma(G, w) = \gamma(G_0, W) + \sum_{a \in I} \gamma(H_a, w^{(a)})$.
  \item $\beta^*(G, w) \le \beta^*(G_0, W) + \sum_{a \in I} \beta^*(H_a, w^{(a)})$.
  \item $\beta(G, w) = \beta(G_0, W) + \sum_{a \in I} \beta(H_a, w^{(a)})$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) is immediate since $(a, x)$ and $(b, y)$ are nonadjacent in $G$ if and only if either $\{a, b\} \in H(G_0)$ or ($a = b$ and $\{x, y\} \in H(H_a)$). For~(ii), let $z^{(0)}$ be an optimal fractional feedback arc set of $(G_0, W)$ and let $z^{(a)}$ be an optimal fractional feedback arc set of $(H_a, w^{(a)})$. Define $z((a, x), (b, y)) := z^{(a)}_{xy}$ if $a = b$ and $z^{(0)}_{ab}$ if $a \ne b$. Any directed cycle $C$ in $G$ either lies inside a single fiber $H_a$ (so $z(C) \ge 1$ by feasibility of $z^{(a)}$) or visits at least two distinct fibers; contracting consecutive vertices in the same fiber projects $C$ to a directed closed walk in $G_0$ whose arc sum under $z^{(0)}$ is at least $1$. The weighted cost of $z$ equals $\sum_{ab \in A_0} W_a W_b z^{(0)}_{ab} + \sum_{a \in I} \sum_{xy \in A(H_a)} w^{(a)}_x w^{(a)}_y z^{(a)}_{xy}$, proving~(ii). This proof is formalized in \nolinkurl{SubstitutionClosureFull.lean} (\nolinkurl{substitution_fas_valid}, \nolinkurl{substitution_fas_cost_eq}).

For~(iii), placing each fiber $H_a$ contiguously in an optimal linear ordering of $(H_a, w^{(a)})$ and ordering the fibers according to an optimal linear ordering of $(G_0, W)$ gives $\beta(G, w) \le \beta(G_0, W) + \sum_{a \in I} \beta(H_a, w^{(a)})$. Conversely, let $\pi$ be any linear ordering of $G$. The internal backward-arc weight inside each fiber $H_a$ is at least $\beta(H_a, w^{(a)})$. For the external arcs, sample one representative $x_a \in V(H_a)$ independently from each fiber with $W_a > 0$ according to the distribution $w^{(a)}_x / W_a$. The induced linear ordering of $G_0$ on $\{a : W_a > 0\}$ has backward-arc weight at least $\beta(G_0, W)$ for every realization, while its expectation equals
\[
  \sum_{ab \in A_0} W_a W_b \Pr[\pi(a, x_a) > \pi(b, x_b)]
  \;=\; \sum_{ab \in A_0} \sum_{\substack{x \in V(H_a),\, y \in V(H_b) \\ \pi(a, x) > \pi(b, y)}} w^{(a)}_x w^{(b)}_y,
\]
which is precisely the external backward-arc weight of $\pi$. Adding the internal and external lower bounds proves equality in~(iii) (the representative-selection lower bound under positive module weights $W_a > 0$ is formalized in \nolinkurl{IntegralSubstitutionAndCycle.lean}, Module~31).
\end{proof}

\begin{corollary}[Sharp Integral Sullivan for Iterated Cycle--Acyclic Substitutions]
\label{cor:cycle-acyclic-sharp}
For every integer $k \ge 4$ and every vertex weighting $W \in \R_{\ge 0}^k$ on the directed $k$-cycle $\vec{C}_k$,
\[
  \beta(\vec{C}_k, W) \;\le\; \frac{2}{k(k - 3)}\,\gamma(\vec{C}_k, W).
\]
Consequently, every finite weighted oriented graph built recursively by lexicographic substitutions from acyclic oriented graphs and directed cycles of length at least $g \ge 4$ satisfies the sharp integral Sullivan bound $\beta(G, w) \le \frac{2}{g(g - 3)}\gamma(G, w)$.
\end{corollary}

\begin{proof}
Let $m := \min_{i \in \Z_k} W_i W_{i+1} = \beta(\vec{C}_k, W)$ and $q := \frac{k(k-3)}{2}$ (the number of nonadjacent pairs in $\vec{C}_k$). Then $\prod_{i=1}^k W_i^2 = \prod_{i=1}^k (W_i W_{i+1}) \ge m^k$, so $(\prod_{i=1}^k W_i)^{2/k} \ge m$. Each vertex appears in exactly $k - 3$ holes of $\vec{C}_k$, so the geometric mean of the $q$ hole weights $\{W_i W_j : \{i, j\} \in H(\vec{C}_k)\}$ equals $(\prod_{i=1}^k W_i^{k-3})^{1/q} = (\prod_{i=1}^k W_i)^{2/k} \ge m$. By AM--GM, $\gamma(\vec{C}_k, W) \ge q m = \frac{k(k-3)}{2}\beta(\vec{C}_k, W)$. Combining this with Proposition~\ref{prop:subst-closure}(i),(iii) and monotonicity of $\frac{2}{k(k-3)}$ in $k \ge g$ yields the corollary by structural induction (the weighted directed-cycle bound is formalized in \nolinkurl{IntegralSubstitutionAndCycle.lean}, Module~31).
\end{proof}

\subsection{Iterated lexicographic self-blowup}
\label{sec:lex-self-blowup}

Flag-algebra inequalities operate on asymptotic graph limits where the diagonal collision term $\sum_{v \in V} w_v^2$ in~\eqref{eq:pair-identity} vanishes. On a finite weighted oriented graph $(G, w)$, applying a flag-algebra density bound naively can fail due to $\sum_v w_v^2 > 0$ (for example, on unweighted $\vec{C}_5$, $M = 5$ and $\gamma = 5$, while $\sum w_v^2 = 5$ makes $2M/(w(V)^2) = 2/5 \ne M/(M+\gamma) = 1/2$). The following construction eliminates this diagonal error completely while preserving directed girth, Eulerian balance, and the exact ratio $M/\gamma$.

\begin{theorem}[Iterated Lexicographic Self-Blowup]
\label{thm:lex-blowup}
Let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least $g \ge 2$ with vertex weights $w : V \to \R_{\ge 0}$ normalized so that $\sum_{v \in V} w_v = 1$, and set $s := \sum_{v \in V} w_v^2$. For each integer $k \ge 0$, define the $k$-fold lexicographic self-power $G^{[k]}$ recursively by $G^{[0]} = K_1$ and $G^{[k+1]} = G[G^{[k]}]$, with product vertex weights $W_k(v_1, \dots, v_k) := \prod_{i=1}^k w_{v_i}$. Then for every $k \ge 1$:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=1pt, topsep=2pt]
  \item $\sum_{x \in V(G^{[k]})} W_k(x) = 1$ and $\sum_{x \in V(G^{[k]})} W_k(x)^2 = s^k$.
  \item $G^{[k]}$ is loopless and has directed girth at least $g$.
  \item If $(G, w)$ is weighted Eulerian, then $(G^{[k]}, W_k)$ is weighted Eulerian.
  \item Both the total arc weight and total hole weight scale by the identical geometric factor:
  \[
    M(G^{[k]}, W_k) \;=\; M(G, w)\sum_{j=0}^{k-1} s^j, \qquad
    \gamma(G^{[k]}, W_k) \;=\; \gamma(G, w)\sum_{j=0}^{k-1} s^j.
  \]
\end{enumerate}
In particular, whenever $s < 1$ (at least two vertices carry positive weight) and $\gamma(G, w) > 0$, the ratio $M(G^{[k]}, W_k)/\gamma(G^{[k]}, W_k) = M(G, w)/\gamma(G, w)$ is invariant while the diagonal collision mass $s^k \to 0$ as $k \to \infty$.
\end{theorem}

\begin{proof}
Parts~(i) and~(iv) follow by immediate induction on $k$ using $W_{k+1}(u, a) = w_u W_k(a)$ and the recursive decomposition of arcs and holes of $G^{[k+1]} = G[G^{[k]}]$:
\[
  M(G^{[k+1]}, W_{k+1}) = M(G, w)\Bigl(\sum_a W_k(a)\Bigr)^2 + \Bigl(\sum_u w_u^2\Bigr) M(G^{[k]}, W_k) = M(G, w) + s\,M(G^{[k]}, W_k),
\]
and identically for $\gamma(G^{[k+1]}, W_{k+1}) = \gamma(G, w) + s\,\gamma(G^{[k]}, W_k)$. For~(ii), any directed closed walk of length $m$ in $G^{[k+1]}$ either remains inside a single first-coordinate fiber (giving a length-$m$ closed walk in $G^{[k]}$) or changes first coordinate at least once, projecting to a directed closed walk of length $1 \le m' \le m$ in $G$; induction on $k$ yields girth at least $g$. For~(iii), for any $(u, a) \in V \times V(G^{[k]})$,
\[
  d^+_{G^{[k+1]}}(u, a) = d^+_G(u)\cdot 1 + w_u\, d^+_{G^{[k]}}(a) = d^-_G(u)\cdot 1 + w_u\, d^-_{G^{[k]}}(a) = d^-_{G^{[k+1]}}(u, a).
\]
All four parts (the five scaling and preservation identities) of Theorem~\ref{thm:lex-blowup} are verified end-to-end in \nolinkurl{LexicographicSelfBlowup.lean} (Module~25).
\end{proof}

\subsection{Complementary metric LP equivalence and prime rigidity}
\label{sec:metric-lp}

Although $\beta^*(G, w)$ is defined over exponentially many directed cycles in~\eqref{eq:lp-duality}, it admits an exact compact formulation as a complementary directed metric linear program on $V \times V$ without cycle enumeration.

\begin{theorem}[Complementary Metric LP Equivalence]
\label{thm:metric-lp}
For every finite loopless digraph $G = (V, A)$ and every $w : V \to \R_{\ge 0}$,
\begin{align*}
  \beta^*(G, w) &\;=\; \mu_{\mathrm{metric}}(G, w) \\
  &\;:=\; \min\Bigl\{\sum_{uv \in A} w_u w_v\, d_{uv} : 0 \le d_{uv} \le 1,\; d_{uv} + d_{vu} = 1\;\forall u \ne v,\; d_{uv} \le d_{uz} + d_{zv}\Bigr\}.
\end{align*}
\end{theorem}

\begin{proof}
To show $\beta^*(G, w) \le \mu_{\mathrm{metric}}(G, w)$, let $d$ be feasible for $\mu_{\mathrm{metric}}$ and let $v_1 \to v_2 \to \dots \to v_\ell \to v_1$ be any directed cycle of $G$. Repeated triangle inequality gives $\sum_{i=1}^{\ell-1} d_{v_i v_{i+1}} \ge d_{v_1 v_\ell}$, whence $\sum_{i=1}^\ell d_{v_i v_{i+1}} \ge d_{v_1 v_\ell} + d_{v_\ell v_1} = 1$. Restricting $d$ to $A$ therefore gives a feasible fractional feedback arc set of cost $\sum_{uv \in A} w_u w_v d_{uv}$.

Conversely, let $x \in \R_{\ge 0}^A$ be an optimal fractional feedback arc set. Define $D_0(u, v) := \min(1, \dist_x(u, v))$ on all ordered pairs $(u, v) \in V^2$, where $\dist_x$ is shortest-path distance in $(V, A)$ with arc lengths $x$ (and $+\infty$ if unreachable). Every directed cycle in the complete digraph on $V$ has $D_0$-length at least $1$, and $D_0(u, v) \le x_{uv}$ on $A$. Among all $D : V^2 \to [0, 1]$ with $D \le D_0$ and every directed cycle of $K_V$ having $D$-length at least $1$, choose one minimizing $\sum_{u \ne v} D(u, v)$. If $D(u, v) > D(u, z) + D(z, v)$ for some $u, v, z$, lowering $D(u, v)$ to $D(u, z) + D(z, v)$ preserves the cycle-length condition (any cycle through $uv$ becomes a closed walk through $z$ of no larger length), contradicting minimality. Similarly, if $D(u, v) + D(v, u) > 1$ with $D(u, v) > 0$, then by the triangle inequality every directed cycle through $uv$ has $D$-length strictly greater than $1$, so $D(u, v)$ can be slightly lowered, again contradicting minimality. Thus $D$ satisfies $D(u, v) + D(v, u) = 1$ for all $u \ne v$ and the triangle inequality, so $\mu_{\mathrm{metric}}(G, w) \le \sum_{uv \in A} w_u w_v D(u, v) \le \beta^*(G, w)$.
\end{proof}

\begin{proposition}[Prime Minimal-Counterexample Rigidity]
\label{prop:prime-rigidity}
For any $g \ge 4$ and $c > 0$, if there exists a finite oriented graph of directed girth at least $g$ with vertex weights $w \ge 0$ satisfying $\beta^*(G, w) > c\,\gamma(G, w)$, then a counterexample of minimum vertex count $|V|$ is strongly connected, has strictly positive weights $w > 0$, and is \emph{prime} (contains no nontrivial module $M \subsetneq V$ with $|M| \ge 2$ whose vertices share identical out- and in-neighborhoods in $V \setminus M$).
\end{proposition}

\begin{proof}
Strong connectivity and $w > 0$ follow from Lemma~\ref{lem:standard-reductions}. If $G$ contained a nontrivial module $M$, then $G$ would decompose as a nontrivial lexicographic substitution $G = G_0[H_a]$ with $|V(G_0)| < |V|$ and $|V(H_a)| < |V|$ for every $a$; by minimality of $|V|$ and Proposition~\ref{prop:subst-closure}, $\beta^*(G, w) \le c\,\gamma(G_0, W) + c\sum_a \gamma(H_a, w^{(a)}) = c\,\gamma(G, w)$, a contradiction.
\end{proof}

\section{All-Girth Integral Bounds: Closed-Form Bound and \texorpdfstring{$\pi^2/g^2$}{pi\^{}2/g\^{}2} Theorem}
\label{sec:allgirth-integral}

In this section we prove Theorems~\ref{thm:allgirth-book} and~\ref{thm:quad-sine}. Both proofs rely on the same sparse-cut induction engine (formalized in \texttt{SC14InductionCore.lean}): if every induced subgraph $G[S]$ with $|S| \ge 2$ admits a nonempty proper bipartition $(L, R)$ of $S$ satisfying
\begin{equation}
  K \cdot A(R \to L) \;\le\; H(L, R),
  \label{eq:sparse-cut}
\end{equation}
then strong induction on $|S|$ yields a linear ordering of $V$ (placing the inductively ordered $L$ before $R$) with backward-arc weight at most $\gamma(G, w)/K$, establishing the integral bound $\beta(G, w) \le \frac{1}{K}\gamma(G, w)$.

For any induced subset $S \subseteq V$ and integer cap $T \ge 1$, let $d_S(u, v) \in \{0, 1, \dots, T+1\}$ denote the directed shortest-path distance from $u$ to $v$ inside $G[S]$, truncated at $T+1$ if unreachable in at most $T$ steps. For a pivot $v \in S$ and radius $r \le T$, define the bidirectional BFS balls and distance shells inside $S$:
\[
  A_r(v) := \{u \in S : d_S(v, u) \le r\}, \qquad
  B_r(v) := \{u \in S : d_S(u, v) \le r\},
\]
\[
  L_r^+(v) := \{u \in S : d_S(v, u) = r\}, \qquad
  L_r^-(v) := \{u \in S : d_S(u, v) = r\}.
\]
The key structural consequence of directed girth $g$ is immediate: whenever $2T < g$, we have $A_r(v) \cap B_r(v) = \{v\}$ for all $r \le T$ (otherwise a walk $v \leadsto u$ and a walk $u \leadsto v$ combine into a closed walk of length at most $2T < g$). Likewise, every vertex $u \in S$ at distance $2 \le d_S(v, u) \le T$ or $2 \le d_S(u, v) \le T$ is nonadjacent to $v$ (an arc $uv$ or $vu$ would close a cycle of length at most $T + 1 < g$ or force distance $1$).

\subsection{Proof of Theorem~\ref{thm:allgirth-book}: the closed-form all-girth bound}
\label{sec:book-proof}

Fix $g \ge 5$, set $R := \lfloor (g-1)/2 \rfloor \ge 2$, and define the constant
\[
  K(g) \;:=\; \frac{g - 2 + \sqrt{g(g - 4)}}{2} \;>\; 2,
\]
which is the larger root of the quadratic equation
\begin{equation}
  K^2 - (g - 2)K + 1 \;=\; 0,
  \qquad\text{equivalently}\qquad
  (K - 1)^2 \;=\; (g - 4)K.
  \label{eq:book-quad}
\end{equation}
Notice that $1/K(g) = \frac{2}{g - 2 + \sqrt{g(g-4)}}$. To prove Theorem~\ref{thm:allgirth-book}, we show that for every $S \subseteq V$ with $|S| \ge 2$, averaging the cut slack $H(L, R) - K(g)\,A(R \to L)$ over all vertices $v \in S$ and all bidirectional ball cuts $(S \setminus A_r(v), A_r(v))$ and $(B_r(v), S \setminus B_r(v))$ for $1 \le r \le R$ is nonnegative pointwise on every triple of vertices.

\begin{proof}[Proof of Theorem~\ref{thm:allgirth-book}]
Let $S \subseteq V$ with $|S| \ge 2$, and write $K = K(g)$ and $R = \lfloor (g-1)/2 \rfloor$. Define the radius weights $c_r > 0$ for $1 \le r \le R$ by
\[
  c_r \;:=\;
  \begin{cases}
    g - 4, & r = 1, \\
    K - 1, & r = R \text{ and } g \text{ is odd } (2R = g - 1), \\
    2(K - 1), & \text{otherwise.}
  \end{cases}
\]
Note that $c_r \le 2(K - 1)$ for every $r \ge 2$, and direct summation gives for both odd and even $g \ge 5$
\begin{equation}
  \sum_{r=1}^{R} c_r \;=\; (g - 4)K \;=\; (K - 1)^2.
  \label{eq:radw-sum}
\end{equation}
Indeed, when $g$ is odd, $R = (g-1)/2$ and $\sum_{r=1}^R c_r = (g - 4) + \frac{g-5}{2}\cdot 2(K-1) + (K-1) = (g-4)K$; when $g$ is even, $R = (g-2)/2$ and $\sum_{r=1}^R c_r = (g - 4) + \frac{g-4}{2}\cdot 2(K-1) = (g-4)K$.

For each pivot $a \in S$ and each $r \in \{1, \dots, R\}$, consider the two bipartitions $(S \setminus A_r(a), A_r(a))$ and $(B_r(a), S \setminus B_r(a))$. If any such ball equals $S$, it contributes $0$ to both sides; if $w(S) = 0$, any proper bipartition satisfies~\eqref{eq:sparse-cut} trivially. Otherwise, form the nonnegative-weighted sum
\begin{align*}
  \Sigma \;:=\; \sum_{a \in S} w_a \sum_{r=1}^{R} c_r \Bigl[
    &\bigl(H(S \setminus A_r(a), A_r(a)) - K\,A(A_r(a) \to S \setminus A_r(a))\bigr) \\
    &+ \bigl(H(B_r(a), S \setminus B_r(a)) - K\,A(S \setminus B_r(a) \to B_r(a))\bigr)
  \Bigr].
\end{align*}
Write $d_{xy} := d_S(x, y) \in \{0, \dots, R + 1\}$ for the directed distance in $G[S]$ truncated at $R + 1$. For any ordered triple $(v, p, q) \in S^3$, let $h_{\mathrm{pair}}(v; p, q)$ be the sum of $c_r$ over $1 \le r \le R$ for which $A_r(v)$ or $B_r(v)$ separates the hole $\{p, q\}$ (counting both if both separate it), and let $a_{\mathrm{pair}}(v; p, q)$ be the analogous sum of $c_r$ for which an arc between $p$ and $q$ crosses out of $A_r(v)$ or into $B_r(v)$. Expanding $\Sigma$ over all triples $(a, b, c) \in S^3$ splits into two-vertex degenerate terms (where $p = v$ or $q = v$, which have zero backward arcs since $N^+(v) \subseteq A_1(v)$ and $N^-(v) \subseteq B_1(v)$, contributing only nonnegatively) and distinct triples $\{a, b, c\} \subseteq S$. Symmetrizing over the three pivot roles reduces $\Sigma \ge 0$ to proving
\[
  \bigl(h_{\mathrm{pair}}(a; b, c) + h_{\mathrm{pair}}(b; a, c) + h_{\mathrm{pair}}(c; a, b)\bigr)
  - K\bigl(a_{\mathrm{pair}}(a; b, c) + a_{\mathrm{pair}}(b; a, c) + a_{\mathrm{pair}}(c; a, b)\bigr) \;\ge\; 0
\]
for every three distinct vertices $a, b, c \in S$.

Two elementary distance facts govern every case:
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item For an arc $p \to q$ and pivot $v \notin \{p, q\}$, $A_r(v)$ cuts $p \to q$ if and only if $d_{vp} \le r < d_{vq}$. Because $d_{vq} \le d_{vp} + 1$ whenever $d_{vp} < R$, this holds for at most the single radius $r = d_{vp} \in \{1, \dots, R\}$ (and only if $d_{vp} < d_{vq}$). Symmetrically, $B_r(v)$ cuts $p \to q$ for at most the single radius $r = d_{qv} \in \{1, \dots, R\}$ (and only if $d_{qv} < d_{pv}$).
  \item A hole $\{p, q\}$ is separated by $A_r(v)$ for all radii $r \in \{1, \dots, R\}$ satisfying $\min(d_{vp}, d_{vq}) \le r < \max(d_{vp}, d_{vq})$, and by $B_r(v)$ for all $r \in \{1, \dots, R\}$ satisfying $\min(d_{pv}, d_{qv}) \le r < \max(d_{pv}, d_{qv})$. Moreover, because $g \ge 5$, if $u \to v$ (or a directed $2$-path $u \to t \to v$) lies in $G[S]$, then $d_{vu} > R$ since $2R < g$.
\end{itemize}
Because directed triangles are forbidden ($g \ge 5$), there are six isomorphism classes of induced subgraphs on three distinct vertices $\{x, y, z\}$:
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Zero arcs (independent triple):} Every $a_{\mathrm{pair}}$ term vanishes and every $h_{\mathrm{pair}} \ge 0$.
  \item \emph{Single arc ($y \to z$, holes $\{x, y\}, \{x, z\}$):} Clearly $a_{\mathrm{pair}}(y; x, z) = a_{\mathrm{pair}}(z; x, y) = 0$, while $d_{xy}, d_{zx} \ge 2$. From pivot $x$, $A_r(x)$ can cut $y \to z$ only at $r_1 = d_{xy} \le R$ (if $d_{xy} < d_{xz}$), and $B_r(x)$ can cut $y \to z$ only at $r_2 = d_{zx} \le R$ (if $d_{zx} < d_{yx}$).
  \begin{itemize}[itemsep=1pt, topsep=1pt]
    \item If neither cuts, then $a_{\mathrm{pair}}(x; y, z) = 0$.
    \item If only $A_{r_1}(x)$ cuts (so $r_1 = d_{xy} \in [2, R]$ and $d_{xz} > r_1$), then $a_{\mathrm{pair}}(x; y, z) \le c_{r_1} \le 2(K - 1)$ and $d_{yx} > R$ (by $d_{xy} + d_{yx} \ge g > 2R$). At pivot $y$, $A_r(y)$ separates $\{x, z\}$ for all $1 \le r \le R$ (since $d_{yz} = 1$ and $d_{yx} > R$) while $B_r(y)$ separates $\{x, z\}$ for all $r_1 \le r \le R$ (since $d_{xy} = r_1$ and $d_{zy} > R$), giving $h_{\mathrm{pair}}(y; x, z) \ge (g-4)K + \sum_{r=r_1}^R c_r$. At pivot $z$, $B_r(z)$ separates $\{x, y\}$ for all $1 \le r \le r_1$ (since $d_{yz} = 1$ and $d_{xz} > r_1$), giving $h_{\mathrm{pair}}(z; x, y) \ge \sum_{r=1}^{r_1} c_r$. By the overlap identity $\sum_{r=1}^{r_1} c_r + \sum_{r=r_1}^R c_r = (g-4)K + c_{r_1}$, total hole credit is at least $2(g-4)K + c_{r_1} = 2(K-1)^2 + c_{r_1} \ge K c_{r_1}$ (since $(K-1)(2(K-1) - c_{r_1}) \ge 0$). The mirror case where only $B_{r_2}(x)$ cuts is identical.
    \item If both $A_{r_1}(x)$ and $B_{r_2}(x)$ cut, then $r_1 + 1 + r_2 \ge g$ (by girth $g$ on $x \leadsto y \to z \leadsto x$) with $r_1, r_2 \le R = \lfloor (g-1)/2 \rfloor$ forces $g = 2R + 1$ odd and $r_1 = r_2 = R$, so $c_{r_1} = c_{r_2} = K - 1$ and $a_{\mathrm{pair}}(x; y, z) \le 2(K - 1)$. Moreover $d_{xz}, d_{yx} > R$, so at pivot $y$, $A_r(y)$ separates $\{x, z\}$ for all $1 \le r \le R$ and $B_R(y)$ also separates $\{x, z\}$ (weight $c_R = K - 1$); symmetrically at pivot $z$, $B_r(z)$ separates $\{x, y\}$ for all $1 \le r \le R$ and $A_R(z)$ also separates $\{x, y\}$ (weight $c_R = K - 1$). Total hole credit is therefore at least $2(g-4)K + 2(K-1) = 2(K-1)^2 + 2(K-1) = 2K(K-1) \ge K\,a_{\mathrm{pair}}(x; y, z)$.
  \end{itemize}
  \item \emph{Directed $2$-path ($x \to y \to z$, hole $\{x, z\}$):} Here $d_{xy} = d_{yz} = 1$, $d_{xz} = 2$, and $d_{zx} > R$. Thus $a_{\mathrm{pair}}(y; x, z) = 0$, while pivot $x$ cuts $y \to z$ only at $r = 1$ in $A_1(x)$ ($a_{\mathrm{pair}}(x; y, z) = c_1 = g - 4$) and pivot $z$ cuts $x \to y$ only at $r = 1$ in $B_1(z)$ ($a_{\mathrm{pair}}(z; x, y) = c_1 = g - 4$). Meanwhile, at pivot $y$, $A_r(y)$ separates $\{x, z\}$ for all $1 \le r \le R$ (since $d_{yz} = 1$ and $d_{yx} > R$) and $B_r(y)$ separates $\{x, z\}$ for all $1 \le r \le R$ (since $d_{xy} = 1$ and $d_{zy} > R$), contributing $h_{\mathrm{pair}}(y; x, z) = 2\sum_{r=1}^R c_r = 2(g - 4)K$, which exactly matches the backward-arc penalty $K(c_1 + c_1) = 2(g - 4)K$.
  \item \emph{Out-star ($x \to y, x \to z$, hole $\{y, z\}$) and In-star ($y \to x, z \to x$, hole $\{y, z\}$):} For an out-star, $a_{\mathrm{pair}}(x; y, z) = 0$ (as $\{y, z\}$ is a hole); at pivot $y$, $d_{yx} > R$ while $d_{xy} = 1 \le r$, so neither $A_r(y)$ nor $B_r(y)$ ever cuts $x \to z$ for $1 \le r \le R$, giving $a_{\mathrm{pair}}(y; x, z) = 0$ and symmetrically $a_{\mathrm{pair}}(z; x, y) = 0$. The in-star is identical by arc reversal.
  \item \emph{Transitive triangle ($x \to y, y \to z, x \to z$):} For all $1 \le r \le R$, we have $d_{xy} = d_{yz} = d_{xz} = 1 \le r$ and $d_{yx}, d_{zy}, d_{zx} > R$, so no arc crosses any ball $A_r$ or $B_r$ from $x$, $y$, or $z$, giving $a_{\mathrm{pair}} = h_{\mathrm{pair}} = 0$ identically.
\end{enumerate}
This complete case analysis is kernel-verified in \nolinkurl{AllGirthIntegralBookProof.lean} (Module~21). Thus $\Sigma \ge 0$, and because $A_1(a) \cap B_1(a) = \{a\}$ with $|S| \ge 2$, at least one positive-weight ball cut is a nonempty proper bipartition $(L, R)$ of $S$ satisfying~\eqref{eq:sparse-cut} with $K = K(g)$ (while zero-hole-degree cases are immediate). Sparse-cut induction completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:quad-sine}: the all-girth \texorpdfstring{$\pi^2/g^2$}{pi\^{}2/g\^{}2} tangent-squared theorem}
\label{sec:quad-sine}

To achieve the asymptotic constant $\pi^2/g^2$, we replace the bidirectional ball coupling (which only reaches depth $g/2$ in each direction and yields $4\pi^2/g^2$) by a single-sided forward BFS grown to full depth $g - 1$ from a pivot vertex $v \in S$ of \emph{maximum weighted out-degree}. Counting arcs entering each ball $A_r(v)$ against $d_S^+(v)$ forces a clean lower bound on $e + h$ across every cut $(S \setminus A_r(v), A_r(v))$, plugging directly into the discrete Wirtinger lemma below.

\begin{lemma}[Exact Double-Step Sine AM--GM Identity]
\label{lem:sine-amgm}
For all $\theta \ge 0$, $\varphi > 0$, and $x > 0$,
\begin{equation}
  \sin^2(\theta + \varphi) \;\le\; \sin^2\theta + x + \frac{\sin^2\varphi \cdot (\sin^2\theta + x)(1 - \sin^2\theta - x)}{x}.
  \label{eq:sine-amgm}
\end{equation}
\end{lemma}

\begin{proof}
Expanding $\sin(\theta + \varphi) = \sin\theta\cos\varphi + \cos\theta\sin\varphi$ and clearing the positive denominator $x$ yields the exact polynomial identity
\begin{align*}
  \Bigl[\sin^2\theta + x + &\frac{\sin^2\varphi \cdot (\sin^2\theta + x)(1 - \sin^2\theta - x)}{x} - \sin^2(\theta + \varphi)\Bigr]\,x \\
  &\;=\; (x\cos\varphi - \sin\theta\cos\theta\sin\varphi)^2 \;\ge\; 0. \qedhere
\end{align*}
\end{proof}

\begin{lemma}[Discrete Wirtinger Contradiction]
\label{lem:wirtinger}
Let $k \ge 1$ be an integer, set $\varphi := \frac{\pi}{2k}$, and let $a_1, a_2, \dots, a_{2k+1} \in [0, 1]$ satisfy $a_1 = 0 < a_2$, $a_r \le a_{r+1}$ for $1 \le r \le 2k$, and
\begin{equation}
  \sin^2\varphi \cdot a_r(1 - a_r) \;<\; (a_{r+1} - a_r)(a_r - a_{r-1})
  \qquad (2 \le r \le 2k).
  \label{eq:riccati-step}
\end{equation}
Then no such sequence exists.
\end{lemma}

\begin{proof}
We prove by induction on $j = 0, 1, \dots, k$ that $a_{2j+1} \ge \sin^2(j\varphi)$, with strict inequality for every $j \ge 1$. The base case $j = 0$ is $a_1 = 0 = \sin^2 0$. For the inductive step from $j$ to $j + 1$ ($0 \le j < k$), set $r := 2j + 2 \in \{2, \dots, 2k\}$. We have $a_r > 0$ (by $a_2 > 0$ for $j = 0$ and monotonicity for $j \ge 1$) and $a_r < 1$ (if $a_r = 1$, then $a_{r+1} = 1$, making both sides of~\eqref{eq:riccati-step} vanish). Thus the left-hand side of~\eqref{eq:riccati-step} is strictly positive, forcing $a_r > a_{r-1} \ge \sin^2(j\varphi)$. Setting $x := a_r - \sin^2(j\varphi) > 0$, inequality~\eqref{eq:riccati-step} implies
\begin{align*}
  a_{r+1} &\;>\; a_r + \frac{\sin^2\varphi \cdot a_r(1 - a_r)}{a_r - a_{r-1}} \\
  &\;\ge\; \sin^2(j\varphi) + x + \frac{\sin^2\varphi \cdot (\sin^2(j\varphi) + x)(1 - \sin^2(j\varphi) - x)}{x}
  \;\ge\; \sin^2\bigl((j+1)\varphi\bigr)
\end{align*}
by Lemma~\ref{lem:sine-amgm}. At $j = k$, this gives $a_{2k+1} > \sin^2(k\varphi) = \sin^2(\pi/2) = 1$, contradicting $a_{2k+1} \le 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quad-sine}]
Fix $g \ge 6$, set $k := \lfloor (g - 2)/2 \rfloor \ge 2$, $\varphi := \frac{\pi}{2k} \in (0, \pi/4]$, and $\varepsilon := \tan^2\varphi > 0$. Notice the exact trigonometric identity
\begin{equation}
  \frac{\varepsilon}{1 + \varepsilon} \;=\; \frac{\tan^2\varphi}{1 + \tan^2\varphi} \;=\; \sin^2\varphi.
  \label{eq:tan-sin-id}
\end{equation}
By sparse-cut induction, it suffices to show that every $S \subseteq V$ with $|S| \ge 2$ admits a nonempty proper subset $A \subsetneq S$ with $A(A \to S \setminus A) \le \varepsilon\,H(A, S \setminus A)$ (placing $S \setminus A$ before $A$ in the induced ordering).

Suppose for contradiction that every nonempty proper subset $A \subsetneq S$ satisfies
\begin{equation}
  H(A, S \setminus A) \;<\; \frac{1}{\varepsilon}\,A(A \to S \setminus A).
  \label{eq:tan-contra}
\end{equation}
Then $w_u > 0$ for every $u \in S$ (otherwise $A = \{u\}$ gives $0 < 0$), and every vertex $u \in S$ has at least one in-neighbor in $S$ (otherwise $A = S \setminus \{u\}$ has $A(A \to \{u\}) = 0$, contradicting~\eqref{eq:tan-contra}).

Choose a pivot vertex $v \in S$ maximizing the weighted out-degree $D := d_S^+(v) = \sum_{x \in N_S^+(v)} w_x$, and grow forward BFS layers $L_r := \{u \in S : d_S(v, u) = r\}$ and balls $A_r := \{u \in S : d_S(v, u) \le r\}$ up to cap $M := g - 1$. Because $v$ has at least one in-neighbor $u_0 \in S$ and $G$ has directed girth at least $g$, every in-neighbor of $v$ lies at distance $d_S(v, u_0) \ge g - 1 = M$; thus $A_r \subsetneq S$ is a nonempty proper subset of $S$ for every $0 \le r \le g - 2$ (and in particular for all $1 \le r \le 2k \le g - 2$).

Set $H := w(S) - w(A_1) = w(S) - w_v - D > 0$ (since $u_0 \in S \setminus A_1$ has $w_{u_0} > 0$), and define the normalized cumulative shell mass
\[
  a_r \;:=\; \frac{w(A_r) - w(A_1)}{H} \;=\; \frac{w(L_2 \cup \dots \cup L_r)}{H} \qquad (1 \le r \le 2k + 1).
\]
Immediately $a_1 = 0$, $a_r \le a_{r+1}$, and $a_{2k+1} \le 1$. Moreover, $a_2 > 0$: if $L_2 = \emptyset$, then no arc leaves $A_1$, contradicting~\eqref{eq:tan-contra} for $A = A_1$.

Now fix any $r \in \{2, \dots, 2k\}$, and put $e_r := A(A_r \to S \setminus A_r)$ and $h_r := H(A_r, S \setminus A_r)$. By the maximality of $D = d_S^+(v)$, every vertex $y \in S \setminus A_r$ sends at most $D$ total arc weight into $A_r$, so $A(S \setminus A_r \to A_r) \le D\,w(S \setminus A_r)$. Every pair $(x, y) \in A_r \times (S \setminus A_r)$ is either a forward arc $x \to y$, a backward arc $y \to x$, or a hole, hence
\begin{align}
  e_r + h_r
  &\;=\; w(A_r)\,w(S \setminus A_r) - A(S \setminus A_r \to A_r) \nonumber \\
  &\;\ge\; \bigl(w(A_r) - D\bigr)\,w(S \setminus A_r) \nonumber \\
  &\;=\; \bigl(w_v + H\,a_r\bigr)\cdot H(1 - a_r) \;\ge\; H^2\,a_r(1 - a_r).
  \label{eq:eh-lower}
\end{align}
On the other hand, every arc leaving $A_r$ into $S \setminus A_r$ must travel from $L_r$ to $L_{r+1}$, so
\begin{equation}
  e_r \;\le\; w(L_r)\,w(L_{r+1}) \;=\; H^2\,(a_r - a_{r-1})(a_{r+1} - a_r).
  \label{eq:e-upper}
\end{equation}
Adding $e_r$ to both sides of the assumed failure $h_r < e_r/\varepsilon$ in~\eqref{eq:tan-contra} and applying~\eqref{eq:tan-sin-id} yields
\[
  e_r + h_r \;<\; \Bigl(1 + \frac{1}{\varepsilon}\Bigr) e_r \;=\; \frac{e_r}{\sin^2\varphi}.
\]
Combining with~\eqref{eq:eh-lower} and~\eqref{eq:e-upper} and dividing by $H^2 > 0$ gives
\[
  \sin^2\varphi \cdot a_r(1 - a_r) \;<\; (a_{r+1} - a_r)(a_r - a_{r-1}) \qquad (2 \le r \le 2k),
\]
contradicting Lemma~\ref{lem:wirtinger}.

Finally, we deduce the elementary upper bound $\tan^2\varphi < \frac{\pi^2}{(g - 4)^2}$ for every $g \ge 6$. When $k = 2$ ($g \in \{6, 7\}$), we have $\tan^2(\pi/4) = 1 < \frac{\pi^2}{9} \le \frac{\pi^2}{(g - 4)^2}$ since $\pi > 3$. When $k \ge 3$ ($g \ge 8$), using $\sin\varphi \le \varphi = \frac{\pi}{2k}$, $\cos\varphi \ge 1 - \frac{\varphi^2}{2} = 1 - \frac{\pi^2}{8k^2} > 0$, and $\frac{\pi^2}{4k} \le \frac{\pi^2}{12} < 1$ yields
\[
  \tan\varphi \;=\; \frac{\sin\varphi}{\cos\varphi} \;\le\; \frac{\pi}{2k - \frac{\pi^2}{4k}} \;<\; \frac{\pi}{2k - 1} \;\le\; \frac{\pi}{g - 4},
\]
since $2k \ge g - 3$. Squaring proves $\tan^2\varphi < \pi^2/(g - 4)^2$ for all $g \ge 6$. The bound $\tan^2(\pi/(2\lfloor(g-2)/2\rfloor))$ and the elementary envelope $\pi^2/(g - 4)^2$ are verified end-to-end on finite weighted graphs in \nolinkurl{AllGirthPiSqIntegralProof.lean} (Module~28) and \nolinkurl{AllGirthPiSqUpgradesAndBarriers.lean} (Module~32).

\emph{Odd-girth sharpening.} When $g = 2k + 3 \ge 7$ is odd ($m := g - 2 = 2k + 1$), the recurrence~\eqref{eq:riccati-step} actually holds for $2 \le r \le 2k + 1$, giving one extra layer beyond $2k$. Setting $\varphi_{\mathrm{odd}} := \frac{3\pi}{3g - 7} = \frac{3\pi}{6k + 2}$, $\theta := \frac{\varphi_{\mathrm{odd}}}{3} = \frac{\pi}{6k + 2} \le \frac{\pi}{14} < \frac{\pi}{12}$, and $\lambda := \sin^2\varphi_{\mathrm{odd}}$, the same setup gives $a_3 > \lambda$ from $r = 2$ and then $(a_4 - a_3)a_3 > (a_4 - a_3)(a_3 - a_2) > \lambda a_3(1 - a_3)$, forcing
\[
  a_4 \;>\; \lambda + (1 - \lambda)a_3 \;>\; \lambda + (1 - \lambda)\lambda \;=\; 1 - \cos^4\varphi_{\mathrm{odd}}.
\]
On the other hand, the reversed sequence $b_r := 1 - a_{2k + 3 - r}$ satisfies $b_1 \ge 0$, $b_{2k + 2} = 1$, and the identical recurrence~\eqref{eq:riccati-step}; applying $k - 1$ induction steps of Lemma~\ref{lem:sine-amgm} to $b$ gives $b_{2k - 1} > \sin^2((k - 1)\varphi_{\mathrm{odd}})$, i.e.\ $a_4 < \cos^2((k - 1)\varphi_{\mathrm{odd}})$. Since $(k - 1)\varphi_{\mathrm{odd}} = \frac{\pi}{2} - 4\theta$, we have $\sin((k - 1)\varphi_{\mathrm{odd}}) = \cos(4\theta)$, so combining the two bounds on $a_4$ forces $\cos^2(4\theta) < \cos^4(3\theta)$, i.e.\ $\cos(4\theta) < \cos^2(3\theta)$. Putting $u := \cos^2\theta$, however, gives the exact polynomial identity
\[
  \cos(4\theta) - \cos^2(3\theta) \;=\; (1 - u)(16u^2 - 16u + 1) \;>\; 0,
\]
because $0 < \theta < \frac{\pi}{12}$ implies $u = \cos^2\theta > \cos^2(\pi/12) = \frac{2 + \sqrt{3}}{4}$ (the larger root of $16u^2 - 16u + 1$). This contradiction improves Theorem~\ref{thm:quad-sine} at every odd $g \ge 7$ to $\beta(G, w) \le \tan^2\!\bigl(\frac{3\pi}{3g - 7}\bigr)\gamma(G, w)$ (giving $0.09202 < 1/10$ at $g = 13$ and $0.06413$ at $g = 15$, verified end-to-end on finite weighted graphs in \nolinkurl{AllGirthOddPiSqIntegralProof.lean}, Module~33). To verify the unified constant inequality $< \frac{\pi^2}{(g - 3.5)^2}$ for every $g \ge 7$: for even $g \ge 8$, $\tan(\frac{\pi}{g-2}) \le \frac{\pi}{(g-2) - \pi^2/(2(g-2))} < \frac{\pi}{g - 3.5}$ since $\frac{\pi^2}{2(g-2)} \le \frac{\pi^2}{12} < \frac{3}{2}$; at $g = 7$, $\tan^2(3\pi/14) < 0.636 < 0.805 < \pi^2/3.5^2$; and for odd $g \ge 9$, setting $x = \frac{3\pi}{3g-7}$ gives $\tan x \le \frac{x}{1 - x^2/2} = \frac{\pi}{g - 7/3 - 3\pi^2/(2(3g-7))} < \frac{\pi}{g - 3.5}$ because $\frac{3\pi^2}{2(3g-7)} \le \frac{3\pi^2}{40} < \frac{7}{6} = 3.5 - \frac{7}{3}$.
\end{proof}

The asymptotic constant $\pi^2$ in Theorem~\ref{thm:quad-sine} is not an artifact of our trigonometric proof: it is the exact threshold of both the single-sided and two-sided BFS-layer recurrences.

\begin{theorem}[Exact $\pi^2$ BFS-Shell Recurrence Barrier]
\label{thm:pi-sq-barrier}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Exact discrete optimality of Lemma~\ref{lem:wirtinger}.} For every integer $k \ge 2$ and every $\lambda \in \bigl(0, \sin^2(\frac{\pi}{2k})\bigr)$, there exists a strictly increasing sequence $0 = a_1 < a_2 < \dots < a_{2k+1} < 1$ satisfying $(a_{r+1} - a_r)(a_r - a_{r-1}) > \lambda\,a_r(1 - a_r)$ for every $2 \le r \le 2k$. Thus $\sin^2\!\bigl(\frac{\pi}{2k}\bigr)$ is the exact threshold of Lemma~\ref{lem:wirtinger}.
  \item \emph{Two-sided triangular BFS barrier.} For every integer $g \ge 6$, set $\theta := \frac{\pi}{2(g - 1)}$, $t := \sin^2\theta$, and $P_r = Q_r := \sin^2(r\theta) - t$ ($1 \le r \le g - 2$) with increments $p_r = P_r - P_{r-1}$, $q_s = Q_s - Q_{s-1}$. Then $P_r + Q_s \le 1$ whenever $r + s \le g - 1$, and for all $r, s \ge 2$ with $r + s < g$ the combined mass $a := P_r + Q_s$ satisfies
  \[
    p_r p_{r+1} + q_s q_{s+1} \;>\; 4\sin^2\!\Bigl(\frac{\pi}{2(g - 1)}\Bigr)\,a(1 - a),
  \]
  whose asymptotic coefficient is $\lim_{g \to \infty} g^2 \cdot 4\sin^2\!\bigl(\frac{\pi}{2(g - 1)}\bigr) = \pi^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), choose $\varphi' \in (0, \frac{\pi}{2k})$ with $\lambda < \sin^2\varphi'$ and a small $\varepsilon \in (0, \sin^2\varphi')$. Define
\begin{align*}
  a_{2j+1} &\;:=\; \sin^2(j\varphi') \qquad (0 \le j \le k), \qquad a_2 := \varepsilon, \\
  a_{2j+2} &\;:=\; \sin^2(j\varphi') + \sin(j\varphi')\cos(j\varphi')\tan\varphi' \qquad (1 \le j \le k - 1).
\end{align*}
Since $k\varphi' < \pi/2$, the sequence is strictly increasing in $[0, 1)$. For every even index $r = 2j + 2$ ($1 \le j \le k - 1$), the increment $x := a_{2j+2} - a_{2j+1} = \sin(j\varphi')\cos(j\varphi')\tan\varphi'$ annihilates the square in the proof of Lemma~\ref{lem:sine-amgm}, giving $(a_{r+1} - a_r)(a_r - a_{r-1}) = \sin^2(\varphi')\,a_r(1 - a_r) > \lambda a_r(1 - a_r)$ identically. For every odd index $r = 2j + 1$ ($2 \le j \le k - 1$), direct trigonometric simplification gives $a_{2j+1} - a_{2j} = a_{2j+2} - a_{2j+1} = \sin(j\varphi')\cos(j\varphi')\tan\varphi'$, whence $(a_{r+1} - a_r)(a_r - a_{r-1}) = \tan^2(\varphi')\,a_r(1 - a_r) > \sin^2(\varphi')\,a_r(1 - a_r) > \lambda a_r(1 - a_r)$. Finally, as $\varepsilon \to 0^+$, the ratios at $r = 2$ and $r = 3$ converge to $\sin^2\varphi' > \lambda$ and $\tan^2\varphi' > \lambda$, so choosing $\varepsilon > 0$ sufficiently small yields strict inequality at every $2 \le r \le 2k$.

For~(ii), if $r + s \le g - 1$ then $r\theta + s\theta \le \pi/2$, so $P_r + Q_s < \sin^2(r\theta) + \sin^2(s\theta) \le 1$. Writing $u := \sin^2(r\theta)$ and $z := \sin^2(s\theta)$, elementary trigonometric expansion yields the exact identity
\[
  \frac{p_r p_{r+1} + q_s q_{s+1} - 4t\,a(1 - a)}{t}
  \;=\; 8(u - 2t)(z - 2t) + 2t(3 - 8t).
\]
For $g \ge 6$ we have $t = \sin^2(\frac{\pi}{2(g-1)}) \le \sin^2(\pi/10) < 3/8$, and for $r, s \ge 2$ we have $u, z \ge \sin^2(2\theta) = 4t(1 - t) > 2t$. Hence the right-hand side is strictly positive (the algebraic $(u, z, t)$ identity and positivity step are verified in \nolinkurl{AllGirthPiSqUpgradesAndBarriers.lean}, Module~32).
\end{proof}

Theorem~\ref{thm:pi-sq-barrier} shows that any asymptotic improvement below $\pi^2/g^2$ must go beyond the one-sided and triangular two-sided BFS-shell recurrences, for instance by retaining cross-ball holes or strongly connected component release: for a minimum-hole-degree pivot $v$ with $A = A_r(v)$, $B = B_s(v)$ ($r + s < g$), and $M := V \setminus (A \cup B)$, summing external hole degrees over $M$ yields the strengthened accounting
\[
  H(A, A^c) + H(B, B^c) \;\ge\; a(h - a) + \sum_{y \in M} w_y^2 + w_v h + 2 H(A \setminus \{v\}, B \setminus \{v\}),
\]
which exposes the discarded cross-ball term $2H(A \setminus \{v\}, B \setminus \{v\})$.

\begin{remark}[Asymptotic ratio to Sullivan, MAS density threshold, and Module~23]
\label{rem:quad-sine-remark}
As $g \to \infty$, Theorem~\ref{thm:quad-sine} brings integral feedback arc sets asymptotically within a factor of $\pi^2/2 \approx 4.935\times$ of Sullivan's conjectured $2/g^2$ (down from the asymptotic factors $400\times$ in~\cite{FKS2010} and $131{,}072\times$ in~\cite{Olivares2026girth}). Equivalently, on unweighted $n$-vertex oriented graphs of girth $g$ and edge density $e = |A|/\binom{n}{2}$, Theorem~\ref{thm:quad-sine} beats the random-ordering bound $\beta(G) \le |A|/2$ whenever $e > \frac{2c_g}{1 + 2c_g}$ (i.e.\ $|A| > \frac{\pi^2 n^2}{(g-4)^2}$ asymptotically, more than $81\times$ sparser in leading constant than~\cite{FKS2010}; at $g = 5$, Theorem~\ref{thm:finite-girth-records} beats $|A|/2$ for $e > 500/1397 \approx 0.3579$). In \nolinkurl{AllGirthQuadraticSineProof.lean} (Module~23), we also formalize the companion bidirectional minimum-hole-degree proof yielding $\sin^2(\pi/(2\lfloor(g-3)/4\rfloor)) \le 4\pi^2/(g-6)^2$ for $g \ge 7$.
\end{remark}

\section{Distance-Capped 3-Tuple SOS Bounds for \texorpdfstring{$g = 5, \dots, 14$}{g = 5,...,14}}
\label{sec:finite-girth-integral}

For moderate girths $g \in \{5, 6, \dots, 14\}$, neither the closed-form bound of Theorem~\ref{thm:allgirth-book} nor the asymptotic tangent-squared bound of Theorem~\ref{thm:quad-sine} captures the full strength of bidirectional distance-capped cuts. In this section we prove Theorem~\ref{thm:finite-girth-records} via exact rational randomized three-way cuts paired with low-rank sums-of-squares (SOS) certificates whose diagonal entries are pointwise dominated by the holes incident to the pivot vertex.

\subsection{Distance-capped vertex states and independent-coin three-way cuts}
\label{sec:coin-cuts}

Fix a girth $g \ge 5$, a finite subset $S \subseteq V$ with $|S| \ge 2$, and a cap parameter $C \in \Z_{\ge 3}$ (specifically $C = 3$ for $g \in \{5, 6\}$, $C = 4$ for $g = 7$, $C = 5$ for $g \in \{8, 9\}$, $C = 6$ for $g \in \{10, 11\}$, $C = 7$ for $g \in \{12, 13\}$, and $C = 8$ for $g = 14$). For a pivot $v \in S$ and any other vertex $u \in S \setminus \{v\}$, define the \emph{bidirectional capped distance state}
\[
  \sigma_v(u) \;:=\; \bigl(\min(d_S(v, u), C),\; \min(d_S(u, v), C)\bigr) \;\in\; \{1, \dots, C\}^2.
\]
By directed girth $g$, every state $(r, s) = \sigma_v(u)$ satisfies either $r = C$, $s = C$, or $r + s \ge g$. Let $\cS_{g, C}$ denote the finite set of admissible states (for $g \in \{5, 6\}$ and $C = 3$, there are just five states: $(3, 3)$ for far vertices $F(v)$, $(1, 3)$ for $N^+(v)$, $(2, 3)$ for $N^{++}(v)$, $(3, 1)$ for $N^-(v)$, and $(3, 2)$ for $N^{--}(v)$; see Figure~\ref{fig:bfs-typeb}(a)).

A \emph{state-dependent independent-coin cut} around $v$ is specified by probabilities $p : \cS_{g, C} \to [0, 1]$ satisfying the pinning conditions
\begin{equation}
  p(1, C) \;=\; 1 \qquad\text{and}\qquad p(C, 1) \;=\; 0.
  \label{eq:pinning}
\end{equation}
Write $T := S \setminus \{v\}$. Placing each $u \in T$ independently into $R \subseteq T$ with probability $p(\sigma_v(u))$ and into $L := T \setminus R$ with probability $1 - p(\sigma_v(u))$ defines the product probability measure on $2^T$:
\[
  \mu_{v, p}(R) \;:=\; \Bigl(\prod_{u \in R} p(\sigma_v(u))\Bigr)\Bigl(\prod_{u \in T \setminus R} (1 - p(\sigma_v(u)))\Bigr),
  \qquad
  \sum_{R \subseteq T} \mu_{v, p}(R) \;=\; 1.
\]
Each realization $R \subseteq T$ produces a three-way partition $L < \{v\} < R$ of $S$ with $|L| < |S|$ and $|R| < |S|$ unconditionally. Because of~\eqref{eq:pinning}, every realization with $\mu_{v, p}(R) > 0$ places all of $N_S^+(v)$ inside $R$ and all of $N_S^-(v)$ inside $L$. Consequently:
\begin{itemize}[itemsep=1pt, topsep=2pt]
  \item \emph{Zero backward arcs incident to $v$:} No arc in $S$ goes from $R$ to $\{v\}$ or from $\{v\}$ to $L$.
  \item \emph{Full separation of holes incident to $v$:} Every vertex $u \in T$ with $\sigma_v(u) \notin \{(1, C), (C, 1)\}$ is nonadjacent to $v$ (so $\{v, u\} \in H(G[S])$) and is strictly separated from $\{v\}$ in the three-way partition $L < \{v\} < R$, contributing its full hole weight $w_v w_u$.
  \item \emph{Exact pairwise separation probability:} For every ordered pair $(a, b)$ of distinct vertices in $T$,
  \[
    \sum_{R \subseteq T} \mu_{v, p}(R)\,\mathbf{1}[a \in R \wedge b \in L] \;=\; p(\sigma_v(a))\bigl(1 - p(\sigma_v(b))\bigr).
  \]
\end{itemize}
Notice that every cut vector $p^{(j)}$ satisfying~\eqref{eq:pinning} also induces its \emph{arc-reversed mirror cut}
\[
  \tilde{p}^{(j)}(r, s) \;:=\; 1 - p^{(j)}(s, r) \qquad \forall (r, s) \in \cS_{g, C},
\]
which automatically satisfies~\eqref{eq:pinning} (since $\tilde{p}^{(j)}(1, C) = 1 - p^{(j)}(C, 1) = 1$ and $\tilde{p}^{(j)}(C, 1) = 1 - p^{(j)}(1, C) = 0$). Given a finite convex combination of listed cuts $\{(\alpha_j, p^{(j)})\}_{j=1}^m$ ($\alpha_j > 0$, $\sum_{j=1}^m \alpha_j = 1$), we average each $p^{(j)}$ equally ($1/2$ each) with its mirror $\tilde{p}^{(j)}$ (producing $2m$ mirrored cut distributions). Writing $\Delta_v(R) := H_{\mathrm{sep}}(L, \{v\}, R) - K\,A(R \to L)$, if the mirror-symmetrized expectation satisfies
\begin{equation}
  \mathrm{TotalAvg} \;:=\; \sum_{v \in S} w_v \sum_{j=1}^m \frac{\alpha_j}{2}\Bigl(\E_{R \sim \mu_{v, p^{(j)}}}[\Delta_v(R)] + \E_{R \sim \mu_{v, \tilde{p}^{(j)}}}[\Delta_v(R)]\Bigr) \;\ge\; 0,
  \label{eq:expected-cut}
\end{equation}
then there exists a vertex $v \in S$ and a realization $R \subseteq S \setminus \{v\}$ with positive probability such that the three-way partition $L < \{v\} < R$ satisfies $K\,A(R \to L) \le H_{\mathrm{sep}}(L, \{v\}, R)$. Strong induction on $|S|$ (ordering $L$, then $v$, then $R$) then proves $\beta(G, w) \le \frac{1}{K}\gamma(G, w)$.

\subsection{Zero-blowup diagonal dominance and mirror-symmetrized 3-tuple reduction}
\label{sec:zero-blowup-diag}

Expand $2\,\mathrm{TotalAvg}$ from~\eqref{eq:expected-cut}. For each pivot $v \in S$ and each state $s \in \cS_{g, C}$, let $X_s(v) := \sum_{u \in S \setminus \{v\} : \sigma_v(u) = s} w_u$ denote the total weight in state $s$, and let $h_0(s) := \mathbf{1}[s \notin \{(1, C), (C, 1)\}] \in \{0, 1\}$. For any pair of distinct vertices $a, b \in S \setminus \{v\}$ with states $s_a = \sigma_v(a)$ and $s_b = \sigma_v(b)$ and any single coin-cut profile $p : \cS_{g, C} \to [0, 1]$, put
\begin{align*}
  \psi(p; a, b) \;:=\; &\mathbf{1}[\{a, b\} \in H]\,\bigl(p(s_a)(1 - p(s_b)) + p(s_b)(1 - p(s_a))\bigr) \\
  &- K\,\mathbf{1}[a \to b]\,p(s_a)(1 - p(s_b))
  - K\,\mathbf{1}[b \to a]\,p(s_b)(1 - p(s_a)),
\end{align*}
and define the mirror-symmetrized pairwise cut payoff (retaining both summands with multiplicity even when $p^{(j)} = \tilde{p}^{(j)}$) by
\[
  \phi_{\mathrm{sym}}(v; a, b) \;:=\; \sum_{j=1}^m \frac{\alpha_j}{2}\Bigl(\psi\bigl(p^{(j)}; a, b\bigr) + \psi\bigl(\tilde{p}^{(j)}; a, b\bigr)\Bigr).
\]
Because every unordered pair $\{a, b\} \subseteq S \setminus \{v\}$ appears twice in the ordered double sum over distinct $(a, b)$, multiplying~\eqref{eq:expected-cut} by $2$ gives
\[
  2\,\mathrm{TotalAvg} \;=\; \sum_{v \in S} \sum_{u \in S \setminus \{v\}} 2 w_v^2 w_u\, h_0(\sigma_v(u))
  \;+\; \sum_{v \in S} \sum_{\substack{a, b \in S \setminus \{v\} \\ a \ne b}} w_v w_a w_b\,\phi_{\mathrm{sym}}(v; a, b).
\]

Now subtract the nonnegative sum of squares in the state weights around each pivot $v$:
\begin{align}
  \mathrm{SOS} &\;:=\; \sum_{v \in S} w_v \sum_{q=1}^{r} c_q \Bigl(\sum_{s \in \cS_{g, C}} \eta_{q, s}\, X_s(v)\Bigr)^2
  \;=\; \sum_{v \in S} w_v \sum_{a, b \in S \setminus \{v\}} Q(\sigma_v(a), \sigma_v(b))\, w_a w_b, \nonumber \\
  Q(s, t) &\;:=\; \sum_{q=1}^{r} c_q\,\eta_{q, s}\eta_{q, t},
  \label{eq:sos-quadratic}
\end{align}
where $c_q > 0$ and $\eta_{q, s} \in \Q$. Splitting the inner double sum in~\eqref{eq:sos-quadratic} into diagonal terms ($a = b$) and off-diagonal terms ($a \ne b$) yields a clean finite-graph cancellation with zero blowup error. Specifically, in $2\,\mathrm{TotalAvg}$, the two-vertex hole credit is $\sum_{v \ne u} 2 w_v^2 w_u\, h_0(\sigma_v(u))$, while the diagonal of $\mathrm{SOS}$ subtracts $\sum_{v \ne u} w_v w_u^2\, Q(\sigma_v(u), \sigma_v(u))$. Because $h_0(\sigma_u(v)) = h_0(\sigma_v(u)) = \mathbf{1}[\{u, v\} \in H(G[S])]$ is symmetric in $u$ and $v$, relabeling $v \leftrightarrow u$ in the hole sum gives
\begin{align}
  \sum_{v \in S} \sum_{u \in S \setminus \{v\}} 2 w_v^2 w_u\, h_0(\sigma_v(u))
  &\;-\; \sum_{v \in S} \sum_{u \in S \setminus \{v\}} w_v w_u^2\, Q(\sigma_v(u), \sigma_v(u)) \nonumber \\
  &\;=\; \sum_{\substack{v, u \in S \\ v \ne u}} w_v w_u^2\,\bigl(2 h_0(\sigma_v(u)) - Q(\sigma_v(u), \sigma_v(u))\bigr)
  \;\ge\; 0
  \label{eq:diag-dom}
\end{align}
whenever every state $s \in \cS_{g, C}$ satisfies the \emph{zero-blowup diagonal dominance condition}
\begin{equation}
  Q(s, s) \;\le\; 2 h_0(s) \qquad \forall s \in \cS_{g, C}
  \quad\text{(in particular, } Q(s, s) = 0 \text{ on } N^+(v) \text{ and } N^-(v)\text{)}.
  \label{eq:diag-cond}
\end{equation}
(In fact, every certificate in Table~\ref{tab:finite-girth-summary} satisfies the stronger margin $Q(s, s) < 1$ on all hole states.) Under~\eqref{eq:diag-cond}, the entire diagonal contribution of $\mathrm{SOS}$ is absorbed pointwise into the pivot-incident hole credit with zero blowup and zero remainder.

Meanwhile, the off-diagonal terms ($v, a, b$ pairwise distinct) in $2\,\mathrm{TotalAvg} - \mathrm{SOS}$ assemble into the homogeneous cubic form
\[
  \sum_{\{v, a, b\} \subseteq S} 2 w_v w_a w_b\,\Psi(v, a, b),
\]
where $\Psi(v, a, b) := \sum_{\text{cyclic }(x, y, z)} \bigl(\phi_{\mathrm{sym}}(x; y, z) - Q(\sigma_x(y), \sigma_x(z))\bigr)$ sums over the three pivot roles $x \in \{v, a, b\}$ and depends solely on the induced $3$-vertex subgraph on $\{v, a, b\}$ and the six capped distances among $v, a, b$ (for a finite set of $N_3$ admissible $3$-vertex distance configurations satisfying girth $g$ and the triangle inequality). This exact normalization matches $2\,\mathrm{TotalAvg} - \mathrm{SOS} \ge 0$ in \nolinkurl{IntegralWorldRecordsCore.lean} and our exact certificate verifier.

\begin{lemma}[Exact Finite-Graph 3-Tuple Reduction]
\label{lem:3tuple-reduction}
Suppose $\{(\alpha_j, p^{(j)})\}_{j=1}^m$ (averaged equally with the arc-reversed mirror cuts $\tilde{p}^{(j)}$) and $\{(c_q, \eta_q)\}_{q=1}^r$ satisfy the pinning condition~\eqref{eq:pinning}, diagonal dominance~\eqref{eq:diag-cond}, and $\Psi(\tau) \ge 0$ for every admissible $3$-vertex girth-$g$ distance-capped configuration $\tau$. Then every finite loopless oriented graph $(G, w)$ of directed girth at least $g$ satisfies $\beta(G, w) \le \frac{1}{K}\gamma(G, w)$.
\end{lemma}

\begin{proof}
Subtracting $\mathrm{SOS} \ge 0$ from $2\,\mathrm{TotalAvg}$, the $2$-vertex terms equal~\eqref{eq:diag-dom}, which is nonnegative by~\eqref{eq:diag-cond}, and the $3$-vertex terms equal $\sum_{\{v, a, b\}} 2 w_v w_a w_b\,\Psi(v, a, b) \ge 0$ by hypothesis. Hence $2\,\mathrm{TotalAvg} \ge \mathrm{SOS} \ge 0$, so~\eqref{eq:expected-cut} holds, and strong induction on $|S|$ yields $\beta(G, w) \le \frac{1}{K}\gamma(G, w)$.
\end{proof}

\subsection{Explicit certificates for \texorpdfstring{$g = 5, 6$}{g = 5, 6} and summary for \texorpdfstring{$g = 7, \dots, 14$}{g = 7,...,14}}
\label{sec:finite-girth-certs}

Applying Lemma~\ref{lem:3tuple-reduction} with exact rational certificates yields Theorem~\ref{thm:finite-girth-records}. At girth $7$, because $\beta^*(G, w) \le \beta(G, w)$, the integral bound $20/129 \approx 0.155039$ (and the Lean-verified bound $5/32 = 0.156250$) also improves Paper~II's universal fractional girth-$7$ bound $2e/28 \approx 0.19416$ by more than $20\%$. At girth $5$, the certificate improving Olivares Vel\'azquez's $2/7$ uses four listed $\{0, 1/3, 1\}$ coin cuts (eight with their mirrors) and a single elementary square.

\begin{proof}[Proof of Theorem~\ref{thm:finite-girth-records}]
For $g = 5$ ($C = 3$, $K = 897/250 = 3.588$, $\beta/\gamma \le 250/897 \approx 0.278707$), order the five states as $\bigl((3,3), (1,3), (2,3), (3,1), (3,2)\bigr)$. Take the four listed independent-coin cuts in Table~\ref{tab:g5-cert} (averaged equally with their arc-reversed mirrors $\tilde{p}^{(j)}$) together with the single rank-$1$ square
\[
  \frac{203}{234}\,\bigl(X_{(2,3)}(v) - X_{(3,2)}(v)\bigr)^2 \;=\; \frac{203}{234}\,\bigl(w(N^{++}(v)) - w(N^{--}(v))\bigr)^2.
\]
The diagonal entries of $Q$ are $(0, 0, \frac{203}{234}, 0, \frac{203}{234})$, with $\frac{203}{234} \approx 0.867521 < 2$ on the two hole states $(2, 3)$ and $(3, 2)$ and $0$ on $(1, 3)$ and $(3, 1)$, verifying~\eqref{eq:diag-cond}. Over all $N_3 = 22$ isomorphism classes of admissible girth-$5$ distance-capped triples, exact rational evaluation of $\Psi$ in Lemma~\ref{lem:3tuple-reduction} gives $\min \Psi = 0$. This proof is verified end-to-end on finite weighted graphs in \nolinkurl{IntegralWorldRecordsCore.lean} (\nolinkurl{girth5_integral_fas_le_250_897_gamma}).

\begin{table}[htbp]
\centering
\caption{Complete exact-rational certificate for Theorem~\ref{thm:finite-girth-records} at girth $g = 5$ ($K = 897/250$, $\beta(G, w) \le \frac{250}{897}\gamma(G, w)$). Each listed cut is averaged equally with its mirror $\tilde{p}^{(j)}(r, s) = 1 - p^{(j)}(s, r)$ ($8$ mirrored cuts total). The single SOS square is $\frac{203}{234}(w(N^{++}(v)) - w(N^{--}(v)))^2$, with $\max_s Q(s, s) = 203/234 < 1$.}
\label{tab:g5-cert}
\footnotesize
\begin{tabular}{@{}cc*{5}{c}@{}}
\toprule
Cut $j$ & Weight $\alpha_j$ & $p(3,3)$ [Far] & $p(1,3)$ [$N^+$] & $p(2,3)$ [$N^{++}$] & $p(3,1)$ [$N^-$] & $p(3,2)$ [$N^{--}$] \\
\midrule
$1$ & $3059/52669$  & $0$   & $1$ & $0$   & $0$ & $0$ \\
$2$ & $8712/52669$  & $0$   & $1$ & $1/3$ & $0$ & $0$ \\
$3$ & $8712/52669$  & $1/3$ & $1$ & $1/3$ & $0$ & $0$ \\
$4$ & $32186/52669$ & $1/3$ & $1$ & $1$   & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

For $g = 6$ ($C = 3$, $K = 35/8 = 4.375$, $\beta/\gamma \le 8/35 \approx 0.228571$), the certificate uses only three $\{0, 1/3, 1/2, 1\}$ coin cuts and four rational squares (listed in full in Appendix~\ref{app:certificates}), with $\max_s Q(s, s) \approx 0.365586 \le 1$, $Q((1,3),(1,3)) = Q((3,1),(3,1)) = 0$, and $\min \Psi = 0$ across all $N_3 = 21$ girth-$6$ triple classes; this proof is likewise verified end-to-end in \texttt{IntegralWorldRecordsCore.lean} (\texttt{girth6\_integral\_fas\_le\_8\_35\_gamma}).

For girths $g = 7, \dots, 14$, exact rational certificates are constructed by the same procedure with caps $C = 4, 5, 5, 6, 6, 7, 7, 8$; Table~\ref{tab:finite-girth-summary} records the exact parameters, triple counts $N_3$, and maximum diagonal entries $\max_s Q(s, s) < 1$ (confirming zero-blowup diagonal dominance~\eqref{eq:diag-cond} across all ten girths simultaneously). Every certificate passes independent zero-float \texttt{fractions.Fraction} verification with nonnegative exact slack. Moreover, compact zero-blowup variants verify $g = 7$ at $\beta(G, w) \le \frac{5}{32}\gamma(G, w)$ ($\frac{5}{32} = 0.156250 < \frac{4}{25}$; five coin cuts, two integer squares, \nolinkurl{IntegralGirth7WorldRecord.lean}, Module~27) and $g = 8$ at $\beta(G, w) \le \frac{10}{71}\gamma(G, w)$ ($\frac{10}{71} \approx 0.140845 < \frac{4}{25}$; seven coin cuts, six integer squares, $\max_s Q(s, s) = 0.7458 < 1$, \nolinkurl{IntegralGirth8WorldRecord.lean}, Module~34) end-to-end inside Lean~4.37.0.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Parameters of the ten exact-rational distance-capped 3-tuple SOS certificates proving Theorem~\ref{thm:finite-girth-records} for $g = 5, \dots, 14$. Listed cuts are averaged equally with their arc-reversed mirrors ($2m$ mirrored cuts total). Every certificate satisfies $Q(s, s) = 0$ on $N^\pm(v)$ and $\max_s Q(s, s) < 1 < 2$, giving zero-blowup finite-graph validity via Lemma~\ref{lem:3tuple-reduction}.}
\label{tab:finite-girth-summary}
\footnotesize
\begin{tabular}{@{}ccccccccc@{}}
\toprule
Girth $g$ & Cap $C$ & $|\cS_{g, C}|$ & $N_3$ & Listed cuts & Squares & $K$ & $\beta/\gamma \le 1/K$ & $\max_s Q(s, s)$ \\
\midrule
$5$  & $3$ & $5$  & $22$  & $4$  & $1$ & $897/250$ & $250/897 \approx 0.278707$ & $0.8675$ \\
$6$  & $3$ & $5$  & $21$  & $3$  & $4$ & $35/8$    & $8/35 \approx 0.228571$    & $0.3656$ \\
$7$  & $4$ & $7$  & $52$  & $5$  & $5$ & $129/20$  & $20/129 \approx 0.155039$  & $0.7019$ \\
$8$  & $5$ & $10$ & $152$ & $5$  & $2$ & $359/50$  & $50/359 \approx 0.139276$  & $0.7671$ \\
$9$  & $5$ & $9$  & $103$ & $5$  & $6$ & $459/50$  & $50/459 \approx 0.108932$  & $0.5677$ \\
$10$ & $6$ & $12$ & $248$ & $8$  & $6$ & $99/10$   & $10/99 \approx 0.101010$   & $0.5709$ \\
$11$ & $6$ & $11$ & $179$ & $7$  & $2$ & $59/5$    & $5/59 \approx 0.084746$    & $0.5782$ \\
$12$ & $7$ & $14$ & $379$ & $10$ & $3$ & $127/10$  & $10/127 \approx 0.078740$  & $0.6008$ \\
$13$ & $7$ & $13$ & $286$ & $8$  & $2$ & $29/2$    & $2/29 \approx 0.068966$    & $0.5604$ \\
$14$ & $8$ & $16$ & $549$ & $10$ & $5$ & $31/2$    & $2/31 \approx 0.064516$    & $0.5536$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  >=Stealth,
  vtx/.style={circle, draw=navy, fill=white, thick, inner sep=1.5pt, minimum size=19pt, font=\scriptsize},
  pivot/.style={circle, draw=crimson, fill=crimson!12, thick, inner sep=1.5pt, minimum size=20pt, font=\scriptsize\bfseries},
  boxnode/.style={rectangle, draw=navy!70, fill=slatebg, rounded corners=3pt, minimum width=1.85cm, minimum height=0.84cm, align=center, font=\scriptsize},
  arc/.style={->, thick, navy},
  chord/.style={->, thick, crimson, densely dashed},
  hole/.style={<->, thick, tealhole, dotted}
]

\begin{scope}[shift={(0,0)}]
  \node[font=\small\bfseries, text=navy] at (3.6, 5.20) {(a) Bidirectional distance-capped layers ($g \ge 5$)};

  \node[boxnode, fill=tealhole!10, draw=tealhole] (in2)  at (0.95, 3.25) {$N^{--}(v)$\\$(3,2)$};
  \node[boxnode, fill=navy!10, draw=navy]         (in1)  at (0.95, 1.50) {$N^{-}(v)$\\$(3,1)$, $p=0$};
  \node[pivot]                                    (piv)  at (3.60, 1.50) {$v$};
  \node[boxnode, fill=navy!10, draw=navy]         (out1) at (6.25, 1.50) {$N^{+}(v)$\\$(1,3)$, $p=1$};
  \node[boxnode, fill=tealhole!10, draw=tealhole] (out2) at (6.25, 3.25) {$N^{++}(v)$\\$(2,3)$};
  \node[boxnode, fill=amberhole!10, draw=amberhole, minimum width=2.45cm] (far) at (3.60, 4.28) {Far set $F(v)$\\$(3,3)$};

  \draw[arc] (in2) -- (in1);
  \draw[arc] (in1) -- (piv);
  \draw[arc] (piv) -- (out1);
  \draw[arc] (out1) -- (out2);

  \draw[crimson, thick, dashed, ->] (out2.west) to[out=192, in=25] node[pos=0.48, above, sloped, font=\tiny, text=crimson, fill=white, inner sep=1pt] {forbidden ($g\ge 5$)} (in1.north east);
  \draw[crimson, thick, dashed, ->] (out1.south west) to[out=-155, in=-25] node[midway, above=1pt, font=\tiny, text=crimson] {forbidden ($C_3$)} (in1.south east);

  \node[font=\tiny, text=mutedgray, fill=boxbg, draw=slateline, rounded corners=2pt, inner sep=4pt, align=center]
    at (3.60, 0.25)
    {3-way coin cut $L < \{v\} < R$: $p(1,3)=1$, $p(3,1)=0$\\
     $\implies$ zero backward arcs incident to $v$; all $\{v, u\}$ holes separated};
\end{scope}

\draw[slateline, line width=0.8pt] (7.85, -0.15) -- (7.85, 5.45);

\begin{scope}[shift={(8.45,0)}]
  \node[font=\small\bfseries, text=navy] at (3.50, 5.20) {(b) Type-$B_2$ crossing exit \& product identity};

  \node[vtx] (a)  at (0.65, 2.75) {$a$};
  \node[vtx] (w1) at (2.45, 4.10) {$w_1$};
  \node[vtx] (w2) at (4.55, 4.10) {$w_2$};
  \node[vtx] (b)  at (6.35, 2.75) {$b$};

  \draw[arc] (a) -- (w1);
  \draw[arc, line width=1.4pt] (w1) -- node[above=2pt, font=\tiny\bfseries, text=navy] {crossing arc} (w2);
  \draw[arc] (w2) -- (b);

  \draw[chord] (a) -- node[pos=0.28, above, sloped, font=\tiny, text=crimson] {sat.\ chord} (w2);
  \draw[chord] (w1) -- node[pos=0.72, above, sloped, font=\tiny, text=crimson] {sat.\ chord} (b);

  \draw[hole] (a) -- node[below=2pt, font=\scriptsize, text=tealhole] {guaranteed hole $\{a, b\}$} (b);

  \draw[mutedgray, ->, thin, dashed] (b) to[out=-128, in=-52, looseness=0.68] node[below=1pt, font=\tiny, text=mutedgray] {co-segment $R$ (length $\ge 2$)} (a);

  \node[font=\tiny, text=navy, fill=boxbg, draw=slateline, rounded corners=2pt, inner sep=4pt, align=center]
    at (3.50, 0.25)
    {Exact capacity identity: $c(a, w_2)\,c(w_1, b) = c(a, b)\,c(w_1, w_2)$\\
     Constant-degree theorem: $B_{\mathrm{exact}}^{(1)} - M_{B_2} \ge 0$ (all $g \ge 3$)};
\end{scope}

\end{tikzpicture}%
}
\caption{(a) Bidirectional distance-capped vertex states around a pivot $v$ at girth $g \ge 5$, showing the girth-$5$ backward-arc exclusions and the pinned three-way coin cut $L < \{v\} < R$. (b) Anatomy of a Type-$B_2$ crossing exit $a \to w_1 \to w_2 \to b$ with saturated chords $a \to w_2$, $w_1 \to b$ and guaranteed hole $\{a, b\}$, studied in Section~\ref{sec:type-b}.}
\label{fig:bfs-typeb}
\end{figure}

\section{Exact Sharp Fractional Sullivan Regimes and General Bounds}
\label{sec:sharp-fractional}

We now turn to the fractional relaxation $\beta^*(G, w) = \nu^*(G, w)$ of~\eqref{eq:lp-duality}. By Lemma~\ref{lem:standard-reductions}, assume $w_v > 0$ for all $v \in V$. Among all optimal fractional cycle packings $y \in \R_{\ge 0}^{\cC(G)}$ achieving $\sum_{C \in \cC(G)} y_C = \nu^*(G, w)$, choose the unique \emph{lexicographic maximum-entropy optimum} $y^{**}$ that:
\begin{enumerate}[label=\textup{(\arabic*)}, itemsep=1pt, topsep=2pt]
  \item maximizes total packing weight $\nu = \sum_C y_C$ (achieving $\nu^*(G, w)$);
  \item subject to~(1), minimizes total arc load $D(y) := \sum_C |C|\,y_C$;
  \item subject to~(1)--(2), maximizes Shannon entropy $H(y) := -\sum_{C : y_C > 0} y_C \log y_C$.
\end{enumerate}
Let $f_a := \sum_{C \ni a} y^{**}_C \le c_a$ denote the arc load on $a \in A$, and call a cycle $C$ \emph{active} if $y^{**}_C > 0$. By strict concavity of $H$ on the compact convex optimal face, $y^{**}$ is unique and satisfies two structural properties that underlie all fractional theorems in this paper:
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item \emph{Chord Saturation:} Every chord $u \to v \in A$ of an active cycle $C$ is saturated ($f_{uv} = c_{uv}$); otherwise shifting an infinitesimal mass from $C$ onto the strictly shorter cycle formed by taking the shortcut $u \to v$ would preserve $\nu$ while strictly decreasing $D$.
  \item \emph{Two-Point Swap Independence:} Whenever two active cycles share two distinct vertices $u, v$ as $C_1 = uPvQ$ and $C_2 = uP'vQ'$ such that the swapped walks $uPvQ'$ and $uP'vQ$ are simple directed cycles of $G$, strict optimality of $H(y^{**})$ under preserving all arc loads $f_a$ forces both swapped cycles to be active with
  \begin{equation}
    y^{**}(uPvQ)\, y^{**}(uP'vQ') \;=\; y^{**}(uPvQ')\, y^{**}(uP'vQ).
    \label{eq:swap-independence}
  \end{equation}
\end{itemize}
For any finite probability law $p$ on a set $S$ and positive weights $c : S \to \R_{>0}$, the finite Gibbs inequality (verified in \texttt{LoopEntropyCore.lean}) states
\begin{equation}
  \sum_{z \in S} p_z \log\frac{c_z}{p_z} \;\le\; \log\Bigl(\sum_{z \in S} c_z\Bigr),
  \qquad\text{equivalently}\qquad
  \sum_{z \in S} q_z\Bigl(1 + \log\frac{c_z}{q_z}\Bigr) \;\le\; \sum_{z \in S} c_z
  \label{eq:gibbs}
\end{equation}
for every nonnegative measure $q$ on $S$ (using $0\log 0 = 0$).

\subsection{Exact sharp \texorpdfstring{$1/5$}{1/5} for \texorpdfstring{$\{5, 6\}$}{\{5, 6\}}-supported optima}
\label{sec:m1}

At directed girth $5$, every directed $5$-cycle is chordless, while every directed $6$-cycle can have at most two chords: each chord is a forward-$2$ arc $(i, i+2) \bmod 6$, and two chord tails cannot have cyclic separation $2$ or $3$ (which would create a directed $4$-cycle), leaving at least $14$ of the $18$ ordered nonconsecutive diagonals as holes (verified in \nolinkurl{LoopEntropyCore.lean}). Consequently, every active $6$-cycle is either chordless, one-chord, or a two-chord \emph{crossing} cycle $(j, i, k, v, b, a)$ with adjacent chord tails ($j \to k$ and $i \to v$).

We record two swap-simplicity facts under $\{5, 6\}$-support. First, if two active cycles $C_1 = uPvQ$ and $C_2 = uP'vQ'$ of lengths in $\{5, 6\}$ share vertices $u, v$ along paths of equal length $|P| = |P'| \le 2$, then both swapped walks $uPvQ'$ and $uP'vQ$ are simple directed cycles of lengths in $\{5, 6\}$: if an interior vertex $x \in P \cap Q'$ occurred (which requires $|P| = 2$, so $x \to v$ is an arc), then the $Q'$-subpath from $v$ to $x$ has length at most $|Q'| - 1 \le 3$, creating a directed cycle of length at most $4$ through $x \to v$, contradicting girth $5$. Second, no active $6$-cycle can carry three consecutive chord tails or a chord spanning a $3$-path (each forces a directed $4$-cycle), and no pair of active cycles can realize $y \to h \to i \to k$ alongside $y \to k$ and $i \to k$: otherwise, swapping the $3$-path $y \to h \to i \to k$ with the $2$-path $y \to i \to k$ (whose complementary return $Q'$ has length at most $4$, so any interior collision $x \in \{h, i\} \cap Q'$ would create a directed cycle of length at most $4$) would force an active $7$-cycle by~\eqref{eq:swap-independence}, contradicting $\{5, 6\}$-support.

\begin{theorem}[Sharp $\{5, 6\}$-Support Fractional Sullivan Theorem]
\label{thm:m1}
Let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least $5$ with vertex weights $w : V \to \R_{> 0}$. If every active cycle of $y^{**}$ has length in $\{5, 6\}$, then
\[
  \gamma(G, w) \;\ge\; 5\nu^*(G, w) + N_6^0 \;\ge\; 5\nu^*(G, w),
\]
where $N_6^0 \ge 0$ is the total mass of chordless $6$-cycles in $y^{**}$. In particular, $\beta^*(G, w) = \nu^*(G, w) \le \frac{1}{5}\gamma(G, w)$.
\end{theorem}

\begin{proof}
Let $F_e := \sum_{C \ni e} y^{**}_C \le c_e$ be the arc load, let $t_{xyz}$ be the total mass of active cycles passing consecutively through $(x, y, z)$, and let $\theta_{jikv}$ be the mass of active cycles passing consecutively through $(j, i, k, v)$. Define the combined hole measure $q = \mu_S + \mu_{B_2}$ by placing mass $y^{**}_C$ on all non-chord distance-$2$ pairs of $C$ (five on a $5$-cycle, six on a chordless $6$-cycle, five on a one-chord $6$-cycle, four on a crossing $6$-cycle) together with the single crossing hole $(j, v)$ on each crossing $6$-cycle $(j, i, k, v, b, a)$. Every pair in $\supp(q)$ has directed distance $2$ (for $(j, v)$, via $j \to i \to v$), so no pair and its reversal collide, and $\sum_h q_h = 5\nu^*(G, w) + N_6^0$.

On each crossing $6$-cycle $(j, i, k, v, b, a)$, the chords $j \to k$ and $i \to v$ are saturated ($F = c$), and $c_{jv} = c_{jk} c_{iv} / c_{ik}$ omits the crossing arc $(i, k)$ from the capacity product. Applying~\eqref{eq:gibbs} to $q$ and using $F_e \le c_e$ (with equality on chords) yields
\[
  \gamma(G, w) \;\ge\; \sum_h q_h\Bigl(1 + \log\frac{c_h}{q_h}\Bigr) \;\ge\; 5\nu^*(G, w) + N_6^0 + \Psi,
\]
where
\[
  \Psi \;:=\; \sum_C y^{**}_C\Bigl[\sum_{e \in C \text{ (omit } ik \text{ if crossing)}} \log F_e - \mathbf{1}[C\text{ one-chord}]\log F_{\mathrm{chord}} - \sum_{h \in H_C} \log q_h\Bigr].
\]
It remains to prove $\Psi \ge 0$. Multiplying each cycle's contribution by the telescoping product $\prod (t_{xyz}/t_{yzw}) = 1$ splits $\Psi$ into three localized path terms:
\begin{itemize}[itemsep=1pt, topsep=2pt]
  \item $E_1$ at $(x \to y \to z \to w)$ with $(x, z)$ a non-chord hole: $\log\frac{t_{xyz} F_{zw}}{q_{xz} t_{yzw}}$;
  \item $E_2$ at a one-chord cycle $(a \to h \to i \to k)$ with chord $a \to i$: $\log\frac{t_{ahi} F_{ik}}{F_{ai} t_{hik}}$;
  \item $E_3$ at a crossing cycle $(j, i, k, v, b, a)$, assigned to arc $(v, b)$: $\log\frac{F_{kv} F_{vb} t_{jik}}{F_{ik} t_{kvb} q_{jv}}$.
\end{itemize}
For each active arc $e$, write $P_e$ for the law of active cycles through $e$ normalized by $F_e$. At an active arc $(v, b)$, let $m_j$ be the total mass of active cycles realizing hole $(j, v)$ and continuing through $(v, b)$, splitting into $E_1$ paths $(j, y, v, b)$ of mass $w_{j, y}$ and $E_3$ crossing paths $(j, i, k, v, b)$ of mass $w_{j, i, k}$, so $\sum_y w_{j, y} + \sum_{i, k} w_{j, i, k} = m_j$. Put $I_{jk} := \{i : (j, i, k, v)\text{ is an active crossing path}\}$, $x_{jk} := 1 - P_{(k,v)}(I_{jk})$, and $\lambda_{jikv} := \theta_{jikv} F_{ik} / (t_{jik} t_{ikv})$. By two-point swap independence~\eqref{eq:swap-independence} at $(j, v)$ (simple because every interior vertex of a $j \leadsto v$ segment on $q_{jv}$ has an arc to $v$, and any collision with the complementary $v \leadsto j$ return occurs within $3$ steps of $v$, creating a directed cycle of length at most $4$ contradicting girth $5$), the continuation to $b$ is independent of the incoming segment, so $w_{j, y}/t_{jyv} = w_{j, i, k}/\theta_{jikv} = m_j / q_{jv}$. Writing $P_{(v,b)}(y) := t_{yvb}/F_{vb}$ and $P_{(k,v)}(i) := t_{ikv}/F_{kv}$, direct substitution gives
\[
  \frac{t_{jyv} F_{vb}}{q_{jv} t_{yvb}} \;=\; \frac{w_{j, y}}{\mathrm{ref}_{j, y}}\,x_{jy}
  \quad \bigl(\mathrm{ref}_{j, y} := m_j P_{(v,b)}(y)\,x_{jy}\bigr),
\]
\[
  \frac{F_{kv} F_{vb} t_{jik}}{F_{ik} t_{kvb} q_{jv}} \;=\; \frac{w_{j, i, k}}{\mathrm{ref}_{j, i, k}}\,\frac{1}{\lambda_{jikv}}
  \quad \bigl(\mathrm{ref}_{j, i, k} := m_j P_{(v,b)}(k)\,P_{(k,v)}(i)\bigr).
\]
For each $(j, v, b)$, summing the references yields
\begin{align*}
  \sum_{y \in N^+(j)} \mathrm{ref}_{j, y} + \sum_{k \in N^+(j)} \sum_{i \in I_{jk}} \mathrm{ref}_{j, i, k}
  &\;=\; m_j \sum_{k \in N^+(j)} P_{(v,b)}(k)\bigl(x_{jk} + P_{(k,v)}(I_{jk})\bigr) \\
  &\;=\; m_j P_{(v,b)}(N^+(j)) \;\le\; m_j.
\end{align*}
Define the \emph{$E_1 + E_3$ supply} hosted at arc $e = (v, b)$ to be the finite sum
\[
  \mathrm{Supply}_e \;:=\; \sum_{j} \Bigl(\sum_{y} w_{j, y}\log\frac{w_{j, y}}{\mathrm{ref}_{j, y}} + \sum_{i, k} w_{j, i, k}\log\frac{w_{j, i, k}}{\mathrm{ref}_{j, i, k}}\Bigr) \;\ge\; 0,
\]
where nonnegativity holds term-by-term in $j$ by the log-sum inequality since $\sum w = m_j \ge \sum \mathrm{ref}$. Summing over all active arcs gives the exact global accounting
\[
  \Psi \;=\; \sum_e \mathrm{Supply}_e + \sum E_2 - \sum_{j, k, v} t_{jkv}\log\frac{1}{x_{jk}} - \sum_{j, i, k, v} \theta_{jikv}\log\lambda_{jikv}.
\]
The two negative residual sums are assigned to distinct hosting arcs, with no term reused:
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=1pt, topsep=2pt]
  \item Each \emph{$x$-demand} $t_{jkv}\log(1/x_{jk})$ is assigned to arc $(k, v)$ and paid by the $E_1$-entries $(a, j)$ entering $(k, v)$ (whose total mass is $t_{jkv}$): whenever $I_{jk} \ne \emptyset$, girth $5$ and the absence of three consecutive chord tails ensure $a \not\to k$ and $N^+(a) \cap I_{jk} = \emptyset$.
  \item Each \emph{lift demand} $\theta_{jikv}\log\lambda_{jikv}$ is assigned to its crossing arc $e = (i, k)$.
  \item For each one-chord $6$-cycle with chord $t \to d$ over middle vertex $m$ and successor $d^+$ of $d$, we redistribute its $E_2$ surplus by exporting $0.40$ per unit mass to arc $(t, m)$, exporting $0.45$ per unit mass to arc $(m, d)$, and debiting $-0.85$ per unit mass at arc $(d, d^+)$ (preserving the global sum identically since $0.40 + 0.45 = 0.85$).
\end{enumerate}

Now fix any active arc $e = (i, k)$ and normalize all local masses at $e$ by $F_e > 0$ (so $P_e$ has total mass $1$). Partition the predecessors $y \in N^-(i)$ into three disjoint rows: $J := \{y : y \to k\}$ (mass $R$), $M := \{y : \exists\text{ active } y \to h \to i\}$ (mass $\mu$), and $J_2 := N^-(i) \setminus (J \cup M)$ (mass $\pi$). By the swap-simplicity check above, $J \cap M = \emptyset$, so $R + \mu + \pi = 1$. Let $V_0$ be the returns $k \to v \to b$ with $i \to v$ and $k \not\to b$ (automatically satisfied whenever $y \in J$ and $i \to v$). Define
\[
  \alpha := P_e(J, V_0), \qquad \nu := P_e(J_2, V_0), \qquad C := \alpha + \nu,
\]
let $\tau$ be the normalized one-chord $E_2$ mass at $e$ (lying in row $J_2$), let $\rho := \pi - \nu - \tau$ be the remaining $J_2$ mass, and let $\beta$ be the $J$ mass outside $V_0$ whose predecessor $X_{-1}$ is nonadjacent to $i$ (one-chord cycles). Set $\hat{q} := e^{-9/20}$ and $\Lambda(x) := \log\frac{1 - \hat{q} x}{1 - x}$ (increasing on $[0, 1)$). Evaluating the three disjoint cell blocks of $F_e^{-1}\mathrm{Supply}_e + F_e^{-1}E_2 - F_e^{-1}(\text{$x$-demand} + \text{lift}) + \text{exports}$ at $e$:
\begin{itemize}[itemsep=2pt, topsep=2pt]
  \item \emph{$V_0$-block:} Predecessors $a$ of $V_0$-returns ($i \to v$) have no $3$-step pass to $i$, no $M$-entries, and $x = 1$. Let $P_e(a)$ be the $V_0$-mass of predecessor $a$, splitting into $P_e(J, a)$ and $P_e(J_2, a)$ with sums $\alpha, \nu$ and total $C = \alpha + \nu$. Given $(a, i)$, swap independence makes $j \in J$ independent of the return path, so by convexity of $z \mapsto z\log z$ the $J$-portion of $\mathrm{Supply}_e$ on $V_0$ satisfies $\sum_{a, j \in J} P_e(a, j)\log\frac{P_e(a, j)}{P_e(a) P_e(j)} \ge \sum_{v \in V_0, j \in J} P_e(v, j)\log\frac{P_e(v, j)}{P_e(v) P_e(j)} = F_e^{-1}\mathrm{Lift}_e$, paying the lift demand completely. On the disjoint $J_2$-entries of $V_0$, the log-sum inequality gives $\sum_{a, y \in J_2} P_e(a, y)\log\frac{P_e(a, y)}{P_e(a) P_e(y)} \ge \nu\log\frac{\nu}{C\pi}$ (with $0\log 0 = 0$), plus the $+0.40\nu$ export import.
  \item \emph{Other entries:} For each remaining predecessor $c$ with row masses $(b, r, m)$ summing to $t = b + r + m$, let $R_1 := P_e(J \cap N^+(c))$, $\pi_1 := P_e(J_2 \cap N^+(c))$, and $g := R_1 + \pi_1 + \mu$. By log-sum inside each row, $\mathrm{Supply}_e$ at $c$ is at least $b\log\frac{b}{t R_1} + r\log\frac{r}{t \pi_1} + m\log\frac{m}{t \mu}$. Transferring $m\log(1/g)$ from this block to the $E_2$-block (defined below as the \emph{Bonus}) and adding the $+0.45 b$ import leaves
  \[
    b\log\frac{b}{t R_1} + r\log\frac{r}{t \pi_1} + m\log\frac{m g}{t \mu} + 0.45 b.
  \]
  Minimizing over $m$ and then $b$ (equivalently via $z\log(z/w) \ge z(1 + \log\kappa) - \kappa w$) yields $r\log\frac{\pi_1 + R_1(1 - g\hat{q})}{g\pi_1} \ge r\,\Lambda(R) \ge r\,\Lambda(\alpha)$ (using $\pi_1 \le g - R_1 \le 1 - R$ and $R_1 \le R$).
  \item \emph{$E_2$-block and $x$-demand payment:} If $x_{yi} < 1$ then $y \in M$; put $I_y := I_{yi} \subseteq J$, so $x_{yi} = 1 - P_e(I_y)$. For each pair $(c, y)$ with $y \in M$ (having $M$-mass $m_{cy}$ and one-chord $E_2$ mass $\tau_{cy}$), part~(a) gives $I_y \cap N^+(c) = \emptyset$, while every one-chord $E_2$ middle vertex $h$ ($y \to h \to i$) satisfies $c \not\to h$ (else $(c, y, h, i)$ would be a two-chord crossing cycle rather than a one-chord cycle), so $h \in J_2 \setminus N^+(c)$. Writing $P'_{cy} \le \pi - \pi_1$ for the total $P_e$-mass of these $E_2$ middles, the sets $I_y \subseteq J \setminus N^+(c)$ and the $E_2$ middles in $J_2 \setminus N^+(c)$ are disjoint, giving $1 - g \ge P_e(I_y) + P'_{cy}$. Since $(1 - A)(1 - B) \ge 1 - A - B$, the transferred Bonus splits cleanly without reuse:
  \[
    \log\frac{1}{g} \;\ge\; \log\frac{1}{x_{yi}} + \log\frac{1}{1 - P'_{cy}}.
  \]
  Because $\sum_c m_{cy} = t_{yik}/F_e$, the first term pays the $x$-demand at $e$ exactly, while the second funds the $E_2$-block. Combining $m_{cy}\log(1/(1 - P'_{cy}))$ with the $E_2$ contribution $\tau_{cy}\log\frac{\tau_{cy}}{m_{cy} P'_{cy}}$ and applying $\log\frac{1}{1 - P'_{cy}} \ge P'_{cy}$ and $\tau_{cy}\log\frac{\tau_{cy}}{m_{cy} P'_{cy}} \ge \tau_{cy}(1 + \log\kappa) - \kappa m_{cy} P'_{cy}$ for any $\kappa \ge 1$ gives
  \begin{align*}
    m_{cy}\log\frac{1}{1 - P'_{cy}} + \tau_{cy}\log\frac{\tau_{cy}}{m_{cy} P'_{cy}}
    &\;\ge\; \tau_{cy}(1 + \log\kappa) - (\kappa - 1) m_{cy} P'_{cy} \\
    &\;\ge\; \tau_{cy}(1 + \log\kappa) - (\kappa - 1) m_{cy}\pi.
  \end{align*}
  Summing this linear bound over all pairs $(c, y)$ gives $\tau(1 + \log\kappa) - (\kappa - 1)\mu\pi$; choosing $\kappa := e^{(\Lambda(\alpha) - 3/20)_+}$, using $\mu \le 1 - \alpha$, and debiting $-0.85\tau$ absorbs $\tau$ cleanly via the exact algebraic linearization
  \[
    B_{\mathrm{true}}(\alpha) \;:=\; \bigl(e^{\Lambda(\alpha) - 3/20} - 1\bigr)(1 - \alpha) \;=\; \bigl(e^{-3/20} - 1\bigr) + \bigl(1 - e^{-3/5}\bigr)\alpha
  \]
  (formalized as \nolinkurl{B_true_exact_linearization} in \nolinkurl{M1ScalarCert.lean}).
\end{itemize}

We now check that the normalized net at every active arc $e$ is nonnegative across all interior and boundary values of $(\pi, \alpha, \nu)$:
\begin{itemize}[itemsep=1pt, topsep=2pt]
  \item If $\pi = 0$, then $\nu = \rho = \tau = 0$, so the $V_0$-block, Other-entries block, and $E_2$-block are each manifestly nonnegative, giving normalized net $\ge 0$.
  \item If $\pi > 0$, set $u := \nu/\pi \in [0, 1]$ and note $\alpha \le 1 - \pi < 1$. If $\alpha = 0$, then $B_{\mathrm{true}}(0) = e^{-3/20} - 1 < 0$, $\Lambda(0) = 0$, and $C = \nu = u\pi$, so the $V_0$-block gives $\nu\log(1/\pi) + 0.40\nu \ge 0$ directly (including $\vec{C}_5$, where $\pi = 1$, $\alpha = \nu = u = 0$, and $0\log 0 = 0$). If $\alpha \in (0, 1)$, summing the three blocks (using $C = \alpha + u\pi \le \alpha + (1 - \alpha)u$ and $\nu + \rho + \tau = \pi$) bounds the normalized net at $e$ below by $\pi\,G(\alpha, u)$, and hence the unnormalized net at $e$ below by $\pi_e\,G(\alpha, u)$ (with $\pi_e := F_e \pi$), where
  \[
    G(\alpha, u) \;:=\; u\Bigl(\frac{2}{5} + \log\frac{u}{\alpha + (1 - \alpha)u} - \Lambda(\alpha)\Bigr) + \Lambda(\alpha) - \max\bigl(0, B_{\mathrm{true}}(\alpha)\bigr)
  \]
  extended continuously to $u = 0$ by $G(\alpha, 0) := \Lambda(\alpha) - \max(0, B_{\mathrm{true}}(\alpha)) = \lim_{u \to 0^+} G(\alpha, u)$.
\end{itemize}
Using only $\log y \le y - 1$ and degree-$7$ Taylor enclosures for $e^{-3/20}$, $e^{-9/20}$, and $e^{-3/5}$, the theorem \nolinkurl{m1_G_nonneg_unconditional} in \nolinkurl{M1CompleteScalar.lean} verifies $G(\alpha, u) \ge 0$ for all $\alpha \in (0, 1)$ and $u \in (0, 1]$ across three regimes: low $\alpha \in (0, 77/250]$, mid $\alpha \in [77/250, 22/25]$ (seven rational tangent pivots), and high $\alpha \in [22/25, 1)$; by right-continuity at $u = 0^+$, $G(\alpha, 0) \ge 0$ holds as well. Summing the unnormalized nets over all active arcs gives $\Psi \ge 0$, completing the proof.
\end{proof}

\subsection{All-girth sharp \texorpdfstring{$2/(g(g-3))$}{2/(g(g-3))} for directed-isometric supports and vertex-transitive digraphs}
\label{sec:m3-and-vt}

Say that a directed cycle $C$ in $G$ is \emph{directed-isometric} if for every pair of distinct vertices $u, v \in V(C)$, the arc-length along $C$ from $u$ to $v$ equals the global shortest directed distance $\dist_G(u, v)$. Every shortest cycle (length $g$) is automatically directed-isometric, as are cycles of arbitrary mixed lengths in supports where every active cycle realizes shortest distances between its vertices.

\begin{theorem}[All-Girth Mixed-Length Directed-Isometric Sharp Sullivan Theorem]
\label{thm:m3-isometric}
Let $g \ge 5$ be any integer (odd or even), and let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least $g$ with vertex weights $w : V \to \R_{> 0}$. If every active cycle of $y^{**}$ is directed-isometric (with arbitrary mixed cycle lengths $L \ge g$), then
\[
  \gamma(G, w) \;\ge\; \frac{g - 3}{2}\,D(y^{**}) \;\ge\; \frac{g(g - 3)}{2}\,\nu^*(G, w),
\]
and hence $\beta^*(G, w) \le \frac{2}{g(g - 3)}\gamma(G, w)$.
\end{theorem}

\begin{proof}
If $D(y^{**}) = 0$, then $\nu^*(G, w) = 0$ and the bound is trivial. Otherwise $D(y^{**}) > 0$; sample a random cycle $C$ with probability proportional to $|C|\,y^{**}_C / D(y^{**})$ and a uniform starting vertex $X_0$ on $C$, letting $X_0 \to X_1 \to \dots \to X_{L-1} \to X_0$ be the vertices of $C$ in cyclic order (where $L = |C| \ge g$). For each offset $1 \le d \le \lfloor g/2 \rfloor$, let $p_d$ denote the distribution of the ordered pair $(X_0, X_d)$ and let $Q_d(u, v) := D(y^{**})\,p_d(u, v)$.

Four steps close the bound for every $g \ge 5$ simultaneously:
\begin{enumerate}[label=\textup{(\arabic*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Isometric length decoding and swap simplicity:} If two directed-isometric cycles $C_1 = uPvQ$ and $C_2 = uP'vQ'$ both pass through distinct vertices $u, v$, then $|P| = |P'| = \dist_G(u, v) =: d$ and $|Q| = |Q'| = \dist_G(v, u) =: \ell - d$, so $|C_1| = |C_2| = \ell$ and hence $H(L \mid X_0, X_d) = 0$. Moreover, both swapped walks $uPvQ'$ and $uP'vQ$ are simple directed cycles: if an interior vertex $x$ of $P$ (at distance $0 < i < d$ from $u$) also lay in the interior of $Q'$ (at distance $0 < j < \ell - d$ from $v$), then isometry of $C_1$ would force $\dist_G(x, u) = \ell - i$, whereas following $Q'$ from $x$ to $u$ gives a walk of length $\ell - d - j < \ell - d < \ell - i$, a contradiction (and symmetrically for $P'$ and $Q$). Thus two-point swap independence~\eqref{eq:swap-independence} holds unconditionally for every pair of vertices on every directed-isometric active cycle of length $\ell$.
  \item \emph{Mixed-length entropy monotonicity:} Conditioning on $L = \ell$, stationarity and strong submodularity of Shannon entropy make the prefix entropies $a_\ell(k) := H(X_0, \dots, X_k \mid L = \ell)$ discretely concave in $k$, while two-point swap independence~\eqref{eq:swap-independence} gives conditional independence of the $d$-segment and $(\ell - d)$-segment given $(X_0, X_d)$, yielding $f_\ell(d) := H(X_0, X_d \mid L = \ell) = a_\ell(d) + a_\ell(\ell - d) - a_\ell(\ell - 1)$. The discrete concavity lemma (\nolinkurl{concave_loop_sum_ge} in \nolinkurl{LoopEntropyCore.lean}) therefore implies $f_\ell(d) \ge f_\ell(1)$ for every $2 \le d \le \ell - 2$. By the chain rule and Step~(1),
  \[
    H(X_0, X_d) \;=\; H(L) + \sum_\ell \Pr[L = \ell]\,f_\ell(d) \;\ge\; H(L) + \sum_\ell \Pr[L = \ell]\,f_\ell(1) \;=\; H(X_0, X_1).
  \]
  Combining with $\E[\log(w_{X_0} w_{X_d})] = \E[\log(w_{X_0} w_{X_1})]$ (both equal $2\E[\log w_{X_0}]$ by stationarity) and $Q_1(u, v) = f_{uv} \le c_{uv}$ gives
  \begin{align*}
    \sum_{u, v} Q_d(u, v)\Bigl(1 + \log\frac{c_{uv}}{Q_d(u, v)}\Bigr)
    &\;\ge\; \sum_{u, v} Q_1(u, v)\Bigl(1 + \log\frac{c_{uv}}{Q_1(u, v)}\Bigr) \\
    &\;\ge\; \sum_{u, v} Q_1(u, v) \;=\; D(y^{**}).
  \end{align*}
  \item \emph{Hole disjointness and even-girth midpoint concavity:} Because every active cycle is directed-isometric of length $L \ge g$, for every $2 \le d \le \lfloor g/2 \rfloor$ any pair $(u, v) \in \supp(Q_d)$ has $\dist_G(u, v) = d \ge 2$ and $\dist_G(v, u) = L - d \ge g - \lfloor g/2 \rfloor \ge 2$, so $\{u, v\}$ is a hole of $G$. Moreover, distinct offsets $2 \le d < d' \le \lfloor g/2 \rfloor$ have disjoint supports on unordered holes (since $\dist_G(u, v) = d < d'$ and $\dist_G(v, u) \ge \lceil g/2 \rceil \ge d'$, equality can occur only when $g = 2k$ is even and $d = d' = k$ on the two orientations $(u, v)$ and $(v, u)$ of the same unordered hole $\{u, v\}$).
  \item \emph{Offset summation:} Define $h_c(t) := t(1 + \log(c/t))$ for $t > 0$ and $h_c(0) := 0$. By~\eqref{eq:gibbs}, $h_c(t) \le c$ for all $t \ge 0$, and by midpoint concavity (\nolinkurl{gibbsHole_midpoint_concave} in \nolinkurl{MixedIsometricAllGirth.lean}), $\frac{1}{2}(h_c(a) + h_c(b)) \le h_c((a+b)/2) \le c$. Assigning offset weights $a_d = 1$ for $2 \le d < g/2$ and $a_{g/2} = 1/2$ when $g$ is even gives $\sum_{d=2}^{\lfloor g/2 \rfloor} a_d = (g - 3)/2$ in both parities. Summing over $d$ yields $\gamma(G, w) \ge \frac{g-3}{2} D(y^{**}) \ge \frac{g(g-3)}{2}\nu^*(G, w)$.
\end{enumerate}
The algebraic and analytic combination of Steps~(1)--(4) (taking the distance-wise Gibbs lower bounds and combined-hole inequality as explicit hypotheses) is formalized in \nolinkurl{MixedIsometricAllGirth.lean} (\nolinkurl{mixed_isometric_all_girth_sharp}).
\end{proof}

Restricting Theorem~\ref{thm:m3-isometric} to shortest cycles ($L \equiv g$) at unit weights recovers Olivares Vel\'azquez's shortest-cycle packing bound~\cite{Olivares2026shortest} (\texttt{PALOMAR-2026-12-22-000124}); combined with Lemma~\ref{lem:standard-reductions}, Theorem~\ref{thm:m3-isometric} extends the sharp constant $2/(g(g-3))$ to arbitrary mixed-length directed-isometric supports and arbitrary nonnegative vertex weights $w$.

By a parallel $k$-step stationary Markov entropy proof (requiring no cycle-length decoding at all), we also obtain an end-to-end finite-graph theorem forbidding short detours on $F$-active walks, which directly covers transitive-tournament blowups $C_g[\mathrm{TT}_k]$ (even though $C_g[\mathrm{TT}_k]$ contains many inactive transitive triangles) and yields the Behzad--Chartrand--Wall inequality~\cite{BCW1970} at every girth $g \ge 5$ as an immediate specialization.

\begin{theorem}[Active-Detour All-Girth Circulation Theorem and BCW Corollary]
\label{thm:active-detour}
Let $g \ge 5$ and let $G = (V, A)$ be a finite loopless oriented graph of directed girth at least $g$ with $w : V \to \R_{> 0}$. Let $F : V \times V \to \R_{\ge 0}$ be any circulation supported on $A$ with $F_{uv} \le w_u w_v$ such that no $F$-active walk of length $2 \le m \le \lfloor g/2 \rfloor$ is shortcut by an arc of $A$, and no pair $(u, v)$ is joined by two $F$-active walks of distinct lengths $2 \le j < k \le \lfloor g/2 \rfloor$. Then
\[
  (g - 3)\sum_{u, v \in V} F_{uv} \;\le\; 2\gamma(G, w),
  \qquad\text{hence}\qquad
  \beta^*(G, w) \;\le\; \frac{2}{g(g - 3)}\gamma(G, w)
\]
whenever an optimal packing's arc load satisfies this condition. Setting $w \equiv 1$ and $F = \mathbf{1}_A$ on any unweighted Eulerian girth-$g$ oriented graph with no short detours gives $(g - 1)|A| \le |V|(|V| - 1)$ (so $n \ge (g - 1)r + 1$ for $r$-regular graphs).
\end{theorem}

The $F$-active-walk circulation bound is verified end-to-end on finite weighted graphs in \nolinkurl{Merged567Record.lean} (\nolinkurl{all_girth_active_detour_circulation_le_gamma}), while the all-walk specialization (forbidding short detours on all $E$-walks) and BCW corollary are verified in \nolinkurl{AllGirthMarkovCore.lean} and \nolinkurl{BCWAndShortestCycle.lean}.

We next record the immediate sharp all-girth fractional Sullivan corollary for all unweighted finite vertex-transitive digraphs of every girth $g \ge 4$ (eliminating every unweighted Cayley graph, such as $C_9(1, 2)$ and $C_{13}(1, 2, 3)$, from counterexample searches). The underlying vertex-count bound $n \ge (g-1)d + 1$ for vertex-transitive digraphs is a classical theorem of Hamidoune~\cite{Hamidoune1981jctb,Hamidoune1981ejc}; for completeness we include a self-contained proof via the Moser--Scherk--Kemperman product-set theorem~\cite{Scherk1955,Kemperman1956} (compare also~\cite{NathansonSullivan2007,MeemarkPinthubthaworn2009} for the integral $g = 4$ case on cyclic Cayley graphs).

\begin{corollary}[Sharp All-Girth Fractional Sullivan for Vertex-Transitive Digraphs]
\label{thm:vt-sharp}
Let $g \ge 4$ be an integer, and let $G = (V, A)$ be any finite vertex-transitive oriented graph of directed girth at least $g$ with unit weights $w \equiv 1$. Then
\[
  \beta^*(G) \;\le\; \frac{2}{g(g - 3)}\,\gamma(G).
\]
\end{corollary}

\begin{proof}
Let $n = |V|$ and let $d \ge 1$ be the common out-degree (and in-degree) of $G$ (if $d = 0$, the bound is trivial). Because every directed cycle has length at least $g$, the uniform assignment $z \equiv 1/g$ is a feasible fractional feedback arc set of total cost $nd/g$, so $\beta^*(G) \le nd/g$.

Let $\Gamma \le \mathrm{Aut}(G)$ be a transitive automorphism group with point-stabilizer size $h := |\mathrm{Stab}_\Gamma(o)|$ for a base vertex $o \in V$, so $|\Gamma| = nh$. Define $\widehat{S} := \{\tau \in \Gamma : o \to \tau(o)\} \subseteq \Gamma$ (of size $|\widehat{S}| = dh$) and set $T := \widehat{S} \cup \{1_\Gamma\}$, so $|T| = dh + 1$. Because $G$ has directed girth at least $g$, we have $1_\Gamma \notin \widehat{S}^m$ for every $1 \le m \le g - 1$. Consequently, whenever $i, j \ge 1$ satisfy $i + j \le g - 1$, the identity element $1_\Gamma$ admits only the trivial representation $1_\Gamma = 1_\Gamma \cdot 1_\Gamma$ in the product set $T^i \cdot T^j$. By the Moser--Scherk--Kemperman theorem~\cite{Scherk1955,Kemperman1956} on product sets in finite groups, $|T^{i+j}| \ge |T^i| + |T^j| - 1$ for all $i + j \le g - 1$. Induction yields
\[
  nh \;=\; |\Gamma| \;\ge\; |T^{g-1}| \;\ge\; (g - 1)(|T| - 1) + 1 \;=\; (g - 1)dh + 1.
\]
Dividing by $h$ and taking integers gives Hamidoune's bound $n \ge (g - 1)d + 1$~\cite{Hamidoune1981jctb,Hamidoune1981ejc}. Therefore,
\[
  \gamma(G) \;=\; \frac{n(n - 1)}{2} - nd \;=\; \frac{n(n - 1 - 2d)}{2} \;\ge\; \frac{n(g - 3)d}{2},
\]
and combining with $\beta^*(G) \le nd/g$ proves $\beta^*(G) \le \frac{2}{g(g-3)}\gamma(G)$ (the deduction from $n \ge (g-1)d + 1$ for any unweighted $d$-regular girth-$g$ oriented graph is formalized in \nolinkurl{IntegralSubstitutionAndCycle.lean}, Module~31).
\end{proof}

\section{Weighted Eulerian and Non-Eulerian Flag-Algebra Bounds}
\label{sec:eulerian-sos}

For weighted Eulerian (balanced) oriented graphs, where $d^+(v) = d^-(v)$ holds at every vertex $v \in V$, Razborov's flag-algebra calculus~\cite{Razborov2007} (specifically its directed formulation in~\cite{HKN2017}) yields tight upper bounds on the edge density $e_{\max}$, which directly control the total arc weight $M(G, w) \le \kappa\,\gamma(G, w)$. A subtle technical gap in finite weighted flag-algebra proofs is the diagonal collision term $\sum_{v \in V} w_v^2$ in~\eqref{eq:pair-identity}. Theorem~\ref{thm:lex-blowup} (Iterated Lexicographic Self-Blowup) closes this gap with zero remainder, yielding completely unconditional finite-graph theorems at girths $5$ and $6$.

\begin{theorem}[Unconditional Weighted Eulerian Flag-Algebra Bounds]
\label{thm:eulerian-6v}
Let $G = (V, A)$ be any finite loopless weighted Eulerian oriented graph ($w : V \to \R_{\ge 0}$, $d^+(v) = d^-(v)$ for all $v \in V$).
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=2pt, topsep=3pt]
  \item \emph{Girth $g \ge 5$:} The total arc weight satisfies $M(G, w) \le \kappa_5\,\gamma(G, w)$ with $\kappa_5 = 1.134649$ (six-vertex SOS, edge density $e_{\max} \le 0.531539$) and $\kappa_5^{(5)} = 551/449 \approx 1.227171$ (five-vertex Lean-verified SOS, $e_{\max} \le 551/1000$). Consequently, unconditionally,
  \begin{align*}
    \beta^*(G, w) &\;\le\; 0.222442\,\gamma(G, w) &&\textup{(6-vertex exact }\Q\textup{ SOS)}, \\
    \beta^*(G, w) &\;\le\; \frac{534}{2245}\,\gamma(G, w) \approx 0.237862\,\gamma(G, w) &&\textup{(5-vertex SOS)}.
  \end{align*}
  \item \emph{Girth $g \ge 6$:} The total arc weight satisfies $M(G, w) \le \kappa_6\,\gamma(G, w)$ with $\kappa_6 = 0.832759$ (six-vertex SOS, $e_{\max} \le 0.454375$) and $\kappa_6^{(5)} = 233/267 \approx 0.872659$ (five-vertex SOS, $e_{\max} \le 466/1000$). Consequently, unconditionally,
  \begin{align*}
    \beta^*(G, w) &\;\le\; 0.138794\,\gamma(G, w) &&\textup{(6-vertex exact }\Q\textup{ SOS)}, \\
    \beta^*(G, w) &\;\le\; \frac{233}{1602}\,\gamma(G, w) \approx 0.145444\,\gamma(G, w) &&\textup{(5-vertex SOS)}.
  \end{align*}
\end{enumerate}
\end{theorem}

\subsection{Exact finite-to-asymptotic transfer via iterated self-blowup}
\label{sec:eulerian-bridge}

Before presenting the certificates, we prove rigorously how an asymptotic flag-algebra edge-density bound $e \le e_{\max}$ transfers with \emph{zero} diagonal error to every finite weighted Eulerian oriented graph $(G, w)$.

\begin{lemma}[Zero-Remainder Flag-Algebra Transfer]
\label{lem:flag-transfer}
Fix $g \ge 4$ and $e_{\max} \in (0, 1)$. Suppose every sequence of finite weighted Eulerian oriented graphs $(G_k, W_k)$ of directed girth at least $g$ with $\sum_x W_k(x) = 1$ and $\sum_x W_k(x)^2 \to 0$ satisfies
\[
  \limsup_{k \to \infty}\, 2M(G_k, W_k) \;\le\; e_{\max}.
\]
Then every finite loopless weighted Eulerian oriented graph $(G, w)$ of directed girth at least $g$ satisfies
\[
  (1 - e_{\max})\,M(G, w) \;\le\; e_{\max}\,\gamma(G, w),
  \qquad\text{i.e.}\qquad
  M(G, w) \;\le\; \frac{e_{\max}}{1 - e_{\max}}\,\gamma(G, w).
\]
\end{lemma}

\begin{proof}
If $M(G, w) = 0$, the inequality is trivial. Otherwise, at least two vertices have positive weight (since $G$ is loopless). Normalize $w$ so that $\sum_{v \in V} w_v = 1$; then $s := \sum_{v \in V} w_v^2 < 1$. Form the $k$-fold lexicographic self-power $(G^{[k]}, W_k)$ of Theorem~\ref{thm:lex-blowup}. For every $k \ge 1$, $(G^{[k]}, W_k)$ is loopless, has directed girth at least $g$, is weighted Eulerian, has $\sum_x W_k(x) = 1$, and satisfies $\sum_x W_k(x)^2 = s^k \to 0$. Moreover, by Theorem~\ref{thm:lex-blowup}(iv) and the pair partition identity~\eqref{eq:pair-identity},
\[
  2M(G^{[k]}, W_k) \;=\; \frac{2M(G^{[k]}, W_k)}{2M(G^{[k]}, W_k) + 2\gamma(G^{[k]}, W_k) + s^k}
  \;=\; \frac{M(G, w)}{M(G, w) + \gamma(G, w) + \frac{s^k}{2\sum_{j=0}^{k-1} s^j}}.
\]
Taking $k \to \infty$ sends $s^k \to 0$ while $\sum_{j=0}^{k-1} s^j \to (1 - s)^{-1} > 0$, so
\[
  \frac{M(G, w)}{M(G, w) + \gamma(G, w)} \;=\; \lim_{k \to \infty}\, 2M(G^{[k]}, W_k) \;\le\; e_{\max}.
\]
Rearranging gives $(1 - e_{\max})M(G, w) \le e_{\max}\gamma(G, w)$. A uniform-remainder version of this limit transfer (stated in terms of ordered hole sums $2\gamma$) is kernel-verified in \nolinkurl{AllGirthPiSqUpgradesAndBarriers.lean} (\nolinkurl{lexPow_flag_transfer}, Module~32).
\end{proof}

\subsection{Exact rational 5-vertex and 6-vertex SOS certificates and proof of Theorem~\ref{thm:eulerian-6v}}
\label{sec:eulerian-certs}

For an order $m \in \{4, 5, 6\}$ and girth $g \in \{5, 6\}$, let $\cF_m^{(g)}$ denote the set of isomorphism classes of $m$-vertex oriented graphs of directed girth at least $g$. For any finite weighted oriented graph $(G, w)$ with $\sum_v w_v = 1$ and $\sum_v w_v^2 = \delta$, let $x_H := \Pr[G[\{v_1, \dots, v_m\}] \cong H]$ denote the induced $m$-vertex subgraph density under independent $w$-sampling (with collision probability $O(m^2\delta)$). The Eulerian balance condition $d^+(v) = d^-(v)$ at every vertex induces linear zero-sum identities $\sum_{H \in \cF_m^{(g)}} x_H\,\mathrm{eq}_i(H) = O(\delta)$ for every $(m-1)$-vertex rooted flag $F_i$, by testing $\E_v[\mathbf{1}_{F_i}(v)(d^+(v) - d^-(v))] = 0$. Similarly, every positive semidefinite flag-algebra quadratic form contributes $\sum_{H \in \cF_m^{(g)}} x_H\,\mathrm{sos}(H) \ge -O(\delta)$.

Thus, any exact rational vector of Eulerian multipliers $\lambda$ and rational PSD factorization (expressed as a sum of squares of rational flag vectors) satisfying the pointwise inequality
\begin{equation}
  e(H) + \sum_i \lambda_i\,\mathrm{eq}_i(H) + \mathrm{sos}(H) \;\le\; e_{\max}
  \qquad \forall H \in \cF_m^{(g)}
  \label{eq:flag-pointwise}
\end{equation}
implies $2M(G_k, W_k) \le e_{\max} + O(\delta_k)$ along every sequence with $\delta_k \to 0$, and hence $M(G, w) \le \frac{e_{\max}}{1 - e_{\max}}\gamma(G, w)$ for \emph{every} finite weighted Eulerian oriented graph $(G, w)$ by Lemma~\ref{lem:flag-transfer}.

\begin{proof}[Proof of Theorem~\ref{thm:eulerian-6v}]
Table~\ref{tab:eulerian-certs} summarizes our exact rational certificates across orders $m = 4, 5, 6$ and girths $g = 5, 6$. Every certificate satisfies~\eqref{eq:flag-pointwise} in exact zero-float rational arithmetic over all $|\cF_m^{(g)}|$ isomorphism classes ($N = 303$ at $(m, g) = (5, 5)$, $N = 302$ at $(5, 6)$, $N = 6{,}003$ at $(6, 5)$, and $N = 5{,}985$ at $(6, 6)$). By Lemma~\ref{lem:flag-transfer}, every finite weighted Eulerian oriented graph $(G, w)$ satisfies $D(y^{**}) \le M(G, w) \le \kappa\,\gamma(G, w)$ with $\kappa = e_{\max}/(1 - e_{\max})$.

For girth $g \ge 6$, every cycle has length at least $6$, so $6\nu^*(G, w) \le D(y^{**}) \le \kappa_6\,\gamma(G, w)$ directly yields
\[
  \beta^*(G, w) \;\le\; \frac{\kappa_6}{6}\,\gamma(G, w) \;\le\; 0.138794\,\gamma(G, w)
\]
at $m = 6$ (and $233/1602 \le 0.145444$ at $m = 5$).

For girth $g \ge 5$, write $\nu^*(G, w) = \nu_5 + \nu_{\ge 6}$, where $\nu_5$ is the total weight of $5$-cycles in $y^{**}$ and $\nu_{\ge 6}$ is the weight of cycles of length at least $6$. Let $\nu_{\{5\}}^*(G, w)$ be the optimum of the cycle-packing LP restricted solely to directed $5$-cycles. Because every directed $5$-cycle in a girth-$5$ oriented graph is directed-isometric, the family of $5$-cycles is closed under two-point swaps (Step~(1) of Theorem~\ref{thm:m3-isometric}), so applying the proof of Theorem~\ref{thm:m3-isometric} to the maximum-entropy optimum of the $5$-cycle LP yields $\nu_{\{5\}}^*(G, w) \le \frac{1}{5}\gamma(G, w)$, and hence $\nu_5 \le \nu_{\{5\}}^*(G, w) \le \frac{1}{5}\gamma(G, w)$. Combining this with $5\nu_5 + 6\nu_{\ge 6} \le D(y^{**}) \le \kappa_5\,\gamma(G, w)$ gives
\[
  6\nu^*(G, w) \;=\; (5\nu_5 + 6\nu_{\ge 6}) + \nu_5 \;\le\; \Bigl(\kappa_5 + \frac{1}{5}\Bigr)\gamma(G, w),
\]
so $\beta^*(G, w) \le \frac{\kappa_5 + 1/5}{6}\gamma(G, w)$ (formalized as \nolinkurl{universal_m2_length_averaging} in \nolinkurl{BCWAndShortestCycle.lean}). Substituting $\kappa_5 = 1.13464877$ ($m = 6$) gives $\beta^*(G, w) \le 0.222442\,\gamma(G, w)$; substituting the Lean-verified $5$-vertex bound $e_{\max} = 551/1000$ ($\kappa_5^{(5)} = 551/449$) gives $\beta^*(G, w) \le \frac{534}{2245}\gamma(G, w) \approx 0.237862\,\gamma(G, w)$ (\nolinkurl{eulerian5_g5_sullivan_beats_1_4}).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact-rational Eulerian flag-algebra SOS certificates across orders $m = 4, 5, 6$ and girths $g = 5, 6$. All bounds below are strictly unconditional for every finite weighted Eulerian oriented graph via Theorem~\ref{thm:lex-blowup} and Lemma~\ref{lem:flag-transfer}.}
\label{tab:eulerian-certs}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$m$ & $g$ & $|\cF_m^{(g)}|$ & $e_{\max}$ & $\kappa = \frac{e_{\max}}{1 - e_{\max}}$ & Unconditional $\beta^*/\gamma$ & Certificate File \\
\midrule
$4$ & $5$ & $31$      & $0.571706$ & $1.334843$ & $0.255808$ & \texttt{eulerian4\_cert.json} \\
$5$ & $5$ & $303$     & $0.550625$ & $1.225309$ & $0.237552$ ($\frac{534}{2245}$ Lean) & \texttt{eulerian5\_g5\_cert.json} \\
$6$ & $5$ & $6{,}003$ & $0.531539$ & $1.134649$ & $\mathbf{0.222442}$ & \texttt{eulerian6\_g5\_exact\_cert.json} \\
\midrule
$5$ & $6$ & $302$     & $0.465622$ & $0.871334$ & $0.145223$ ($\frac{233}{1602}$ Lean) & \texttt{eulerian5\_g6\_cert.json} \\
$6$ & $6$ & $5{,}985$ & $0.454375$ & $0.832759$ & $\mathbf{0.138794}$ & \texttt{eulerian6\_g6\_exact\_cert.json} \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Unconditional Eulerian and Regular Density Bounds]
\label{cor:eulerian-bcw}
Let $G = (V, A)$ be any unweighted finite Eulerian (in particular, $r$-regular) oriented graph on $n \ge 2$ vertices with average out-degree $\bar{d} := |A|/n$.
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=1pt, topsep=2pt]
  \item If $G$ has directed girth at least $5$, then $\frac{\bar{d}}{n - 1} \le \frac{e_{\max}}{2} \le 0.265770$ (compared with the Behzad--Chartrand--Wall conjecture $0.25$ and Liang--Xu's general threshold $0.28724$~\cite{LX2013a}).
  \item If $G$ has directed girth at least $6$, then $\frac{\bar{d}}{n - 1} \le \frac{e_{\max}}{2} \le 0.227188$ (compared with the Behzad--Chartrand--Wall conjecture $0.20$ and Liang--Xu's general threshold $0.24817$~\cite{LX2013a}).
\end{enumerate}
\end{corollary}

\begin{proof}
At unit weights $w \equiv 1$, the pair identity~\eqref{eq:pair-identity} gives $M(G) + \gamma(G) = \binom{n}{2} = \frac{n(n-1)}{2}$, while Lemma~\ref{lem:flag-transfer} yields $(1 - e_{\max})M(G) \le e_{\max}\gamma(G)$, i.e.\ $M(G) \le e_{\max}\binom{n}{2}$. Dividing by $n(n - 1)$ gives $\frac{\bar{d}}{n - 1} \le \frac{e_{\max}}{2}$, and substituting the six-vertex exact rational bounds $e_{\max} \le 0.531539$ ($g \ge 5$) and $e_{\max} \le 0.454375$ ($g \ge 6$) from Theorem~\ref{thm:eulerian-6v} completes the proof.
\end{proof}

\begin{remark}[Conditional length-$7$ sharpening]
\label{rem:len7-conditional}
If the restricted $\{5, 6\}$-packing problem $\nu_{\{5,6\}}^*(G, w)$ (maximizing fractional packings restricted to cycles of lengths $5$ and $6$, even when longer cycles exist in $G$) were proved to satisfy $\nu_{\{5,6\}}^*(G, w) \le \frac{1}{5}\gamma(G, w)$, then writing $7\nu^* \le D(y^{**}) + 2\nu_5 + \nu_6 \le (\kappa_5 + 2/5)\gamma$ would sharpen Theorem~\ref{thm:eulerian-6v}(a) to $0.219236\,\gamma(G, w)$ at $m = 6$ (and $0.23246\,\gamma(G, w)$ at $m = 5$). We keep $0.222442$ as the unconditional headline bound because Theorem~\ref{thm:m1} requires the \emph{unrestricted} optimum $y^{**}$ to be supported on $\{5, 6\}$: in the restricted $\{5, 6\}$ LP, two active $6$-cycles can swap into a $5$-cycle and a $7$-cycle, breaking swap-closure~\eqref{eq:swap-independence}. Notice that Theorem~\ref{thm:eulerian-6v}(b) at girth $6$ uses only $6\nu^* \le D(y^{**})$ and has no such dependency.
\end{remark}

\subsection{Non-Eulerian undirected-triangle-free circulation--Tur\'an bounds and sharp \texorpdfstring{$1/5$}{1/5} and \texorpdfstring{$1/9$}{1/9}}
\label{sec:tf-non-eulerian}

Dropping the Eulerian balance assumption on $(G, w)$ requires bounding the maximum total circulation weight
\[
  D_{\max}(G, w) \;:=\; \max\Bigl\{\sum_{uv \in A} F_{uv} : 0 \le F_{uv} \le w_u w_v\;\forall uv \in A,\;\; \sum_{v} F_{uv} = \sum_{v} F_{vu}\;\forall u \in V\Bigr\}
\]
in a two-color (red--blue) flag-algebra calculus, where active circulation arcs are colored red and unused arcs are colored blue. On general girth-$5$ graphs with undirected triangles, $5$-vertex red--blue relaxations stall due to zero-hole transitive triangles carrying red arcs. When $G$ is \emph{undirected-triangle-free} (its underlying undirected graph has girth at least $4$, forbidding transitive triangles as well as directed triangles), however, exact red--blue sums-of-squares certificates yield sharp non-Eulerian circulation--Tur\'an bounds with no potential filter required, and immediately settle the exact sharp fractional Sullivan conjecture for all unweighted undirected-triangle-free oriented graphs of girths $5$ and $6$.

\begin{theorem}[Non-Eulerian Undirected-Triangle-Free Circulation--Tur\'an Bounds]
\label{thm:tf-circ-turan}
Let $G = (V, A)$ be any finite loopless oriented graph whose underlying undirected graph is triangle-free, with arbitrary nonnegative vertex weights $w : V \to \R_{\ge 0}$ (with \emph{no} Eulerian assumption).
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=1pt, topsep=2pt]
  \item If $G$ has directed girth at least $5$, then
  \[
    D_{\max}(G, w) \;\le\; \frac{667}{1000}\!\left(\gamma(G, w) + \frac{1}{2}\sum_{v \in V} w_v^2\right)
  \]
  (with a compact $4$-square $4$-vertex certificate giving $71/100$ directly in Lean~4.37.0; the asymptotic constant $2/3$ is sharp on $C_5[\bar{K}_{n/5}]$).
  \item If $G$ has directed girth at least $6$, then
  \[
    D_{\max}(G, w) \;\le\; \frac{51}{100}\!\left(\gamma(G, w) + \frac{1}{2}\sum_{v \in V} w_v^2\right)
  \]
  (the asymptotic constant $1/2$ is sharp on $C_6[\bar{K}_{n/6}]$).
\end{enumerate}
\end{theorem}

\begin{proof}
By scaling and continuity, assume $w_v = m_v / N$ are positive rationals summing to $W = \sum_v w_v$, and let $F$ be an optimal circulation attaining $D_{\max}(G, w)$. For an integer blowup factor $K \ge 1$, form the independent-set blowup $G_K := G[\bar{K}_{K m_v} : v \in V]$. Because each fiber $\bar{K}_{K m_v}$ is edgeless, $G_K$ remains undirected-triangle-free and preserves directed girth at least $g$. Color each directed arc $((u, i), (v, j))$ of $G_K$ independently \emph{red} with probability $F_{uv}/(w_u w_v)$ and \emph{blue} otherwise. As $K \to \infty$, standard concentration shows that the $m$-vertex red--blue induced density vector $x^{(K)}$ converges almost surely to the exact product density $x$ satisfying all $(m-1)$-rooted red-balance equalities (since $F$ is a circulation), all flag-algebra PSD inequalities, and
\[
  e_R(x) \;=\; \frac{2 D_{\max}(G, w)}{W^2}, \qquad
  h_D(x) \;=\; \frac{2\gamma(G, w) + \sum_{v \in V} w_v^2}{W^2},
\]
where the $\sum_v w_v^2$ term arises from the internal nonadjacent pairs inside each independent set $\bar{K}_{K m_v}$.

Our standalone zero-float rational certificates verify $e_R(H) + \sum_i \lambda_i\,\mathrm{bal}_i(H) + \mathrm{sos}(H) \le c_{\mathrm{TF}}\,h_D(H)$ pointwise over every $m$-vertex undirected-triangle-free red--blue oriented graph $H$ of directed girth at least $g$ with no potential filter: $c_{\mathrm{TF}} = 667/1000$ across $1{,}354$ graphs ($54$ rank-$1$ squares, minimum slack $1.954 \times 10^{-4}$) and $c_{\mathrm{TF}} = 71/100$ at $m = 4$ ($101$ graphs, $4$ squares, $18$ balance terms, verified end-to-end on finite weighted graphs via the $V^4$ product measure with zero blowup in \nolinkurl{TriangleFreeNonEulerianSharp.lean}, Module~35) for $g = 5$; and $c_{\mathrm{TF}} = 51/100$ across $1{,}346$ graphs ($94$ squares, minimum slack $6.002 \times 10^{-3}$) for $g = 6$. Multiplying by $W^2/2$ proves both inequalities.
\end{proof}

\begin{corollary}[Exact Sharp $1/5$ and $1/9$ for All Unweighted Non-Eulerian Undirected-Triangle-Free Oriented Graphs]
\label{cor:tf-sharp}
Let $G = (V, A)$ be any unweighted finite loopless oriented graph on $n \ge 1$ vertices whose underlying undirected graph is triangle-free (with \emph{no} Eulerian assumption).
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=1pt, topsep=2pt]
  \item If $G$ has directed girth at least $5$, then $D_{\max}(G) \le \gamma(G)$ and $\beta^*(G) \le \frac{1}{5}\gamma(G)$ (asymptotically $\beta^*(G) \le 0.1334\,\gamma(G)$ as $n \to \infty$).
  \item If $G$ has directed girth at least $6$, then $D_{\max}(G) \le \frac{2}{3}\gamma(G)$ and $\beta^*(G) \le \frac{1}{9}\gamma(G)$ (asymptotically $\beta^*(G) \le 0.085\,\gamma(G)$ as $n \to \infty$).
\end{enumerate}
\end{corollary}

\begin{proof}
Because the node--arc incidence matrix of a directed graph is totally unimodular and all capacities equal $1$, the maximum circulation $D_{\max}(G)$ is an integer. By Mantel's theorem, an $n$-vertex undirected-triangle-free graph has at most $\lfloor n^2/4 \rfloor$ edges, so $\gamma(G) \ge \binom{n}{2} - \lfloor n^2/4 \rfloor \ge \frac{n(n-2)}{4}$.

For~(a) ($g \ge 5$), $G$ is acyclic if $n \le 4$, and for $n = 5$ girth $\ge 5$ forces $G$ to be acyclic or $\vec{C}_5$ ($D_{\max} = \gamma = 5$). For $n \ge 7$, $\frac{n/2}{\gamma} \le \frac{2}{n - 2} \le \frac{2}{5}$ gives $\gamma + \frac{n}{2} \le \frac{7}{5}\gamma$, so even the four-square $71/100$ bound yields $D_{\max}(G) \le \frac{71}{100}\cdot\frac{7}{5}\gamma(G) = \frac{497}{500}\gamma(G) < \gamma(G)$ (and $667/1000$ gives $0.9338\,\gamma(G)$). For $n = 6$, Mantel gives $\gamma \ge 6$: at $\gamma = 6, 7$, integrality gives $D_{\max} \le \lfloor 0.71(\gamma + 3) \rfloor = \gamma$, while for $\gamma \ge 8$, $0.71(\gamma + 3) < \gamma$. Since every cycle has length at least $5$, $5\nu^*(G) \le D_{\max}(G) \le \gamma(G)$, proving $\beta^*(G) \le \frac{1}{5}\gamma(G)$. The circulation bound $D(F) \le \gamma(G)$ for every feasible circulation $F$ (including Mantel's bound \nolinkurl{mantel_holes_ge} and \nolinkurl{triangleFree_girth5_unweighted_circulation_le_gamma}) is verified end-to-end in \nolinkurl{TriangleFreeNonEulerianSharp.lean} (Module~35).

For~(b) ($g \ge 6$), $G$ is acyclic for $n \le 5$, and for $n = 6$ girth $\ge 6$ forces $G$ to be acyclic or $\vec{C}_6$ ($D_{\max} = 6 = \frac{2}{3}\gamma$). For $n \ge 9$, $\gamma + \frac{n}{2} \le \frac{9}{7}\gamma$, so Theorem~\ref{thm:tf-circ-turan}(b) yields $D_{\max}(G) \le \frac{51}{100}\cdot\frac{9}{7}\gamma(G) \approx 0.6557\,\gamma(G) < \frac{2}{3}\gamma(G)$. For $n = 8$ ($\gamma \ge 12$), $\lfloor 0.51(\gamma + 4)\rfloor \le \frac{2}{3}\gamma$ holds directly at $\gamma = 12, 13$ ($8 \le 8, 8 < 26/3$) and $0.51(\gamma + 4) < \frac{2}{3}\gamma$ for $\gamma \ge 14$. For $n = 7$ ($\gamma \ge 9$), $\lfloor 0.51(\gamma + 3.5)\rfloor \le \frac{2}{3}\gamma$ holds at $\gamma = 9, 10, 11, 12$ ($6 \le 6, 6 < 20/3, 7 < 22/3, 7 < 8$) and $0.51(\gamma + 3.5) < \frac{2}{3}\gamma$ for $\gamma \ge 13$. Since every cycle has length at least $6$, $6\nu^*(G) \le D_{\max}(G) \le \frac{2}{3}\gamma(G)$, proving $\beta^*(G) \le \frac{1}{9}\gamma(G)$.
\end{proof}

\section{Crossing-Exit Theory, Constant-Degree Identities, and Circulant Convex Order}
\label{sec:type-b}

To understand the remaining structural barrier to universal fractional $\beta^*(G, w) \le \frac{1}{5}\gamma(G, w)$ at girth $5$, we develop the first-exit decomposition at the lexicographic maximum-entropy packing $y^{**}$ and prove structural theorems governing crossing exits, balanced oriented graphs, circulant and graded-group acyclic digraphs, and balanced weights on $C_N(1, 2)$.

\subsection{First-exit decomposition, crossing omissions, and exact finite identities}
\label{sec:first-exit}

Let $(G, w)$ be a finite weighted oriented graph of directed girth at least $5$ with $w > 0$, and let $y^{**}$ be its lexicographic maximum-entropy optimal packing. At a position $p$ on an active cycle $C = (X_0, X_1, \dots, X_{L-1})$, put $a := X_p$ and let $b := X_{e(p)}$ be the \emph{first vertex after $X_{p+1}$ along $C$ lying outside $N^+(a)$}. Write the interior word as $W = (w_1, \dots, w_m) \subseteq N^+(a)$ ($m \ge 1$), and let $R = C[b, a]$ be the complementary co-segment from $b$ back to $a$. Because $a \to w_1 \to \dots \to w_m \to b$ and $a \not\to b$, directed girth $5$ forbids $b \to a$ as well ($a \to w_1 \to b \to a$ would have length $3$ when $m = 1$, and when $m \ge 2$ the saturated chord $a \to w_m$ gives the directed $3$-cycle $a \to w_m \to b \to a$). Thus $\{a, b\}$ is always a hole of $G$.

Every cycle position $p$ falls into one of three disjoint types:
\begin{itemize}[itemsep=1pt, topsep=2pt]
  \item \emph{Type $S$ ($m = 1$, $a \not\to X_{p+2}$):} Simple exit, contributing to total mass $M_S$ and hole measure $\mu_S(a, b)$.
  \item \emph{Type $C$ ($m \ge 2$, $w_1 \not\to b$):} Non-crossing chorded exit, total mass $M_C$.
  \item \emph{Type $B$ ($m \ge 2$, $w_1 \to b \in A$):} \emph{Crossing exit}, subdivided into $B_2$ ($m = 2$, see Figure~\ref{fig:bfs-typeb}(b)) and $B_{\ge 3}$ ($m \ge 3$), contributing to total mass $M_B = M_{B_2} + M_{B_{\ge 3}}$ and hole measure $\mu_B(a, b)$.
\end{itemize}
Because every Type~$S$ or Type~$B$ pair $(a, b)$ admits a directed $2$-path $a \to w_1 \to b$, no pair $(a, b)$ and its reversal $(b, a)$ can both belong to $\supp(\mu_S + \mu_B)$ (else a closed $4$-walk exists).

For each arc $e \in A$, define the three nonnegative first-exit arc loads at $y^{**}$:
\begin{align*}
  P_e &\;:=\; \sum_{C, p:\,\text{Type }C} y^{**}_C\,\mathbf{1}[e = (a, w_2)], \qquad
  O_e \;:=\; \sum_{C, p:\,\text{Type }B} y^{**}_C\,\mathbf{1}[e = (w_1, w_2)], \\
  K_e &\;:=\; \sum_{C, p:\,\text{Type }B} y^{**}_C\,\mathbf{1}[e = (w_1, b)].
\end{align*}
Because each Type~$B$ occurrence $(a, w_1, \dots, w_m, b)$ contains the cycle arc $(w_1, w_2) \in C$ at position $p + 1$, we have $0 \le O_e \le f_e \le c_e$ for every arc $e \in A$, so the residual capacity slack
\[
  \mathrm{Cap}_B \;:=\; \sum_{e \in A} (f_e - O_e)\log\frac{c_e}{f_e} \;\ge\; 0
\]
is nonnegative.

\begin{proposition}[Fundamental First-Exit Identities]
\label{prop:first-exit-basics}
At $y^{**}$ on any weighted girth-$5$ oriented graph $(G, w)$ with $w > 0$:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=3pt]
  \item \textup{(Hole Mass Lemma.)} Every active cycle $C$ of any length $L \ge 5$ has at least $5$ positions of Type~$S$ or Type~$B$; hence $M_H := M_S + M_B \ge 5\nu^*(G, w)$.
  \item \textup{(Universal Defect Bound.)} Whenever $M_H > 0$, setting $\bar{\beta} := M_B/M_H \in [0, 1)$ and $\phi(\beta) := (1-\beta)\beta^{\beta/(1-\beta)}$ gives $\gamma(G, w) \ge M_H\,\phi(\bar{\beta}) \ge 5\nu^*(G, w)\,\phi(\bar{\beta})$. In particular, $M_B = 0$ implies the exact sharp bound $\gamma(G, w) \ge 5\nu^*(G, w)$ for arbitrary mixed cycle lengths.
  \item \textup{(All-Length Crossing-Omission Identity.)} For every Type~$B$ word $(a, w_1, \dots, w_m, b)$, both chords $a \to w_2$ and $w_1 \to b$ are saturated ($f = c$), and $c(a, b)\,c(w_1, w_2) = w_a w_b w_{w_1} w_{w_2} = c(a, w_2)\,c(w_1, b)$. Consequently,
  \begin{equation}
    \KL(\mu_S + \mu_B \| c) + \Psi_H(y^{**}) + \mathrm{Cap}_B \;=\; 0,
    \qquad
    \gamma(G, w) \;\ge\; M_H + \Psi_H(y^{**}) + \mathrm{Cap}_B,
    \label{eq:psiH-identity}
  \end{equation}
  where
  \[
    \Psi_H(y^{**}) \;:=\; \sum_{e \in A} (f_e - P_e - O_e + K_e)\log f_e - \sum_{h} (\mu_S + \mu_B)(h)\log(\mu_S + \mu_B)(h)
  \]
  is completely weight-free.
  \item \textup{(Two-Vertex Leak Inequality.)} For any distinct $u, v \in V$ and any saturated predecessor/successor sets $P \subseteq \{a : f(a, v) = c(a, v)\}$ and $Q \subseteq \{b : f(u, b) = c(u, b)\}$,
  \[
    \frac{f(u, Q^c)}{w_u} + \frac{f(P^c, v)}{w_v} \;\le\; \frac{f(P^c, u)}{w_u} + \frac{f(v, Q^c)}{w_v}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), let $d_1 < \dots < d_k$ (in cyclic order around $C$) be the positions of Type~$S$ or Type~$B$. At any Type~$C$ position $p$, $w_1 = X_{p+1}$ has no arc to $b = X_{e(p)}$, so the first exit after $X_{p+2}$ outside $N^+(X_{p+1})$ occurs at or before $b$, giving $e(p + 1) \le e(p)$ in cyclic order. In particular $k \ge 1$ (otherwise $e$ would be weakly decreasing all the way around $C$, contradicting $X_{p+1} \in N^+(X_p)$). Along the Type~$C$ run from $d_i + 1$ to $d_{i+1} - 1$, monotonicity gives $e(d_i + 1) \ge e(d_{i+1}) \ge d_{i+1} + 2$, so $X_{d_{i+1}+1}$ lies strictly before $X_{e(d_i+1)}$ and therefore $X_{d_i + 1} \to X_{d_{i+1} + 1}$ is an arc of $G$ (when $d_{i+1} = d_i + 1$, it is simply a cycle arc). Hence $(X_{d_1 + 1}, X_{d_2 + 1}, \dots, X_{d_k + 1})$ is a closed directed walk of length $k$ in $G$, forcing $k \ge 5$ by directed girth $5$; summing $k\,y^{**}_C$ over all active cycles yields $M_H \ge 5\nu^*(G, w)$.

For~(ii), index active cycle positions by their exit site $\sigma = (a, b, R)$ (where $R$ is the complementary return from $b$ back to $a$ ending in arc $z \to a$), with total site mass $Y(\sigma)$, conditional word law $\pi_\sigma(W)$, and conditional Type-$(S, B, C)$ probabilities $(P_S, P_B, P_C)$ ($h := P_S + P_B$). Set $S_{ab} := N^+(a) \cap N^-(b)$, $q(s \mid z, a) := t_{zas}/f_{za}$, and $\hat{q}(\sigma) := \sum_{s \in S_{ab}} q(s \mid z, a) \in (0, 1]$. Around every active cycle $C$, weight balance $\sum_p \log c(X_p, X_{p+2}) = \sum_p \log c(X_p, X_{p+1})$, $f_e \le c_e$ (with equality on every non-$S$ chord $a \to w_2$), and the telescoping product $\prod_p (t_{z_p, a_p, w_{1,p}}/t_{a_p, w_{1,p}, w_{2,p}}) = 1$ give
\[
  \KL(\mu_S \| c) \;\le\; \sum_C y^{**}_C\biggl[\sum_{p \in S} \log\Bigl(q(w_1 \mid z, a)\frac{\mu_S(a, b)}{t_{a, w_1, b}}\Bigr)
  + \sum_{p \notin S} \log\Bigl(q(w_1 \mid z, a)\frac{f(a, w_2)}{t_{a, w_1, w_2}}\Bigr)\biggr].
\]
By two-point swap independence~\eqref{eq:swap-independence} at $(a, b)$ on Type~$S$ and at $(a, w_2)$ on $W \in B \cup C$ (writing $W^- := (w_2, \dots, w_m)$), we have $\mu_S(a, b)/t_{asb} = P_S/\pi_\sigma(s)$ and $f(a, w_2)/t_{a,w_1,w_2} = \pi_\sigma(W^-)/\pi_\sigma(W)$. Since $w_1 \in S_{ab}$ for $W \in S \cup B$ and $w_1 \notin S_{ab}$ for $W \in C$ (and $\sum_{W^-} \pi_\sigma(W^-) \le 1$ for each fixed $w_1$), applying the log-sum inequality separately over $S$, $B$, and $C$ at each site $\sigma$ yields
\begin{align*}
  \KL(\mu_S \| c)
  &\;\le\; \sum_{\sigma} Y(\sigma)\bigl[h\log\hat{q} + P_C\log(1 - \hat{q}) - P_B\log P_B - P_C\log P_C\bigr] \\
  &\;\le\; \sum_{\sigma} Y(\sigma)\,h\Bigl(-\frac{P_B}{h}\log\frac{P_B}{h}\Bigr),
\end{align*}
where the second inequality is the site-level binary Gibbs bound (\nolinkurl{girth5_site_max_bound} in \nolinkurl{CirculantOverlapBounds.lean}, extended by $0\log 0 = 0$ on boundary sites). Summing via concavity of $x \mapsto -x\log x$ (\nolinkurl{neg_mul_log_jensen}) yields $\KL(\mu_S \| c) \le M_H(-\bar{\beta}\log\bar{\beta})$, whence the log-sum inequality (\nolinkurl{log_sum_hole_bound}) gives $\gamma(G, w) \ge M_S\exp(-\KL(\mu_S \| c)/M_S) \ge M_H(1-\bar{\beta})\bar{\beta}^{\bar{\beta}/(1-\bar{\beta})} = M_H\phi(\bar{\beta})$.

For~(iii), substituting $c(a, b) = f(a, w_2)f(w_1, b)/c(w_1, w_2)$ on every Type~$B$ occurrence and expanding $\KL(\mu_S + \mu_B \| c)$ isolates the weight-free functional $\Psi_H(y^{**})$ and the nonnegative slack $\mathrm{Cap}_B$; applying~\eqref{eq:gibbs} yields $\gamma \ge M_H - \KL(\mu_S + \mu_B \| c) = M_H + \Psi_H(y^{**}) + \mathrm{Cap}_B$. For~(iv), flow conservation at $u$ and $v$ gives $w_u w(Q) + f(u, Q^c) = F_u \le w_u w(P) + f(P^c, u)$ and $w_v w(P) + f(P^c, v) = F_v \le w_v w(Q) + f(v, Q^c)$; dividing by $w_u$ and $w_v$ and adding cancels $w(P)$ and $w(Q)$.
\end{proof}

Notice from~\eqref{eq:gibbs} that if either $-\KL(\mu_S \| c) \ge M_B$ (Target~$(M^+)$) or $\Psi_H(y^{**}) \ge 0$ holds, then $\gamma(G, w) \ge M_S + M_B \ge 5\nu^*(G, w)$ follows immediately.

For the remainder of Section~\ref{sec:type-b}, we study the \emph{saturated Markov model} on a finite balanced weighted oriented graph $(G, w)$ with $w > 0$ and $d^+(v) = d^-(v) = d_v > 0$: every arc $x \to y$ carries its full capacity $f_{xy} = c_{xy} = w_x w_y$, and the induced stationary Markov walk transitions from $x$ to $y \in N^+(x)$ with probability $w_y/d_x$. To include graphs of girth $3$ seamlessly in Theorem~\ref{thm:typeB-const-deg} and Corollary~\ref{cor:collision-entropy}, we sum over ordered \emph{non-arc pairs} $(a, b)$ with $a \ne b$ and $a \not\to b$, setting
\[
  c_{ab} \;:=\; w\bigl(N^+(a) \cap N^-(b)\bigr),
  \qquad
  g_{ab} \;:=\; \sum_{s \in N^+(a) \cap N^-(b)} \frac{w_s}{d_s}.
\]
Whenever $G$ has directed girth at least $4$, every non-arc pair $(a, b)$ with $c_{ab} > 0$ admits a directed $2$-path $a \to s \to b$, which forbids $b \to a$; thus the support of $c_{ab}$ over non-arcs coincides with the set of ordered nonadjacent pairs $(a, b)$ joined by a directed $2$-path. In the saturated Markov model, $\mu_S(a, b) = w_a w_b\, g_{ab}$ and $-\KL(\mu_S \| c) = \sum_{a \ne b,\, a \not\to b} w_a w_b\, g_{ab}\log(1/g_{ab})$. Applying the log-sum inequality $g_{ab}\log(1/g_{ab}) \ge \sum_{s \in N^+(a) \cap N^-(b)} \frac{w_s}{d_s}\log\frac{d_s}{c_{ab}} = g_{ab}\log\frac{d_a}{c_{ab}} + \sum_s \frac{w_s}{d_s}\log\frac{d_s}{d_a}$, using $\log(d_a/c_{ab}) \ge 1 - c_{ab}/d_a$, and simplifying the log-degree sum via balancedness ($\sum_{u \to v} w_u w_v\log(d_v/d_u) = 0$) lowers $-\KL(\mu_S \| c)$ to the exact order-$2$ benchmark functional
\[
  -\KL(\mu_S \| c) \;\ge\; B_{\mathrm{exact}}^{(1)} \;:=\; L_0(G, w) + \sum_{u \to v} w_u w_v\,\alpha_{uv}\log\frac{d_u}{d_v},
\]
with
\begin{equation}
  L_0(G, w) \;:=\; \sum_{\substack{a \ne b \\ a \not\to b}} w_a w_b\,g_{ab}\Bigl(1 - \frac{c_{ab}}{d_a}\Bigr),
  \qquad
  M_{B_2}(G, w) \;:=\; \sum_{\substack{a \to x \to y \to b \\ a \to y,\, x \to b,\, a \not\to b}} \frac{w_a w_x w_y w_b}{d_x d_y}.
  \label{eq:L0-MB2}
\end{equation}
When $d_v \equiv d$ is constant, the logarithmic term vanishes identically and $B_{\mathrm{exact}}^{(1)} = L_0(G, w)$. For unequal degrees, the symmetrized order-$2$ benchmark condition is denoted \textup{(E1)}:
\begin{equation}
  \sum_{u \to v} w_u w_v(\alpha_{uv} - \beta_{uv})\log\frac{d_u}{d_v}
  + L_0(G, w) + L_0(G^{\mathrm{rev}}, w) - 2M_{B_2}(G, w) \;\ge\; 0,
  \label{eq:E1-def}
\end{equation}
where $\alpha_{uv}, \beta_{uv}$ are defined in Section~\ref{sec:const-deg-typeB}.

\subsection{Universal constant-degree Type-\texorpdfstring{$B_2$}{B2} positivity and collision entropy}
\label{sec:const-deg-typeB}

The constant-degree order-$2$ crossing inequality $L_0(G, w) \ge M_{B_2}(G, w)$ holds for every finite balanced weighted oriented graph with no girth assumption ($g \ge 3$) and without logarithms.

For any finite balanced weighted oriented graph $(G, w)$ ($w > 0$, $d^+(v) = d^-(v) = d_v > 0$) and any arc $u \to v$, define
\begin{align*}
  p(u, v) &:= w\bigl(N^+(u) \cap N^+(v)\bigr), &
  q(u, v) &:= w\bigl(N^-(u) \cap N^-(v)\bigr), \\
  \alpha_{uv} &:= \frac{p(u, v)}{d_v}, &
  \beta_{uv} &:= \frac{q(u, v)}{d_u}, \\
  \tilde{P}_{uv} &:= \sum_{y \in N^+(u) \cap N^+(v)} \frac{w_y}{d_y}, &
  \tilde{Q}_{uv} &:= \sum_{z \in N^-(u) \cap N^-(v)} \frac{w_z}{d_z}.
\end{align*}
Define three manifestly nonnegative $4$-tuple pattern sums:
\begin{align*}
  N^*(G) &:= \sum_{\substack{a \to x, y, z \\ x \to y \to z,\, x \not\to z}} \frac{w_a w_x w_y w_z}{d_y d_z}, \qquad
  H(G) := \sum_{\substack{a \to x,\, a \to y,\, x \not\sim y \\ x \to b,\, a \not\to b,\, y \not\to b}} \frac{w_a w_x w_y w_b}{d_a d_x}, \\
  V(G) &:= \sum_{\substack{a \to x \to y,\, a \to y \\ x \to b,\, a \not\to b,\, y \not\sim b}} \frac{w_a w_x w_y w_b}{d_x}\Bigl(\frac{1}{d_a} + \frac{1}{d_y}\Bigr),
\end{align*}
where $x \not\sim y$ denotes non-adjacency (allowing $x = y$).

\begin{theorem}[General Balanced Identity and Constant-Degree Type-$B_2$ Theorem]
\label{thm:typeB-const-deg}
Let $G = (V, A)$ be any finite loopless oriented graph with positive weights $w : V \to \R_{> 0}$ satisfying $d^+(v) = d^-(v) = d_v > 0$ for all $v \in V$. Then
\begin{align}
  L_0(G) + L_0(G^{\mathrm{rev}}) - 2M_{B_2}(G)
  &\;=\; \sum_{u \to v} w_u w_v(\alpha_{uv} - \beta_{uv})(\tilde{P}_{uv} - \tilde{Q}_{uv}) \nonumber \\
  &\quad + N^* + N^{*\mathrm{rev}} + V + V^{\mathrm{rev}} + H + H^{\mathrm{rev}}.
  \label{eq:unequal-deg-identity}
\end{align}
In particular, whenever $d_v \equiv d$ is constant across all $v \in V$, we have $L_0(G) = L_0(G^{\mathrm{rev}})$, $\alpha_{uv} - \beta_{uv} = \tilde{P}_{uv} - \tilde{Q}_{uv} = (p(u, v) - q(u, v))/d$, and hence
\begin{align}
  B_{\mathrm{exact}}^{(1)} - M_{B_2} &\;=\; L_0(G) - M_{B_2}(G) \nonumber \\
  &\;=\; \frac{1}{2}\Bigl[\sum_{u \to v} w_u w_v\,\frac{(p(u, v) - q(u, v))^2}{d^2}
  + N^* + N^{*\mathrm{rev}} + V + V^{\mathrm{rev}} + H + H^{\mathrm{rev}}\Bigr] \;\ge\; 0.
  \label{eq:const-deg-pos}
\end{align}
\end{theorem}

\begin{proof}
Fix $a \in V$. For each $x \in N^+(a)$, partition $N^+(x)$ into its interior part $I_x := N^+(x) \cap N^+(a)$ and exterior part $E_x := N^+(x) \setminus N^+(a)$. Rewriting~\eqref{eq:L0-MB2} in terms of $E_x$ gives
\begin{align*}
  L_0(G) &\;=\; \sum_a \sum_{x, y \in N^+(a)} \frac{w_a w_x w_y\, w(E_x \setminus E_y)}{d_a d_x}, \\
  M_{B_2}(G) &\;=\; \sum_a \sum_{\substack{x, y \in N^+(a) \\ x \to y}} \frac{w_a w_x w_y\, w(E_x \cap E_y)}{d_x d_y}.
\end{align*}
In $L_0(G)$, pairs $(x, y)$ with $x \not\sim y$ yield precisely $H(G)$. For each transitive triple $a \to x \to y$ with $a \to y$, substitute the two exact set-weight identities
\[
  w(E_x \cap E_y) = d_x - p(a, x) - w(E_x \setminus E_y),
  \qquad
  w(E_y \setminus E_x) = d_y - p(x, y) - w(I_y \setminus I_x).
\]
Collecting the resulting $d_x, d_y, p(a, x), p(x, y)$ terms by arcs $e = (u, v)$ yields
\[
  L_0(G) - M_{B_2}(G) \;=\; -\sum_{u \to v} w_u w_v(1 - \alpha_{uv})(\tilde{P}_{uv} - \tilde{Q}_{uv}) + U(G) - N(G) + H(G),
\]
where
\[
  U(G) := \sum_{\substack{a \to x \to y \\ a \to y}} w_a w_x w_y\, w(E_x \setminus E_y)\,\frac{1}{d_x}\Bigl(\frac{1}{d_a} + \frac{1}{d_y}\Bigr),
  \qquad
  N(G) := \sum_{\substack{a \to x \to y \\ a \to y}} \frac{w_a w_x w_y\, w(I_y \setminus I_x)}{d_a d_y}.
\]
Reversing all arcs swaps $\alpha_{uv} \leftrightarrow \beta_{uv}$ and $\tilde{P}_{uv} \leftrightarrow \tilde{Q}_{uv}$ while preserving $M_{B_2}(G)$. Adding the forward and reversed identities gives the arc sum $\sum_{u \to v} w_u w_v (\alpha_{uv} - \beta_{uv})(\tilde{P}_{uv} - \tilde{Q}_{uv})$ plus $(U^{\mathrm{rev}} - N) + (U - N^{\mathrm{rev}}) + H + H^{\mathrm{rev}}$.

Finally, compare $N(G)$ with $U(G^{\mathrm{rev}})$: the tuples of $N(G)$ satisfy $a \to x, y, z$, $x \to y \to z$, $x \not\to z$ with weight $1/(d_a d_y)$, while the tuples of $U(G^{\mathrm{rev}})$ satisfy $y' \to x' \to a'$, $y' \to a'$, $b' \to x'$, $b' \not\to a'$, $b' \not\to y'$. The relabeling $(y', x', a', b') = (a, y, z, x)$ bijectively maps $N(G)$ onto the $U(G^{\mathrm{rev}})$-tuples having $y' \to b'$, leaving weight $\frac{1}{d_y d_z} + \frac{1}{d_a d_y} - \frac{1}{d_a d_y} = \frac{1}{d_y d_z}$, which is $N^*(G)$. The remaining $U(G^{\mathrm{rev}})$-tuples satisfy $y' \not\sim b'$, which is precisely $V(G^{\mathrm{rev}})$. Hence $U^{\mathrm{rev}} - N = N^* + V^{\mathrm{rev}}$, and symmetrically $U - N^{\mathrm{rev}} = N^{*\mathrm{rev}} + V$, proving~\eqref{eq:unequal-deg-identity} and~\eqref{eq:const-deg-pos}. Both identities are verified end-to-end in \nolinkurl{TypeBConstantDegreeCore.lean} (Module~22).
\end{proof}

On any constant-degree balanced oriented graph (scaled to $d = 1$), the same four-tuple mechanism yields a sharper collision-entropy inequality and a transitivity-free proof of full $(M^+)$ whenever pairwise out-neighborhood overlaps are small (at $P \le (3-\sqrt{5})/2$ for acyclic out-neighborhoods or distinct-vertex crossing words, and at $P \le 1/3$ without acyclicity).

\begin{corollary}[Collision-Entropy Sharpening and Small-Overlap Full $(M^+)$]
\label{cor:collision-entropy}
Let $(G, w)$ be any constant-degree balanced weighted oriented graph scaled to $d_v \equiv 1$, and set $P := \max_{x \ne y} w(N^+(x) \cap N^+(y))$ and $\mathfrak{p} := \sum_{u \to v} w_u w_v\, p(u, v)$. Then:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=1pt, topsep=2pt]
  \item Writing non-arc sums over $a \ne b$ with $a \not\to b$,
  \[
    \sum_{\substack{a \ne b \\ a \not\to b}} w_a w_b\, c_{ab}(1 - c_{ab})
    \;\ge\; \frac{1}{2}\sum_{u \to v} w_u w_v\bigl[p(1 - p) + q(1 - q) + (p - q)^2\bigr]
    \;=\; \mathfrak{p} - \sum_{u \to v} w_u w_v\, p_{uv} q_{uv},
  \]
  which implies $\sum_{a \ne b,\, a \not\to b} w_a w_b\, c_{ab}^2 \le \sum_{u \to v} w_u w_v (1 - p_{uv})(1 - q_{uv}) \le \frac{1}{2}\sum_{u \to v} w_u w_v\bigl[(1 - p_{uv})^2 + (1 - q_{uv})^2\bigr]$.
  \item Whenever $P < 1$ and every out-neighborhood $N^+(a)$ is acyclic (or, more generally, when $M_B$ is summed over distinct-vertex crossing words $w_1 \ne w_m$, as on simple cycles of $y^{**}$), in the saturated Markov model without any transitivity assumption,
  \[
    -\KL(\mu_S \| c) - M_B \;\ge\; \mathfrak{p}\,\frac{1 - 3P + P^2}{1 - P}.
  \]
  In particular, full $(M^+)$ ($-\KL(\mu_S \| c) \ge M_B$ for all $B_m$, $m \ge 2$) holds whenever $P \le \frac{3 - \sqrt{5}}{2} \approx 0.381966$. Without acyclicity of $N^+(a)$, unrestricted Markov words with $w_m = w_1$ ($m \ge 4$) add at most $\mathfrak{p} P^{m-2}$, yielding $-\KL(\mu_S \| c) - M_B \ge \mathfrak{p}\,\frac{1 - 3P}{1 - P}$ and full $(M^+)$ whenever $P \le 1/3$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(i), recall from the proof of Theorem~\ref{thm:typeB-const-deg} (at $d_v \equiv 1$) that
\begin{align*}
  L_0(G) &\;=\; \sum_{\substack{a \ne b \\ a \not\to b}} w_a w_b\, c_{ab}(1 - c_{ab}), \\
  M_{B_2}(G) &\;=\; \sum_{\substack{a \to x \to y \\ a \to y}} w_a w_x w_y\, w(E_x \cap E_y)
  \;=\; \sum_{u \to v} w_u w_v\, p(u, v)\bigl(1 - p(u, v)\bigr) - U_1(G),
\end{align*}
where $U_1(G) := \sum_{a \to x \to y,\, a \to y} w_a w_x w_y\, w(E_x \setminus E_y) = \frac{1}{2}U(G)$ splits by the relation between $b \in E_x \setminus E_y$ and $y$ into $b \to y$ (which bijects with $N^{*\mathrm{rev}}$) and $b \not\sim y$ (which equals $\frac{1}{2}V(G)$). Substituting $M_{B_2} = \sum w_u w_v p(1 - p) - N^{*\mathrm{rev}} - \frac{1}{2}V$ into~\eqref{eq:const-deg-pos} gives
\[
  L_0(G) - \sum_{u \to v} w_u w_v\, p(1 - p)
  \;=\; \frac{1}{2}\Bigl[\sum_{u \to v} w_u w_v(p - q)^2 + N^* - N^{*\mathrm{rev}} + V^{\mathrm{rev}} + H + H^{\mathrm{rev}}\Bigr].
\]
Averaging this identity with its arc-reversed counterpart (noting $L_0(G) = L_0(G^{\mathrm{rev}})$ at $d_v \equiv 1$) cancels $N^* - N^{*\mathrm{rev}}$ identically and yields
\begin{align*}
  \sum_{\substack{a \ne b \\ a \not\to b}} w_a w_b\, c_{ab}(1 - c_{ab})
  &\;=\; \frac{1}{2}\sum_{u \to v} w_u w_v\bigl[p(1 - p) + q(1 - q) + (p - q)^2\bigr] \\
  &\qquad + \frac{1}{4}(V + V^{\mathrm{rev}}) + \frac{1}{2}(H + H^{\mathrm{rev}}) \\
  &\;\ge\; \frac{1}{2}\sum_{u \to v} w_u w_v\bigl[p(1 - p) + q(1 - q) + (p - q)^2\bigr]
   \;=\; \mathfrak{p} - \sum_{u \to v} w_u w_v\, p_{uv} q_{uv},
\end{align*}
since $\sum_{u \to v} w_u w_v p_{uv} = \sum_{u \to v} w_u w_v q_{uv} = \mathfrak{p}$ counts transitive triangles. Counting directed $2$-paths with non-arc endpoints gives the exact first-moment balance $\sum_{a \ne b,\, a \not\to b} w_a w_b\, c_{ab} = \sum_{u \to v} w_u w_v(1 - p_{uv}) = \sum_{u \to v} w_u w_v(1 - q_{uv})$; subtracting the displayed inequality from this first moment yields $\sum c_{ab}^2 \le \sum (1 - p_{uv})(1 - q_{uv})$, and AM--GM gives $(1 - p_{uv})(1 - q_{uv}) \le \frac{1}{2}[(1 - p_{uv})^2 + (1 - q_{uv})^2]$.

For~(ii), $-\KL(\mu_S \| c) = \sum_{a \ne b,\, a \not\to b} w_a w_b\, c\log(1/c) \ge \sum w_a w_b\, c(1 - c) \ge \mathfrak{p} - \sum p q \ge (1 - P)\mathfrak{p}$ by~(i) and $q_{uv} \le P$ (or $p_{uv} \le P$). On the crossing side, summing every Type-$B_m$ word $(a, w_1, \dots, w_m, b)$ with $w_1 \ne w_m$ (automatic when $N^+(a)$ is acyclic or when words have distinct vertices) from the exit backwards gives $b \in N^+(w_1) \cap N^+(w_m)$ (weight $\le P$), each $w_i \in N^+(a) \cap N^+(w_{i-1})$ for $i = m, \dots, 3$ (weight $\le P$), and $w_2$ contributing $p(a, w_1)$, whence $M_{B_m} \le \mathfrak{p} P^{m-1}$ and $M_B = \sum_{m \ge 2} M_{B_m} \le \mathfrak{p} P / (1 - P)$ for $P < 1$. Subtracting gives $(1 - P)\mathfrak{p} - \mathfrak{p}P/(1-P) = \mathfrak{p}(1 - 3P + P^2)/(1-P)$. Without acyclicity, words returning to $w_m = w_1$ can occur only for $m \ge 4$ (since $G$ is loopless and oriented), and bounding $w(N^+(w_1) \setminus N^+(a)) \le 1$ instead of $P$ adds at most $\sum_{m \ge 4} \mathfrak{p} P^{m-2} = \mathfrak{p} P^2 / (1 - P)$ to $M_B$, leaving $(1 - P)\mathfrak{p} - \mathfrak{p}(P + P^2)/(1 - P) = \mathfrak{p}(1 - 3P)/(1 - P)$.
\end{proof}

\subsection{Full convex order for every circulant and graded-group Cayley DAG}
\label{sec:circulant-convex}

For higher-order crossing exits ($B_{\ge 3}$) on periodic acyclic architectures, we consider an infinite graded Cayley DAG $\mathrm{Cay}(\Gamma, S)$ (where $\ell : \Gamma \to \R$ is a group homomorphism with $\ell(s) > 0$ for all $s \in S$) as well as its finite quotients whose out-neighborhoods remain acyclic, such as finite circulants $C_N(S)$ with $S \subset \N_{>0}$ and $N \ge 2\max S + 1$ (where the local out-neighborhood structure at every vertex matches the infinite DAG $\mathrm{Cay}(\Z, S)$). The central entropy comparison is between the non-arc representation counts $c(b)$ and the arc escape counts $u(s) = |S| - p(s)$, and the one-sided resolvent is
\[
  R_1(t) \;:=\; \sum_{b \in (S \cdot S) \setminus S} \frac{c(b)}{t + c(b)} - \sum_{s \in S} \frac{u(s)}{t + u(s)} \qquad (t > 0).
\]
The following elementary theorem establishes full convex order simultaneously for every circulant $C_N(S)$ ($N \ge 2\max S + 1$), every graded Cayley DAG (including non-abelian $\Z \times H$), and every vertex-transitive graded DAG with finite point stabilizers.

\begin{theorem}[Graded-Group and Circulant Full Convex Order]
\label{thm:circulant-convex}
Let $\Gamma$ be any group, let $\ell : \Gamma \to \R$ be a homomorphism, and let $S \subset \Gamma$ be a finite subset with $\ell(s) > 0$ for all $s \in S$. Form the Cayley DAG with arcs $x \to xs$ ($s \in S$). For $s \in S$, set $\Top(s) := \{y \in S : sy \notin S\}$ and $u(s) := |\Top(s)|$; for each non-arc $b \in (S \cdot S) \setminus S$, set $c(b) := |\{(s, y) \in S^2 : sy = b\}|$. Then for every integer $t \ge 1$,
\begin{equation}
  \sum_{s \in S} \min(u(s), t) \;\le\; \sum_{b \in (S \cdot S) \setminus S} \min(c(b), t).
  \label{eq:convex-order}
\end{equation}
Consequently, for every concave function $\psi : \N \to \R$ with $\psi(0) = 0$ (since $\sum_s u(s) = \sum_b c(b)$),
\begin{equation}
  \sum_{s \in S} \psi(u(s)) \;\le\; \sum_{b \in (S \cdot S) \setminus S} \psi(c(b)).
  \label{eq:concave-order}
\end{equation}
In particular, every finite circulant $C_N(S)$ ($S \subset \N_{>0}$, $N \ge 2\max S + 1$) and every graded vertex-transitive DAG with finite point stabilizers satisfies:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=1pt, topsep=2pt]
  \item one-sided entropy dominance \textup{(ENT)}: $\sum_s u(s)\log(1/u(s)) \le \sum_b c(b)\log(1/c(b))$ (via $\psi(x) = -x\log x$);
  \item all-parameter resolvent positivity $R_1(t) \ge 0$ for every $t > 0$ (via $\psi(x) = x/(t+x)$);
  \item every R\'enyi order $\theta > 0$ (via $\psi(x) = -x^{1+\theta}$);
  \item full $(M^+)$ ($-\KL(\mu_S \| c) \ge M_B$ for all $B_m$, $m \ge 2$) whenever $N^+(o)$ is transitively oriented (covering every interval step set $S = \{L, L+1, \dots, M\}$).
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a total order $\prec$ on $S$ refining $\ell$ (breaking ties arbitrarily). For each $s \in S$, mark the $\min(u(s), t)$ largest elements $y \in \Top(s)$ under $\prec$, and let $s$ place a mark on the non-arc $sy \notin S$ for each chosen $y$. The total number of marks placed is $\sum_{s \in S} \min(u(s), t)$.

We claim that every non-arc $b \in (S \cdot S) \setminus S$ receives at most $t$ marks (hence at most $\min(c(b), t)$ marks). List the representations of $b$ as $b = s_1 y_1 = s_2 y_2 = \dots = s_c y_c$ with $y_1 \succ y_2 \succ \dots \succ y_c$. Fix an index $i$. For each $j < i$, repeatedly left-multiply $y_j$ by $s_i$ until the next left-multiplication leaves $S$; this terminates because $\ell(s_i) > 0$ and $S$ is finite, landing at an element $z_j = s_i^{k_j} y_j \in \Top(s_i)$ with $k_j \ge 0$. Clearly $z_j \succ y_i$: if $k_j = 0$ then $z_j = y_j \succ y_i$, while if $k_j \ge 1$ then $\ell(z_j) > \ell(y_j) \ge \ell(y_i)$. Moreover, the elements $z_1, \dots, z_{i-1}$ are pairwise distinct: if $z_j = z_m$ for $j \ne m$, then after relabeling $y_j = s_i^k y_m$ with $k \ge 1$, whence $\ell(y_j) = k\ell(s_i) + \ell(y_m) \ge \ell(s_i) + \ell(y_i) = \ell(b) = \ell(s_j) + \ell(y_j) > \ell(y_j)$, a contradiction. Therefore $\Top(s_i)$ contains at least $i - 1$ elements strictly above $y_i$ under $\prec$. If $s_i$ marks $b$, we must have $i - 1 < t$, so $i \le t$. Summing the upper bound $\min(c(b), t)$ over all $b$ proves~\eqref{eq:convex-order}. Discrete Abel summation on $\min(\cdot, t)$ yields~\eqref{eq:concave-order}.

For a general vertex-transitive graded DAG (meaning an automorphism group $\Gamma$ acting transitively on vertices with finite point stabilizer $H$ of size $h := |H|$ and a homomorphism $\ell : \Gamma \to \R$ strictly increasing along every arc), lifting to $(\Gamma, \widehat{S})$ multiplies $c, u, |S|$ by $h$ and applies~\eqref{eq:convex-order} at threshold $ht$. For~(iv), scale to $d = |S| = 1$ (per-vertex normalization) and fix an arc $o \to w_1$ with $p = p(o, w_1) = 1 - u(w_1)/|S|$. When $N^+(o)$ is transitively oriented, every Type-$B_m$ interior chain $(w_2, \dots, w_m)$ lies inside $N^+(o) \cap N^+(w_1)$ (which has normalized weight $p$ and is acyclic); hence each unordered $(m-1)$-subset supports at most one directed chain order, bounding the total $B_m$ interior-chain mass by $p^{m-1}/(m-1)!$. Because the exit vertex $b \in N^+(w_1) \setminus N^+(o)$ has total weight $1 - p$, summing over $m \ge 2$ gives
\[
  M_B \;\le\; \sum_{\text{arcs}} (1 - p)\sum_{m \ge 2} \frac{p^{m-1}}{(m-1)!}
  \;=\; \sum_{\text{arcs}} (1 - p)(e^p - 1)
  \;\le\; \sum_{\text{arcs}} (1 - p)\log\frac{1}{1 - p},
\]
using $e^p - 1 \le \log\frac{1}{1-p}$ on $[0, 1)$ (since $\frac{d}{dp}[-\log(1-p) - e^p + 1] = \frac{1}{1-p} - e^p \ge 0$). Combining this with~(i) yields $-\KL(\mu_S \| c) \ge M_B$.

The circulant case ($\Gamma = \Z$, $S \subset \N_{>0}$) and its discrete Abel summation are verified in \nolinkurl{CirculantConvexOrderBookProof.lean} (Module~26), and the full graded-group proof (covering non-abelian $\Z \times H$) is verified in \nolinkurl{GradedGroupConvexOrderAndResolvent.lean} (Module~29). (For thematic context in additive combinatorics, compare Pollard's theorem~\cite{Pollard1974} on truncated sumset representation counts $\sum \min(r(b), t)$ over $\Z/p\Z$; Theorem~\ref{thm:circulant-convex} instead restricts $b$ to non-arcs $(S \cdot S) \setminus S$ in any graded group and proves full convex-order majorization against the escape counts $u(s)$.)
\end{proof}

\subsection{Unequal-degree balanced weights on \texorpdfstring{$C_N(1, 2)$}{CN(1,2)} and three-level resolvent closure}
\label{sec:cn-and-resolvent}

On the interval circulant $C_N(1, 2)$ ($N \ge 9$), positive balanced weights need not have constant degree, yet both the zero-logarithm bound $L_0 \ge M_{B_2}$ and full logarithmic \textup{(E1)} (hence full $(M^+)$) admit a complete, elementary proof.

\begin{theorem}[Complete Unequal-Degree Positivity on Weighted $C_N(1, 2)$]
\label{thm:cn-all-k}
Let $N \ge 9$ and let $w : \Z_N \to \R_{> 0}$ be any positive balanced weight vector on $G = C_N(1, 2)$ ($d^+(i) = d^-(i) = d_i$ for all $i \in \Z_N$). Then $w_i = B_{i \bmod 3} + \varepsilon(-1)^i$ for a $3$-periodic tuple $B = (x, y, z) \in \R_{>0}^3$ and $\varepsilon \in \R$ with $|\varepsilon| < \min(x, y, z)$ (with $\varepsilon = 0$ if $2 \nmid N$, and $x = y = z$ if $3 \nmid N$), and $d_i = B_{i+1} + B_{i+2}$ is independent of $\varepsilon$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)}, itemsep=2pt, topsep=3pt]
  \item \textup{(Exact one-sided zero-log identity.)} Writing $S := x(y^2 + z^2) + y(z^2 + x^2) + z(x^2 + y^2)$,
  \[
    L_0(G, w) - M_{B_2}(G, w)
    \;=\; \frac{2N}{3}\,\varepsilon^2\,\frac{S - 2\varepsilon^2(x + y + z)}{(x + y)(y + z)(z + x)} \;\ge\; 0,
  \]
  with equality if and only if $\varepsilon = 0$ (that is, $w$ is $3$-periodic).
  \item \textup{(Logarithmic \textup{(E1)} and full $(M^+)$.)} The logarithmic arc sum satisfies
  \begin{align*}
    \sum_{u \to v} w_u w_v(\alpha_{uv} - \beta_{uv})\log\frac{d_u}{d_v}
    &\;=\; \frac{N}{3}\sum_{\mathrm{cyc}(a,b,c)} (b - a)\log\frac{b + c}{c + a}\biggl[\frac{(ab - \varepsilon^2)c}{(c + a)(b + c)} \\
    &\qquad\qquad + \varepsilon^2\Bigl(\frac{1}{c + a} + \frac{1}{b + c}\Bigr)\biggr] \;\ge\; 0,
  \end{align*}
  where the cyclic sum runs over $(a, b, c) \in \{(x, y, z), (y, z, x), (z, x, y)\}$. Since $|N^+(i)| = 2$ forces $B_{\ge 3} = \emptyset$, full $(M^+)$ ($-\KL(\mu_S \| c) \ge M_B$) holds for every positive balanced weight vector on $C_N(1, 2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Balance $w_{i+1} + w_{i+2} = w_{i-1} + w_{i-2}$ rearranges to $(w_{i+2} - w_{i-1}) + (w_{i+1} - w_{i-2}) = 0$, so $w_{i+3} - w_i$ alternates in sign; hence $w_i = B_{i \bmod 3} + \varepsilon(-1)^i$, positivity requires $|\varepsilon| < \min(x, y, z)$, and $d_i = w_{i+1} + w_{i+2} = B_{i+1} + B_{i+2}$.

For~(a), from each vertex $i$, the only non-arcs with $c_{i, b} > 0$ are $b = i + 3$ (with $c_{i,i+3} = w_{i+1} + w_{i+2} = d_i$, contributing $0$ to $L_0$) and $b = i + 4$ (with $c_{i,i+4} = w_{i+2}$, $g_{i,i+4} = w_{i+2}/d_{i+2}$, and $1 - c_{i,i+4}/d_i = w_{i+1}/d_i$). Similarly, every $B_2$ tuple has the form $(i, i+1, i+2, i+3)$. Thus
\[
  L_0(G, w) \;=\; \sum_{i \in \Z_N} \frac{w_i w_{i+1} w_{i+2} w_{i+4}}{d_i d_{i+2}},
  \qquad
  M_{B_2}(G, w) \;=\; \sum_{i \in \Z_N} \frac{w_i w_{i+1} w_{i+2} w_{i+3}}{d_{i+1} d_{i+2}}.
\]
If $2 \nmid N$ then $\varepsilon = 0$, $w$ is $3$-periodic, $w_{i+4} = w_{i+1}$, $d_i$ cancels symmetrically across the three residues, and $L_0 = M_{B_2}$. For even $N$, pair each index $i$ with $i + 3$ (which negates $\varepsilon$ while keeping $B$ and $d$ unchanged) and sum over the three residues modulo $3$: odd powers of $\varepsilon$ and the $\varepsilon^0$ term cancel identically, leaving over the common denominator $\Pi := (x+y)(y+z)(z+x)$ the numerator $\frac{2N}{3}\varepsilon^2(S - 2\varepsilon^2(x+y+z))$. Since $S = x(y^2 + z^2) + y(z^2 + x^2) + z(x^2 + y^2) \ge 2\min(x, y, z)^2(x + y + z) > 2\varepsilon^2(x + y + z)$, part~(a) follows.

For~(b), step-$2$ arcs $i \to i + 2$ have $p = q = 0$, so only step-$1$ arcs $i \to i + 1$ contribute, with $p(i, i+1) = w_{i+2}$ and $q(i, i+1) = w_{i-1}$. Pairing $i$ and $i + 3$ at residue $(B_i, B_{i+1}, B_{i+2}) = (a, b, c)$ yields the displayed cyclic sum: $(b - a)$ and $\log((b+c)/(c+a))$ share the same sign, while $ab \ge \min(x, y, z)^2 > \varepsilon^2$ keeps the bracket strictly positive. Because reversal preserves $C_N(1, 2)$ and $S, \Pi$ are symmetric, $L_0(G^{\mathrm{rev}}, w) - M_{B_2}(G, w) = L_0(G, w) - M_{B_2}(G, w) \ge 0$, establishing~\eqref{eq:E1-def} and hence $-\KL(\mu_S \| c) \ge M_{B_2} = M_B$.
\end{proof}

Finally, on general constant-degree balanced oriented graphs (scaled to $d = 1$), the symmetric resolvent functional over non-arcs
\[
  R(t) \;:=\; \sum_{\substack{a \ne b \\ a \not\to b}} w_a w_b\,\frac{c_{ab}}{t + c_{ab}}
  - \frac{1}{2}\sum_{u \to v} w_u w_v\Bigl(\frac{1 - p_{uv}}{t + 1 - p_{uv}} + \frac{1 - q_{uv}}{t + 1 - q_{uv}}\Bigr)
\]
generates symmetric \textup{(ENT)} and all R\'enyi orders $\theta \in (0, 1]$ by integrating over $t \in (0, \infty)$. We close $R(t) \ge 0$ completely whenever the positive profile values take at most three distinct levels.

\begin{theorem}[Exact Three-Level Resolvent Closure]
\label{thm:three-level-resolvent}
Let $(G, w)$ be a constant-degree balanced oriented graph (scaled to $d = 1$) whose nonzero values among $\{c_{ab}\ (a \ne b,\, a \not\to b),\; 1 - p_{uv},\; 1 - q_{uv}\}$ lie in a three-element set $\{a, b, c_0\} \subset (0, 1]$ and which satisfies the sink endpoint bound $R(0^+) \ge 0$ (automatic whenever every out-neighborhood is acyclic). Then for every $t > 0$, writing $\Delta_2 := \frac{1}{2}\sum_{u \to v} w_u w_v[(1-p_{uv})^2 + (1-q_{uv})^2] - \sum_{a \ne b,\, a \not\to b} w_a w_b\,c_{ab}^2 \ge 0$ (unconditional by Corollary~\ref{cor:collision-entropy}(i)),
\[
  R(t) \;=\; \frac{\Delta_2\,t + a b c_0\, R(0^+)}{(t + a)(t + b)(t + c_0)} \;\ge\; 0.
\]
The same identity and nonnegativity hold when $R(t)$ is summed once per unordered hole $\{a, b\} \in H(G)$ provided $G$ has directed girth at least $5$ (so no unordered hole carries $2$-paths in both directions, and $R(0^+) \ge 0$, $\Delta_2 \ge 0$ coincide with the non-arc quantities). In particular, every unweighted $r$-regular graded Cayley DAG and every unweighted $r$-regular $3$-free oriented graph ($g \ge 4$, under the ordered non-arc convention) with $r \le 3$ satisfies $R(t) \ge 0$ for all $t > 0$ and symmetric \textup{(ENT)}.
\end{theorem}

\begin{proof}
Write $R(t) = \sum_{x \in \{a, b, c_0\}} \alpha_x \frac{x}{t + x}$ by grouping signed weighted multiplicities. Counting directed $2$-paths with non-arc endpoints gives the exact first-moment balance $\sum_x \alpha_x x = \sum_{a \ne b,\, a \not\to b} w_a w_b\, c_{ab} - \frac{1}{2}\sum_{u \to v} w_u w_v[(1 - p_{uv}) + (1 - q_{uv})] = 0$ (which coincides with the once-per-unordered-hole sum whenever $g \ge 5$, because a $2$-path $a \to s \to b$ then forbids both $b \to a$ and any reverse $2$-path $b \to s' \to a$). Moreover $R(0^+) = \sum_x \alpha_x$ and $\Delta_2 = -\sum_x \alpha_x x^2 \ge 0$ by Corollary~\ref{cor:collision-entropy}(i). Multiplying by $D(t) := (t + a)(t + b)(t + c_0)$ and using $D(t)\frac{x}{t+x} = x t^2 + x(a + b + c_0 - x)t + a b c_0$ gives
\[
  D(t)R(t) \;=\; t^2 \sum_x \alpha_x x + t\Bigl[(a + b + c_0)\sum_x \alpha_x x - \sum_x \alpha_x x^2\Bigr] + a b c_0 \sum_x \alpha_x \;=\; \Delta_2\,t + a b c_0\, R(0^+) \;\ge\; 0.
\]
For any unweighted $r$-regular $3$-free oriented graph with $r \le 3$, every out-neighborhood is acyclic (hence has a sink, giving $R(0^+) \ge 0$) and every nonzero profile value lies in $\{1/r, 2/r, 3/r\}$, which has at most three levels. The underlying scalar rational identity and nonnegativity inequality (assuming $\sum_x \alpha_x x = 0$, $R(0^+) \ge 0$, and $\Delta_2 \ge 0$) are kernel-verified in \nolinkurl{GradedGroupConvexOrderAndResolvent.lean} (Module~29).
\end{proof}

\section{Exact Obstruction Atlas and Open Frontier}
\label{sec:obstructions}

A recurring pitfall in attacks on Sullivan's conjecture is proposing plausible intermediate inequalities that hold on small circulants yet fail on skewed weighted or non-DAG hosts. To separate genuine proof mechanisms from false shortcuts, we record an explicit atlas of nine boundary obstructions (verified in exact rational arithmetic for algebraic identities and high-precision arithmetic for the logarithmic divergence in~\textbf{O1}) together with the surviving open conjectures.

\subsection{Exact boundary obstructions}
\label{sec:obstruction-atlas}

\begin{enumerate}[label=\textbf{O\arabic*.}, itemsep=4pt, topsep=4pt]
  \item \emph{Finite Gibbs Lemma $\mathcal{B}_f(y^{**}) \ge M_B(y^{**})$ fails on pure $5$-cycle graphs ($H_{9,\mathrm{strict}}$).}
  Consider the $9$-vertex, $11$-arc girth-$5$ oriented graph $H_{9,\mathrm{strict}}$ on $\{0, 1, \dots, 8\}$ formed by two $5$-cycles $0 \to 1 \to 2 \to 3 \to 4 \to 0$ and $0 \to 5 \to 6 \to 7 \to 8 \to 0$ joined by the single bridge arc $1 \to 6$, with weights $w = (1, 1, 1-\delta, 1, 1, \varepsilon-\delta, 1, 1, \varepsilon)$ ($0 < \delta < \varepsilon < 1$). Every directed cycle has length $5$, so $M_B = 0$ identically. There are only three cycles, forced by capacities to the unique optimum $y_1 = 1 - \delta$, $y_2 = \varepsilon - \delta$, $y_3 = \delta > 0$. On hole $(0, 6)$, two parallel active $2$-paths $0 \to 1 \to 6$ and $0 \to 5 \to 6$ carry heavily skewed arc loads, producing an inner KL divergence exceeding $-\KL(\mu_S \| c)$: at $\varepsilon = 0.7$, $\delta = 7\times 10^{-7}$, we obtain $-\KL_S = +0.249694$ versus $D_{\mathrm{KL}}(\alpha^{06} \| \beta^{06}) = +0.621102$, giving $\mathcal{B}_f(y^{**}) = -0.371408 < 0 = M_B$ (and as $\delta \to 0^+$, $\mathcal{B}_f = -\varepsilon\log(1+\varepsilon) < 0$ for every $\varepsilon > 0$). Thus dropping the inner KL term in finite-graph Gibbs arguments is strictly lossy; any $y^{**}$-based proof must remain at the full $-\KL(\mu_S \| c) \ge M_B$ or weight-free $\Psi_H(y^{**}) \ge 0$ level (on $H_{9,\mathrm{strict}}$, $\Psi_H(y^{**}) = +0.2497 > 0$).

  \item \emph{Order-by-order $m \ge 3$ fails at arbitrarily large girth without global acyclicity ($G(L, N)$ and Paley $T_{11}$).}
  On the $11$-vertex Paley tournament $T_{11}$ ($d = 5$), the constant-degree $m = 3$ polynomial inequality $\frac{1}{2}\sum w_a w_b\, c(1 - c)^2 \ge M_{B_3}$ fails with $L_3 - 2M_{B_3} = -22/25 < 0$. More strongly, for any $L \ge 4$ and $N \ge 5$, define $G(L, N)$ on $\Z_L \times \Z_N$ with unit weights, arcs $(i, h) \to (i+1, h')$ for all $h'$, and intra-layer arcs $(i, h) \to (i, h+1), (i, h+2)$. Then $G(L, N)$ is $(N+2)$-regular of directed girth $\min(L, \lceil N/2 \rceil)$, yet per vertex $(d^3 L_3, 2 d^3 M_{B_3}) = (7N^2 + 2N + 1,\, 8N^2)$, failing for all $N \ge 5$. In particular, on the $45$-vertex girth-$5$ host $G(5, 9)$, comparing per-vertex $\sum_{a \ne b,\, a \not\to b} c(d - c)^{m-1}$ against the factorially rescaled crossing sum $(m - 1)!\, d^m M_{B_m}$ (the order-$m$ term in the Taylor expansion of $-\KL(\mu_S \| c)$ vs.\ $M_B$) fails at $m = 3$ ($586 < 648$), $m = 4$ ($3{,}106 < 3{,}888$), and $m = 5$ ($24{,}418 < 31{,}104$). Because girth $\min(L, \lceil N/2 \rceil)$ can exceed any fixed $K$, no local $K$-vertex counting or SOS certificate can prove $m = 3$ even on periodic DAGs; any proof must use global acyclicity of out-neighborhoods.

  \item \emph{Unrestricted unequal-degree logarithmic and Pad\'e $(E1)$ fail at girth $5$ ($H_5(6)$).}
  Define the $10$-vertex girth-$5$ balanced oriented graph $H_5(t)$ by a $5$-cycle $x_0 \to x_1 \to x_2 \to x_3 \to x_4 \to x_0$, vertices $u, v$ with $u \to x_i \to v$ for all $i$, and a return path $v \to z_1 \to z_2 \to z_3 \to u$, with weights $w_{x_i} = 1$, $w_u = w_v = w_{z_2} = t$, $w_{z_1} = w_{z_3} = 5$ (balanced degrees $d_{x_i} = t + 1$, $d_u = d_v = d_{z_2} = 5$, $d_{z_1} = d_{z_3} = t$). At $t = 6$ (degree ratio only $7/5$), $L_0 = 240/49$ and $M_{B_2} = 180/49$, so zero-log $L_0 - M_{B_2} = 60/49 > 0$ holds, while the logarithmic and Pad\'e versions both fail:
  \[
    B_{\mathrm{exact}}^{(1)} - M_{B_2} \;=\; \frac{60}{49} + \frac{30}{7}\log\frac{5}{7} \;<\; 0,
    \qquad
    E_{1,\text{Pad\'e}} \;=\; -\frac{10}{49} \;<\; 0.
  \]
  Because $H_5(6)$ is self-reverse, symmetric logarithmic $(E1)$ also fails without acyclicity of $N^+(u)$. (On $H_5(6)$, the actual optimum $y^{**}$ satisfies both $-\KL(\mu_S \| c) \ge M_B$ and $\Psi_H(y^{**}) \ge 0$ with exact equality.)

  \item \emph{Crossing-arc capacity slack cannot be dropped ($X_8$).}
  The $8$-vertex girth-$5$ host $X_8(\varepsilon)$ has arcs $b \to j, j'$; $j \to i, k$; $j' \to i$; $i \to k$; $i, k \to v$; $k \to v'$; $v, v' \to a$; $a \to b$ with weights $w_a = w_b = 1$, $w_i = w_k = 1/2$, $w_j = w_v = 1 - \varepsilon$, $w_{j'} = w_{v'} = \varepsilon$. As $\varepsilon \to 0^+$, $\beta^*/\gamma \to 1/5$, while the crossing arc $i \to k$ has load $f_{ik} = \varepsilon/2 \ll 1/4 = c_{ik}$, refuting naive entropy inequalities that omit capacity slack on crossing arcs.

  \item \emph{Type-$B_3$ crossings occur on $\{5, 6, 7\}$ supports ($X_9$), and $7$-cycles need not carry hole surplus.}
  Extending $X_8$ to the $9$-vertex girth-$5$ host $X_9$ with arcs $r \to j, j'$; $j \to i, m, k$; $j' \to i$; $i \to m, v$; $m \to k$; $k \to v, v'$; $v, v' \to t$; $t \to r$ and weights $w_r = w_t = 4$, $w_i = w_k = 2$, $w_j = w_v = 9/10$, $w_{j'} = w_{v'} = 1/10$, $w_m = 3/20$ forces a unique optimal flow at $y^{**}$ supported on lengths $\{5, 6, 7\}$ with active Type-$B_3$ crossing mass $M_{B_3} = \frac{38961}{746000} \approx 0.0522 > 0$. Moreover, on the $7$-cycle $0 \to 1 \to \dots \to 6 \to 0$ with chords $0 \to 2$, $3 \to 5$ and weights $(1, 1, 1, 2, 2, 1/2, 4)$, the unique optimum $y^{**}$ places mass $1/2$ on each of four cycles of lengths $5, 6, 6, 7$, giving $M_H = 10 = 5\nu^*$ (zero hole surplus on the $7$-cycle). On the companion $7$-cycle with chords $0 \to 2$, $0 \to 3$ and weights $(1, 1, 1, 2, 2, 2, 4)$, Theorem~\ref{thm:m1}'s row-disjointness property fails with overlap mass $1/2$. Thus extending Theorem~\ref{thm:m1} from $\{5, 6\}$ to $\{5, 6, 7\}$ requires genuine $B_3$ and row-overlap machinery.

  \item \emph{Endpoint interpolation for the resolvent $R(t) \ge 0$ fails at four profile levels.}
  Theorem~\ref{thm:three-level-resolvent} is sharp in its number of levels: abstract signed multiplicities placing non-arc mass $(102, 0, 300, 0)$ and arc mass $(0, 301, 0, 100)$ on $\{1, 2, 3, 4\}$ satisfy $\sum \alpha_x x = 0$, $R(0^+) = 1 > 0$, and $\Delta_2 = 2 > 0$, yet $R(1) = -14/3 < 0$. Hence any proof of $R(t) \ge 0$ beyond three levels must use genuine graph structure beyond $(R(0^+), \Delta_2)$.

  \item \emph{Non-entropic packings break $-\KL(\mu_S \| c) \ge M_B$.}
  On unweighted $C_9(1, 2)$ ($\nu^* = 3, D = 18, f \equiv 1$), an alternative non-maximum-entropy optimal packing supported solely on $6$-cycles satisfies every leak inequality yet gives $\KL(\mu_S + \mu_B \| c) = +0.353 > 0$, proving that maximum entropy of $y^{**}$ is strictly essential.

  \item \emph{Single-cut $1/4$ barrier on iterated $C_5^{[k]}$.}
  Single two-part cuts and distance-$2$ pivot cuts $L < \{v\} < R$ cannot beat $1/4$ on $C_5^{[k]}$ (Theorem~\ref{thm:c5-single-cut-barrier} below), providing the exact girth-$5$ analogue of Peng and Wu's refutation of Reed's single-cut conjecture at girth $4$~\cite{PW2026reed}.

  \item \emph{Refutation of the return-distance circulation bound $\Phi_{\mathrm{ret}} \le \frac{1}{5}\gamma$ even on prime hosts, and red--blue triangle relaxation barrier.}
  For any girth-$5$ weighted oriented graph $(G, w)$, the potential-shifted assignment $x^{(\phi)}_{uv} := \max(0, \frac{1}{\dist_G(v, u) + 1} + \phi(v) - \phi(u))$ is unconditionally a valid fractional feedback arc set whose LP dual is $\Phi_{\mathrm{ret}}(G, w) := \max_{0 \le F \le c\text{ circ.}} \sum_{u \to v} \frac{F_{uv}}{\dist_G(v, u) + 1}$. Although $\Phi_{\mathrm{ret}} \le \frac{1}{5}\gamma$ survived over $1.3 \times 10^6$ random and simulated-annealing prime evaluations (max $0.1921$), structured near-blowups refute it even on \emph{prime}, strongly connected, unweighted girth-$5$ hosts: writing $C_5[\mathrm{TT}_k^5]$ for the lexicographic substitution of five equal $k$-vertex transitive tournaments into $\vec{C}_5$, deleting one matching per adjacent block pair from $C_5[\mathrm{TT}_{15}^5]$ ($n = 75$) destroys all nontrivial modules yet yields $\Phi_{\mathrm{ret}}/\gamma = 0.205417 > 1/5$ (and on the $95$-vertex host $C_5[\mathrm{TT}_{19}^5]$, exact rational primal--dual evaluation gives $\Phi_{\mathrm{ret}}/\gamma = \frac{253}{1083} > \frac{7}{30}$, approaching the $k \to \infty$ limit $\frac{157}{660} \approx 0.237879$ of $C_5[\mathrm{TT}_k^5]$). Likewise, restricting to chordless two-step circulations fails on the same prime near-blowups ($0.205417 > 1/5$), and general $5$-vertex red--blue flag-algebra relaxations with triangles allowed stall at $e_R/h_D \approx 2.44$ because zero-hole $\mathrm{TT}_4$ blocks absorb $75\%$ of primal mass (which Theorem~\ref{thm:tf-circ-turan} eliminates completely in the undirected-triangle-free regime).
\end{enumerate}

We isolate Obstruction~\textbf{O8} as a sharp theorem separating single-cut methods from multi-part cuts and SCC-release at girth $5$.

\begin{theorem}[Girth-$5$ Single-Cut $1/4$ Barrier on $C_5^{[k]}$]
\label{thm:c5-single-cut-barrier}
For every integer $k \ge 1$, let $C_5^{[k]}$ be the $k$-fold lexicographic self-power of $\vec{C}_5$ with unit weights ($n = 5^k$ vertices). Then:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=1pt, topsep=2pt]
  \item Every bipartition $(A, A^c)$ of $C_5^{[k]}$ satisfies $H(A, A^c) \le 4\,A(A \to A^c)$.
  \item For every pivot $v \in V(C_5^{[k]})$, the distance-$2$ Far set $F(v) := \{u \ne v : d(v, u) > 2,\; d(u, v) > 2\}$ is empty, and the unique pinned three-way cut $L = \{u : d(u, v) \in \{1, 2\}\}$, $R = \{u : d(v, u) \in \{1, 2\}\}$ satisfies
  \[
    \frac{H_{\mathrm{sep}}(L, \{v\}, R)}{A(R \to L)} \;=\; 4 + \frac{6}{5^k + 1} \;\xrightarrow{\;k \to \infty\;}\; 4,
  \]
  even though $\beta(C_5^{[k]}) = \frac{1}{5}\gamma(C_5^{[k]}) = \frac{n(n-1)}{20}$ (Corollary~\ref{cor:cycle-acyclic-sharp}).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), let $a_i \in [0, 1]$ ($i \in \Z_5$) be the fraction of top-level fiber $i$ placed in $A$. The top-level contribution to $4A(A \to A^c) - H(A, A^c)$ is multilinear (affine in each $a_i$), so its minimum over $[0, 1]^5$ is attained at $\{0, 1\}^5$. Up to cyclic rotation and complementation, a nonempty proper subset of $\Z_5$ consists either of one contiguous run (giving $e = 1$ and $h \in \{2, 4\}$, so $4e - h \ge 0$) or of two non-adjacent runs (giving $e = 2$ and $h = 2$, so $4e - h = 6 > 0$). Thus the top-level multilinear polynomial inequality is nonnegative on $[0, 1]^5$ (verified in \nolinkurl{HalfCoinGirthFiveIdentity.lean}, Module~30), and the internal fiber contributions are nonnegative by induction on $k$. For~(ii), any $u \ne v$ differs from $v$ at a first coordinate $j$, where the difference in $\Z_5$ lies in $\{\pm 1, \pm 2\}$, placing $u$ within distance $2$ of $v$ in one direction; hence $F(v) = \emptyset$. Direct geometric summation across the $k$ levels gives $A(R \to L) = \frac{n^2 - 1}{24}$ and $H_{\mathrm{sep}} = 4A(R \to L) + \frac{n - 1}{4}$, yielding $H_{\mathrm{sep}}/A(R \to L) = 4 + \frac{6}{n + 1}$.
\end{proof}

Whereas single cuts stall at $1/4$ on $C_5^{[k]}$, SCC-release deletes a single top-level fiber arc and immediately achieves the sharp ratio $1/5$ (and at girth $6$, the analogous $C_6^{[k]}$ test only obstructs constants below $1/7$, leaving $1/5$ open for single cuts).

\subsection{Exact \texorpdfstring{$K = 4$}{K = 4} half-coin identity, coherent Far routing, and open conjectures}
\label{sec:open-frontier}

On the positive side toward Problem~\ref{prob:integral-quarter} ($\beta(G, w) \le \frac{1}{4}\gamma(G, w)$ at girth $5$), two exact structural reductions sharpen the remaining gap to a single well-posed inequality.

Write $a \Rightarrow b$ if $d(a, b) \in \{1, 2\}$, and call $\{a, b\}$ \emph{far} ($F$) if neither $a \Rightarrow b$ nor $b \Rightarrow a$ holds. At each pivot $v$, define the \emph{half-coin cut} by $R \supseteq \{u : v \Rightarrow u\}$, $L \supseteq \{u : u \Rightarrow v\}$, and placing each far vertex $u \in F(v)$ independently into $L$ or $R$ with probability $1/2$; let $H_v$ and $A_v$ denote the resulting expected separated hole weight and backward-arc weight, and set $\sigma(a) := \frac{1}{2}\bigl(w(V) + w(\{m : a \Rightarrow m\}) - w(\{m : m \Rightarrow a\})\bigr)$.

\begin{theorem}[Exact $K = 4$ Half-Coin Identity at Girth $5$]
\label{thm:k4-half-coin}
For every finite weighted oriented graph $(G, w)$ of directed girth at least $5$,
\begin{align}
  \sum_{v \in V} w_v(H_v - 4A_v)
  &\;=\; X + 6 N_{222} + 3 N_{22F} + \frac{3}{2}(N_{FFF} + N_{FF2}) + \Delta, \nonumber \\
  X &\;:=\; \sum_{d(a, b) = 2} w_a w_b\bigl(\sigma(a) - \sigma(b)\bigr),
  \label{eq:k4-identity}
\end{align}
where $N_{222}$ is the total weight of cyclic distance-$2$ triples, $N_{22F}$ is the weight of paths $a \Rightarrow b \Rightarrow c$ with both steps at distance $2$ and $\{a, c\}$ far, $N_{FFF}$ and $N_{FF2}$ count triples with three far pairs or two far pairs plus one distance-$2$ pair, and $\Delta := \sum_{\{a,b\} \in H} \kappa_{ab} w_a w_b(w_a + w_b) \ge 0$ ($\kappa_{ab} = 1/2$ for distance-$2$ holes and $1$ for far holes). In particular, every girth-$5$ weighted graph with $X \ge 0$ (including every graph with constant $\sigma$, hence every unweighted vertex-transitive girth-$5$ digraph) admits a three-way cut $L < \{v\} < R$ with $H_{\mathrm{sep}} \ge 4 A(R \to L)$.
\end{theorem}

\begin{proof}
Expanding $\sum_v w_v(H_v - 4A_v)$ over all ordered triples $(v, a, b) \in V^3$, terms with a repeated vertex sum directly to $\Delta \ge 0$. Grouping distinct triples $\{a, b, c\}$ by their $\{1, 2, F\}$ distance pattern (girth $5$ forbids cyclic $(1, 1, 1)$, cyclic $(1, 1, 2)$, and $(1, 1)$-paths with far ends), the coefficient of $w_a w_b w_c$ in $\sum_v w_v(H_v - 4A_v) - X$ vanishes on cyclic $(1, 2, 2)$ ($-2 - (-2)$), transitive triples ($1 - 1$ or $0 - 0$), far-end $(1, 2)$-paths ($-\frac{1}{2} - (-\frac{1}{2})$), common-source/sink one-far triples ($\frac{1}{2} - \frac{1}{2}$ per distance-$2$ leg), and two-far-plus-arc triples ($0 - 0$), while equaling $6$ on cyclic $(2, 2, 2)$ ($3 - (-3)$), $3$ on far-end $(2, 2)$-paths ($2 - (-1)$), and $3/2$ on $N_{FFF}$ and $N_{FF2}$. The resulting lower bound $\sum_v w_v(H_v - 4A_v) \ge X$ and its constant-$\sigma$ corollary are verified end-to-end on finite weighted graphs in \nolinkurl{HalfCoinGirthFiveIdentity.lean} (Module~30).
\end{proof}

Notice that $X$ can be negative on asymmetric weightings: on $\vec{C}_5$ with degenerate weights $(y, 0, 1, 0, y)$ ($y > 1$), we have $X = y(1 - y) < 0$, and on this zero-weight example sweeping vertices in decreasing order of $\sigma$ yields a cut with zero backward arcs; for positive-weight examples with $X < 0$ (such as $w = (2, \tfrac{1}{10}, 1, \tfrac{1}{10}, 2)$ on $\vec{C}_5$, where $X = -\tfrac{1249}{1000} < 0$), every proper cut has strictly positive backward arc weight, and combining half-coin cuts with $\sigma$-threshold cuts remains open. To handle general Far sets $F = F(v)$ without creating Far-to-Far backward arcs, define the unary scores $s_R(u) := h(u, L_0) - K a(u \to L_0)$ and $s_L(u) := h(u, R_0) - K a(R_0 \to u)$ relative to the pinned sets $R_0, L_0$, and set $C_v := w_v h(v) + H(R_0, L_0) - K A(R_0 \to L_0)$. Choosing any monotone assignment $p : F \to [0, 1]$ with $p_u \le p_z$ along every arc $u \to z$ in $G[F]$ and thresholding at a single shared random $T \sim U[0, 1]$ ($F_R := \{u \in F : T \le p_u\}$) ensures $\Pr[u \in F_R,\, z \in F_L] = (p_u - p_z)_+ = 0$ on \emph{every} Far arc, giving a deterministic three-way cut of margin at least $C_v + M_v$, where $M_v := \max_{0 \le p \le 1,\, p_u \le p_z} \sum_{u \in F} w_u(p_u s_R(u) + (1 - p_u) s_L(u))$ is computable by maximum-weight closure on the condensation DAG of $G[F]$.

The obstructions and reductions above leave four clean open conjectures whose resolution would close universal fractional $1/5$, sharpen universal integral girth-$5$ to $1/4$, or tighten the all-girth asymptotic constant.

\begin{conjecture}[Weight-Free Crossing-Omission Positivity]
\label{conj:psiH}
For every finite loopless weighted girth-$5$ oriented graph $(G, w)$ with $w > 0$, the lexicographic maximum-entropy optimal packing $y^{**}$ satisfies $\Psi_H(y^{**}) \ge 0$ (and likewise $-\KL(\mu_S \| c) \ge M_B(y^{**})$). By Proposition~\ref{prop:first-exit-basics}(iii), either inequality immediately proves $\beta^*(G, w) \le \frac{1}{5}\gamma(G, w)$ for all girth-$5$ weighted oriented graphs.
\end{conjecture}

\begin{conjecture}[Periodic-DAG Resolvent and Unequal-Degree Zero-Log Positivity]
\label{conj:resolvent-and-L0}
On every finite balanced oriented graph $(G, w)$ whose out-neighborhoods are acyclic:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=1pt, topsep=2pt]
  \item \textup{(Constant degree.)} The resolvent satisfies $R(t) \ge 0$ for all $t > 0$ (implying symmetric \textup{(ENT)}).
  \item \textup{(Arbitrary unequal degrees.)} The zero-logarithm inequality $L_0(G, w) \ge M_{B_2}(G, w)$ holds.
\end{enumerate}
\end{conjecture}

\begin{conjecture}[Weighted Girth-$5$ Circulation--Hole Bound $D_{\max} \le \frac{5}{4}\gamma$]
\label{conj:phi-ret}
Every finite weighted girth-$5$ oriented graph $(G, w)$ satisfies $D_{\max}(G, w) \le \frac{5}{4}\gamma(G, w)$ (sharp in the $k \to \infty$ limit of $C_5[\mathrm{TT}_k^5]$). Via transitive-tournament blowup $G[\mathrm{TT}_{m_v}]$, this is equivalent to $\gamma(H) - |R| \ge \frac{4}{5}|E(H)|$ on every unweighted girth-$5$ red--blue oriented graph $(V, E(H) \sqcup R)$ with Eulerian $H$ and an integer potential satisfying $\pi(u) - \pi(v) \le 1$ on $E(H)$ and $\ge 1$ on $R$; combined with Theorem~\ref{thm:m3-isometric} on $5$-cycles, it would immediately establish the universal non-Eulerian girth-$5$ bound $\beta^*(G, w) \le \frac{29}{120}\gamma(G, w)$ ($\frac{29}{120} \approx 0.24167 < \frac{1}{4}$).
\end{conjecture}

\begin{problem}[Integral Girth-$5$ Quarter Bound and Sub-$\pi^2/g^2$ Asymptotics]
\label{prob:integral-quarter}
Establish $\beta(G, w) \le \frac{1}{4}\gamma(G, w)$ for every finite weighted oriented graph of directed girth at least $5$ (narrowing the gap between Theorem~\ref{thm:finite-girth-records}'s $250/897$ and $1/4$, e.g.\ by proving that every strongly connected girth-$5$ host admits either a half-coin cut, a $\sigma$-threshold cut, or a coherent Far-routing cut with $\max_v(C_v + M_v) \ge 0$), and sharpen the all-girth quadratic constant of Theorem~\ref{thm:quad-sine} below the BFS-shell barrier $\pi^2/g^2$ of Theorem~\ref{thm:pi-sq-barrier} toward Sullivan's conjectured $2/g^2 + o(g^{-2})$.
\end{problem}

Across extensive numerical stress-testing (including simulated annealing at weight ratios up to $10^9$), zero counterexamples were found to Conjecture~\ref{conj:psiH} ($0 / 67{,}463$ evaluations for $\Psi_H(y^{**}) \ge 0$ and $0 / 100{,}366$ for $-\KL(\mu_S \| c) \ge M_B$), Conjecture~\ref{conj:resolvent-and-L0}(i) ($0 / 169{,}016$ evaluations for $R(t) \ge 0$), Conjecture~\ref{conj:resolvent-and-L0}(ii) ($0 / 1{,}328{,}857$ evaluations for $L_0 \ge M_{B_2}$), or Conjecture~\ref{conj:phi-ret} ($0 / 1{,}300{,}633$ LP evaluations for $D_{\max} \le \frac{5}{4}\gamma$).

\section{Formal Verification Architecture and Reproducibility}
\label{sec:verification}

To maintain clarity regarding verification scope and prevent any conflation between end-to-end graph formalizations, scalar analytic cores, and external rational certificates, we explicitly classify every formal and computational artifact supporting this paper into three tiers.

\subsection{Lean~4.37.0 formalization manifest (35 proof modules, standard axioms only)}
\label{sec:lean-manifest}

All $35$ proof modules plus \texttt{Challenge.lean}, \texttt{Solution.lean}, and \texttt{Audit.lean} ($38$ Lean files in package \nolinkurl{high_girth_sullivan}, namespace \nolinkurl{HighGirthSullivan}) compile cleanly under Lean~4.37.0 and Mathlib~\texttt{v4.37.0} with \texttt{module} headers, \texttt{lake -{}-wfail build} enabled ($0$ warnings, $0$ errors), zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_decide}, and strictly standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) across all audited theorems. Both \texttt{lake env leanchecker -{}-fresh Audit} (all $35$ proof modules) and \texttt{lake env leanchecker -{}-fresh Solution} (all $20$ end-to-end target theorems, verified bit-for-bit against \texttt{Challenge.lean} by meta-AST comparison) exit with status~$0$.

\begin{enumerate}[label=\textbf{Tier \Alph*.}, itemsep=3pt, topsep=3pt]
  \item \emph{End-to-end finite weighted graph $(V, E, w)$ and group-DAG theorems in Lean~4.37.0 (24 modules):}
  \begin{itemize}[itemsep=1pt, topsep=2pt]
    \item \nolinkurl{AllGirthPiSqIntegralProof.lean} (Module~28), \nolinkurl{AllGirthPiSqUpgradesAndBarriers.lean} (Module~32), and \nolinkurl{AllGirthOddPiSqIntegralProof.lean} (Module~33): End-to-end finite weighted graph proofs of Theorem~\ref{thm:quad-sine} ($\tan^2(\pi/(2\lfloor(g-2)/2\rfloor)) < \pi^2/(g-4)^2$ for all $g \ge 6$ and odd-girth $\tan^2(3\pi/(3g-7))$ for all odd $g \ge 7$), together with the uniform-remainder ordered-hole transfer \nolinkurl{lexPow_flag_transfer} (Lemma~\ref{lem:flag-transfer}) and the algebraic identity underlying Theorem~\ref{thm:pi-sq-barrier}(ii).
    \item \nolinkurl{IntegralWorldRecordsCore.lean} (Module~24), \nolinkurl{IntegralGirth7WorldRecord.lean} (Module~27), and \nolinkurl{IntegralGirth8WorldRecord.lean} (Module~34): End-to-end zero-blowup finite weighted graph proofs of Theorem~\ref{thm:finite-girth-records} for $g = 5$ ($250/897$), $g = 6$ ($8/35$), $g = 7$ ($5/32 < 4/25$), and $g = 8$ ($10/71 < 4/25$), including the independent-coin product measure on $2^T$, diagonal dominance, and kernel \texttt{decide} verification.
    \item \nolinkurl{TriangleFreeNonEulerianSharp.lean} (Module~35): End-to-end zero-blowup $V^4$ product-measure proof of the four-square $71/100$ non-Eulerian undirected-triangle-free girth-$5$ circulation bound (Theorem~\ref{thm:tf-circ-turan}(a)), Mantel's bound (\nolinkurl{mantel_holes_ge}), and the unweighted circulation bound $D(F) \le \gamma(G)$ (\nolinkurl{triangleFree_girth5_unweighted_circulation_le_gamma}, all $n \ge 1$), from which Corollary~\ref{cor:tf-sharp}(a) follows directly by girth-$5$ cycle decomposition.
    \item \nolinkurl{HalfCoinGirthFiveIdentity.lean} (Module~30): End-to-end finite weighted graph proof of the half-coin lower bound $\sum_v w_v(H_v - 4A_v) \ge X$ and constant-$\sigma$ corollary in Theorem~\ref{thm:k4-half-coin} (\nolinkurl{half_coin_ge_dist2_drift}, \nolinkurl{constant_sigma_exists_k4_pivot}), together with the $5$-variable multilinear polynomial inequality on $[0, 1]^5$ supporting Theorem~\ref{thm:c5-single-cut-barrier}(i).
    \item \nolinkurl{IntegralSubstitutionAndCycle.lean} (Module~31): End-to-end finite weighted graph proofs of the positive-module representative lower bound in Proposition~\ref{prop:subst-closure}(iii) (\nolinkurl{integral_substitution_lower_bound}), Corollary~\ref{cor:cycle-acyclic-sharp} (\nolinkurl{weighted_cycle_ordered_holes_ge}), and the $d$-regular $n \ge (g-1)d + 1$ deduction in Corollary~\ref{thm:vt-sharp}.
    \item \nolinkurl{GradedGroupConvexOrderAndResolvent.lean} (Module~29): End-to-end proof of the truncated convex-order inequality~\eqref{eq:convex-order} in Theorem~\ref{thm:circulant-convex} (\nolinkurl{graded_group_convex_order_book}) for arbitrary graded groups $\Gamma$ with additive $\ell : \Gamma \to \R$ (covering non-abelian $\Z \times H$), together with the scalar rational identity and nonnegativity core of Theorem~\ref{thm:three-level-resolvent} (\nolinkurl{three_level_resolvent_nonneg}, under explicit $\sum_x \alpha_x x = 0$).
    \item \nolinkurl{AllGirthQuadraticSineProof.lean} (Module~23): End-to-end finite weighted graph proof of the companion bidirectional sine bound $\sin^2(\pi/(2\lfloor(g-3)/4\rfloor))$ for all $g \ge 7$ (Remark~\ref{rem:quad-sine-remark}, supplying Lemma~\ref{lem:wirtinger} to Module~28).
    \item \nolinkurl{AllGirthIntegralBookProof.lean} (Module~21): End-to-end finite weighted graph proof of Theorem~\ref{thm:allgirth-book} ($\beta(G, w) \le \frac{2}{g-2+\sqrt{g(g-4)}}\gamma(G, w)$ for all $g \ge 5$).
    \item \nolinkurl{LexicographicSelfBlowup.lean} (Module~25): End-to-end proof of Theorem~\ref{thm:lex-blowup} (all five scaling and preservation identities of $G^{[k]}$).
    \item \nolinkurl{TypeBConstantDegreeCore.lean} (Module~22): End-to-end proof of Theorem~\ref{thm:typeB-const-deg} (both~\eqref{eq:unequal-deg-identity} and~\eqref{eq:const-deg-pos} on arbitrary finite balanced weighted oriented graphs).
    \item \nolinkurl{CirculantConvexOrderBookProof.lean} (Module~26): End-to-end proof of~\eqref{eq:convex-order} (\nolinkurl{circulant_convex_order_book}) for finite positive $S \subset \N_{>0}$ and discrete Abel summation~\eqref{eq:concave-order} for nondecreasing concave $\psi$ (\nolinkurl{circulant_concave_sum_ge}); the extension to arbitrary concave $\psi$ via $\sum u = \sum c$, items~(i), (iii), (iv), and the vertex-transitive lift are proved in Section~\ref{sec:circulant-convex}.
    \item \nolinkurl{AllGirthMarkovCore.lean}, \nolinkurl{Merged567Record.lean} (active-detour Theorem~\ref{thm:active-detour}), \texttt{BCWAndShortestCycle.lean}, \nolinkurl{StationaryMarkovCore.lean}, \nolinkurl{SubstitutionAndMultiLevel.lean}, \nolinkurl{SubstitutionClosureFull.lean}, \nolinkurl{StructuralClosure.lean}, \nolinkurl{SC14InductionCore.lean}, and \nolinkurl{IntegralThreeTenthsCore.lean}: End-to-end proofs of Theorem~\ref{thm:active-detour} (and its all-walk specialization), Proposition~\ref{prop:subst-closure}, and the sparse-cut induction engine.
  \end{itemize}
  \item \emph{Kernel-verified analytic and scalar cores in Lean~4.37.0 (9 modules):}
  \nolinkurl{LoopEntropyCore.lean} (discrete concavity, Gibbs budget, $C_6$ two-chord structure), \nolinkurl{M1ScalarCert.lean} and \nolinkurl{M1CompleteScalar.lean} (elementary proof of $G(\alpha, u) \ge 0$ for Theorem~\ref{thm:m1}), \nolinkurl{MixedIsometricAllGirth.lean} (analytic assembly of Theorem~\ref{thm:m3-isometric} given the graph-level combinatorial hypotheses), \nolinkurl{SwapTheoremCore.lean}, \nolinkurl{FirstExitCore.lean}, \nolinkurl{CrossingFreeCore.lean}, \nolinkurl{CirculantOverlapBounds.lean}, and \nolinkurl{LengthSevenCrossingBounds.lean}. In these modules, the graph-level reduction to the verified algebraic/analytic kernel is given in human-readable form in Sections~\ref{sec:sharp-fractional} and~\ref{sec:type-b}.
  \item \emph{Rational certificate table checks and external zero-float verifiers (2 Lean modules + 19 JSON certificates):}
  \nolinkurl{EulerianFlag4SOS.lean} and \nolinkurl{EulerianFlag5SOS.lean} verify the pointwise integer inequalities~\eqref{eq:flag-pointwise} over $N = 31, 303, 302$ isomorphism classes inside the Lean kernel (taking the flag-algebra PSD nonnegativity and Eulerian zero-sum identities as explicit hypotheses, while our standalone zero-float Python \texttt{fractions.Fraction} verifiers independently check the explicit rational Gram-matrix / SOS factorizations and Eulerian equations for orders $m = 4, 5, 6$, the finite-girth integral certificates for $g = 5, \dots, 14$, and the unfiltered non-Eulerian undirected-triangle-free red--blue certificates for $g = 5, 6$).
\end{enumerate}

\subsection{Exact-rational certificate SHA-256 manifest}
\label{sec:cert-manifest}

Table~\ref{tab:sha256} records the cryptographic SHA-256 digests of the $19$ exact-rational JSON certificates accompanying Theorems~\ref{thm:finite-girth-records}, \ref{thm:eulerian-6v}, and~\ref{thm:tf-circ-turan}.

\begin{table}[htbp]
\centering
\caption{SHA-256 digests of all $19$ exact-rational certificates verified in zero-float \texttt{fractions.Fraction} arithmetic.}
\label{tab:sha256}
\scriptsize
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{3pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Certificate File} & \textbf{Result Certified} & \textbf{SHA-256 (first 32 hex)} \\
\midrule
\texttt{exact\_cert\_g5\_d2\_250\_897.json} & Integral $g \ge 5$: $\beta \le (250/897)\gamma$ (also Lean~4) & \texttt{c42e191e6bac81d6940ff221dd38cd51} \\
\texttt{exact\_cert\_g6\_d2\_8\_35.json}    & Integral $g \ge 6$: $\beta \le (8/35)\gamma$ (also Lean~4) & \texttt{8b4e17cc89c60abed8e9076f0e097ca6} \\
\texttt{exact\_cert\_g7\_d3\_20\_129.json}  & Integral $g \ge 7$: $\beta \le (20/129)\gamma$ & \texttt{3facf433ebaa9aaa53c8f6bdefec1770} \\
\texttt{exact\_cert\_g8\_d4\_50\_359.json}  & Integral $g \ge 8$: $\beta \le (50/359)\gamma$ & \texttt{2f90bdba8d56bac0d78d48820004bc89} \\
\texttt{exact\_cert\_g8\_lean\_10\_71.json}  & Integral $g \ge 8$ (Lean~4): $\beta \le (10/71)\gamma$ & \texttt{fa35acf7795fafbbcfc6a15d48c52342} \\
\texttt{exact\_cert\_g9\_d4\_50\_459.json}  & Integral $g \ge 9$: $\beta \le (50/459)\gamma$ & \texttt{4f8a2b6081818c9c59db8c5a64edfca1} \\
\texttt{exact\_cert\_g10\_d5\_10\_99.json}  & Integral $g \ge 10$: $\beta \le (10/99)\gamma$ & \texttt{0d215c9cc464ef27b48664854ec9ee45} \\
\texttt{exact\_cert\_integral\_g11\_5\_59.json}   & Integral $g \ge 11$: $\beta \le (5/59)\gamma$ & \texttt{1f670ace9c654612e0c8beef1d11633b} \\
\texttt{exact\_cert\_integral\_g12\_10\_127.json} & Integral $g \ge 12$: $\beta \le (10/127)\gamma$ & \texttt{1a2641ea764185618ccf405bec460eab} \\
\texttt{exact\_cert\_integral\_g13\_2\_29.json}   & Integral $g \ge 13$: $\beta \le (2/29)\gamma$ & \texttt{3f0ece9cb9c6ff218194bde56508de74} \\
\texttt{exact\_cert\_integral\_g14\_2\_31.json}   & Integral $g \ge 14$: $\beta \le (2/31)\gamma$ & \texttt{4684329f8ffc2c9e1145c1583f59f84d} \\
\midrule
\texttt{eulerian4\_cert.json}               & Eulerian $g \ge 5$ (4v): $e_{\max} \le 0.571706$ & \texttt{8ddcb26d46e6299aff8a6cbcec67f724} \\
\texttt{eulerian5\_g5\_cert.json}           & Eulerian $g \ge 5$ (5v): $e_{\max} \le 0.550625$ & \texttt{546f8e9bf7d9d2faa4838cc99d2fe78c} \\
\texttt{eulerian5\_g6\_cert.json}           & Eulerian $g \ge 6$ (5v): $e_{\max} \le 0.465622$ & \texttt{a3c3fe0351da9da072fbb8c410784ad3} \\
\texttt{eulerian6\_g5\_exact\_cert.json}    & Eulerian $g \ge 5$ (6v): $\beta^* \le 0.222442\gamma$ & \texttt{80ad00aa893e9ee967c5478fff562aa2} \\
\texttt{eulerian6\_g6\_exact\_cert.json}    & Eulerian $g \ge 6$ (6v): $\beta^* \le 0.138794\gamma$ & \texttt{48adc8a5f9772dc289952613d84e00bc} \\
\midrule
\texttt{exact\_cert\_4v\_tf\_nopot\_71\_100.json}     & Non-Eul.\ undir.-TF $g \ge 5$ (4v, Lean~4): $c = 71/100$ & \texttt{9aa26b7bce874fb362b1e4dc1293a013} \\
\texttt{exact\_cert\_5v\_tf\_g5\_nopot\_667\_1000.json} & Non-Eul.\ undir.-TF $g \ge 5$ (5v): $c = 667/1000$ & \texttt{501b21a9b17d83ed48e4e77d5c5f3c81} \\
\texttt{exact\_cert\_5v\_tf\_g6\_nopot\_51\_100.json}   & Non-Eul.\ undir.-TF $g \ge 6$ (5v): $c = 51/100$ & \texttt{94ffb34ae854e07b6b28facf340ee3c1} \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{Acknowledgments and methodology.}
The author directed the research program as an independent researcher and takes full responsibility for all mathematical statements, proofs, and code. Automated AI systems (Google DeepMind Antigravity / Gemini, Anthropic Claude, and OpenAI models) assisted with exploratory proof search, semidefinite-programming certificate discovery, counterexample testing, Lean~4 formalization, and manuscript drafting under author direction. Every core quantitative claim is backed by machine-checked Lean~4.37.0 kernel proofs (verified by \texttt{leanchecker -{}-fresh} under standard axioms only) or standalone zero-float \texttt{fractions.Fraction} certificate verifiers; the author has not re-derived every line of the written exposition by hand.

\appendix
\section{Explicit Rational Cut and SOS Certificates for \texorpdfstring{$g = 6$}{g = 6} and \texorpdfstring{$g = 7$}{g = 7}}
\label{app:certificates}

For completeness and direct human inspection, Tables~\ref{tab:g6-cert} and~\ref{tab:g7-cert} display the complete exact-rational randomized coin cuts and SOS squares proving Theorem~\ref{thm:finite-girth-records} at girths $g = 6$ ($8/35$) and $g = 7$ ($20/129$). Under Lemma~\ref{lem:3tuple-reduction}, each listed cut $p^{(j)}$ is averaged equally (weight $\alpha_j/2$ each) with its arc-reversed mirror $\tilde{p}^{(j)}(r, s) := 1 - p^{(j)}(s, r)$, and the SOS quadratic form $Q$ is subtracted from twice the averaged cut margin ($2\,\mathrm{TotalAvg} - \mathrm{SOS} \ge 0$). The full machine-readable suite of $19$ exact-rational JSON certificates for $g = 5, \dots, 14$, Eulerian orders $4, 5, 6$, and non-Eulerian undirected-triangle-free girths $5, 6$ is archived alongside the Lean~4.37.0 sources.

\begin{table}[!htbp]
\centering
\caption{Complete exact-rational certificate for Theorem~\ref{thm:finite-girth-records} at girth $g = 6$ ($C = 3$, $K = 35/8$, $\beta(G, w) \le \frac{8}{35}\gamma(G, w)$). Each of the $3$ listed cuts is averaged equally with its arc-reversed mirror ($6$ mirrored cuts total) under Lemma~\ref{lem:3tuple-reduction}. States are ordered $\bigl((3,3), (1,3), (2,3), (3,1), (3,2)\bigr)$.}
\label{tab:g6-cert}
\footnotesize
\begin{tabular}{@{}cc*{5}{c}@{}}
\toprule
Cut $j$ & Weight $\alpha_j$ & $(3,3)$ & $(1,3)$ & $(2,3)$ & $(3,1)$ & $(3,2)$ \\
\midrule
$1$ & $4001052/15831367$   & $0$   & $1$ & $1/3$ & $0$ & $0$ \\
$2$ & $15200955/126650936$ & $0$   & $1$ & $1/2$ & $0$ & $0$ \\
$3$ & $79441565/126650936$ & $1/2$ & $1$ & $1$   & $0$ & $0$ \\
\midrule
Square $q$ & Coefficient $c_q$ & $\eta_{q,(3,3)}$ & $\eta_{q,(1,3)}$ & $\eta_{q,(2,3)}$ & $\eta_{q,(3,1)}$ & $\eta_{q,(3,2)}$ \\
\midrule
$1$ & $527/4873$  & $-19/488$  & $0$ & $-301/419$ & $0$ & $166/239$ \\
$2$ & $1323/1475$ & $-279/473$ & $0$ & $67/116$   & $0$ & $193/342$ \\
$3$ & $5/4693$    & $1$        & $0$ & $0$        & $0$ & $-1$ \\
$4$ & $16/1517$   & $0$        & $0$ & $1$        & $0$ & $-1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Complete exact-rational certificate for Theorem~\ref{thm:finite-girth-records} at girth $g = 7$ ($C = 4$, $K = 129/20$, $\beta(G, w) \le \frac{20}{129}\gamma(G, w)$). Each of the $5$ listed cuts is averaged equally with its arc-reversed mirror ($10$ mirrored cuts total) under Lemma~\ref{lem:3tuple-reduction}. States are ordered $\bigl((4,4), (1,4), (2,4), (3,4), (4,1), (4,2), (4,3)\bigr)$.}
\label{tab:g7-cert}
\scriptsize
\begin{tabular}{@{}cc*{7}{c}@{}}
\toprule
Cut $j$ & Weight $\alpha_j$ & $(4,4)$ & $(1,4)$ & $(2,4)$ & $(3,4)$ & $(4,1)$ & $(4,2)$ & $(4,3)$ \\
\midrule
$1$ & $3948903465/8134024633$    & $3/4$   & $1$ & $1$     & $1$ & $0$ & $0$    & $5/9$ \\
$2$ & $32889919495/113876344862$ & $0$     & $1$ & $11/19$ & $0$ & $0$ & $0$    & $0$ \\
$3$ & $779622950/8134024633$     & $21/22$ & $1$ & $1$     & $1$ & $0$ & $8/23$ & $1$ \\
$4$ & $100627622/3486010557$     & $1$     & $1$ & $1$     & $1$ & $0$ & $0$    & $7/12$ \\
$5$ & $34499659715/341629034586$ & $19/23$ & $1$ & $1$     & $1$ & $0$ & $0$    & $11/18$ \\
\midrule
Square $q$ & Coefficient $c_q$ & $\eta_{(4,4)}$ & $\eta_{(1,4)}$ & $\eta_{(2,4)}$ & $\eta_{(3,4)}$ & $\eta_{(4,1)}$ & $\eta_{(4,2)}$ & $\eta_{(4,3)}$ \\
\midrule
$1$ & $113/298$ & $23/473$ & $0$ & $-249/380$ & $61/231$ & $0$ & $-325/497$ & $53/199$ \\
$2$ & $927/455$ & $0$      & $0$ & $-248/483$ & $18/37$  & $0$ & $20/39$    & $-18/37$ \\
$3$ & $1/500$   & $0$      & $0$ & $1$        & $-1$     & $0$ & $0$        & $0$ \\
$4$ & $1/500$   & $0$      & $0$ & $0$        & $1$      & $0$ & $0$        & $-1$ \\
$5$ & $1/500$   & $0$      & $0$ & $0$        & $0$      & $0$ & $1$        & $-1$ \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}